\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Rp}{\mathbb Z_{(p)}}
\newcommand{\HH}[2]{H_{#1}^{(#2)}}
\newcommand{\eps}{\varepsilon}
\newcommand{\calB}{\mathcal B}
\newcommand{\hh}{\mathsf h}
\newcommand{\JJ}{\mathsf J}
\newcommand{\AltA}{\mathsf A}
\newcommand{\AltB}{\mathsf B}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\vp}{v_p}
\newcommand{\D}{\Delta}
\newcommand{\Hanalytic}{\mathcal H}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\AuthorName}{Guanglei}
\newcommand{\AuthorAffiliation}{Independent researcher}
\newcommand{\AuthorEmail}{glle24@m.fudan.edu.cn}
\title[Weighted hypergeometric congruences]{Weighted hypergeometric congruences\\ for arbitrary truncation multipliers}
\author{\AuthorName}
\address{\AuthorAffiliation}
\email{\expandafter\detokenize\expandafter{\AuthorEmail}}
\date{2 January 2027}
\subjclass[2020]{Primary 11A07; Secondary 11B65, 11B68, 33C05}
\keywords{supercongruence, truncated hypergeometric series, Euler polynomial, Bernoulli polynomial, nonunit multiplier}
\begin{document}
\begin{abstract}
For the paired hypergeometric kernel $A_k(x)=(x)_k(1-x)_k/k!^2$,
we prove the four arbitrary-length congruences in Sun's 2021 Conjecture~5.4
and Conjectures~11(i), 12 and 13 from his 2019 collection.
The unweighted normalized difference is governed by an Euler polynomial,
whereas the inverse-odd-weight difference is governed by a Bernoulli
polynomial. Exact block cancellation and polynomial division preserve
precision at nonunit truncation multipliers and terminal coefficients.
For the weight $(4k+1)/(2k+1)$, a finite harmonic cancellation establishes
the unit-multiplier affine law. A uniformly convergent analytic
continuation, quantitative coefficient bounds, and a zero of order at least two
at the origin then extend integrality for $p>3$ and the affine law for
$p>5$ to every positive multiplier. The half-length result uses one explicitly stated
published prime-level evaluation; the other proofs use no external
supercongruence. Programs that repeat the finite algebra and test the
statements in exact arithmetic are included.
\end{abstract}
\maketitle
\raggedbottom

\section{Introduction}\label{sec:introduction}
We study the effect of replacing a truncation length $n$ by $pn$ in
finite hypergeometric sums, while retaining the full normalization
at the terminal coefficient. Sun's Conjecture~5.4 in~\cite{Sun21}
concerns four unweighted sums; Conjectures~11(i), 12 and 13 in~\cite{Sun19}
concern a half-length square-binomial sum and two rational weights.
All the statements below allow nonunit terminal coefficients. Every
positive multiplier is permitted, except for the explicit oddness
condition in the half-length statement.

The two general parameter theorems take the form
\[
 \frac{S_{pn}(x)-(-1)^\rho S_n(x')}{p^2n^2A_n(x')}
       \equiv-\mathcal E_{p-3}(x)\pmod p,
 \qquad
 \frac{\calB_{pn}(x)-\calB_n(x')}{p^2n^2A_n(x')}
       \equiv-B_{p-2}(x)\pmod p.
\]
Here $x'=(x+\rho)/p$, $\rho=\langle-x\rangle_p$, and the denominator
is assumed nonzero. The definitions of $S_N$ and $\calB_N$ are given
in Section~\ref{sec:preliminaries}. These statements include their
integrality assertions; they are proved in
Theorems~\ref{s6:thm:general} and~\ref{thm:general}.

The prime-level inverse-odd-weight congruences were studied by
Z.-H. Sun~\cite[Theorems~2.1--2.4]{ZHSun16}. We include the needed derivations
and retain the full normalization for arbitrary truncation multipliers.
That earlier result is historical background and is not used as an
input to our proofs.

For the fourth-order problem, put
\[
 T_N=\sum_{k=0}^{N-1}\frac{4k+1}{2k+1}A_k(1/3),\qquad
 t_p(n)=\frac{T_{pn}-(p/3)T_n}{p^4n^4A_n(1/3)}.
\]
We prove $t_p(n)\in\Zp$ for every prime $p>3$ and every $n\ge1$.
For $p>5$ we also give actual rational constants $a_p,b_p\in\Zp$,
independent of $n$, such that
\[
 t_p(n)\equiv a_p+(n-1)pb_p\pmod{p^2}.
\]
Their explicit harmonic formulas and the final theorem are in
Theorem~\ref{thm:full-conjecture}. The case $n=1$ is the prime-level
integrality question singled out in Remark~13 of~\cite{Sun19}; the
same conjecture includes both the arbitrary-length normalization and
the affine refinement.

The central difficulty is that division by $n$ or $A_n(x')$ can consume
arbitrarily many digits of a pointwise congruence. We therefore perform
exact polynomial division before specialization. For the fourth-order
normalization, this alone leaves a further factor $n^2$: it is supplied
by an analytic function with a zero of order at least two at the origin. In the derivative
calculation, bounded expressions involving singular finite sums are
retained until they cancel exactly, before a limit is taken.

Section~\ref{sec:preliminaries} fixes the common notation and finite
identities. Sections~\ref{s6:sec:unweighted}--\ref{sec:inverseodd}
prove the Euler, half-length, and Bernoulli congruences.
Sections~\ref{sec:highergroup}--\ref{sec:harmonicgroup} develop the
finite boundary and harmonic arguments for the fourth-order sum.
Sections~\ref{sec:analyticgroup}--\ref{sec:derivativegroup} prove the
analytic continuation and exact derivative cancellation; the final
all-multiplier theorem is in Section~\ref{sec:global}.
Section~\ref{sec:numerical} describes the exact checks.
The complete list of external inputs and a result--method--input table
are in Section~\ref{sec:external}.

\subsection*{Earlier results}
For the multiplier $n=1$ the statements proved here follow from known
results, except for Conjecture~13. For Conjecture~5.4 these are
Z.-W.~Sun~\cite[Theorem~1.2, (1.7) and (1.9)]{Sun11} and
Z.-H.~Sun~\cite[Theorem~2.1]{ZHSun16b}, for Conjecture~11(i) it is
\cite[Theorem~1.2, (1.7)]{Sun11}, and for Conjecture~12 it is
Z.-H.~Sun~\cite[Theorems~2.2--2.4]{ZHSun16}. At $p=5$ and $x=1/6$ the
terminal coefficient $A_1(x')=5/36$ is divisible by~$5$; there direct
summation gives $v_5(S_5(1/6)-1)=4$ and $v_5(W_5(1/6)+1)=6$, and these
valuations give the normalized statements.
For all multipliers there are results modulo a lower power of~$p$.
Liu~\cite[Theorem~1.3]{Liu17} proved that
$S_{pn}(x)\equiv(-1)^{\langle-x\rangle_p}S_n(x)\pmod{p^2}$ for
$x\in\{1/2,1/3,1/4,1/6\}$. Guo and Ni~\cite[Corollary~1.3]{GN23} proved
that the normalized differences in Conjecture~5.4 are $p$-adic integers,
that is, the differences divided by $n^2A_n(x)$ vanish modulo~$p^2$, and
\cite[Theorem~1.1]{GN23} the same for the half-length sums of
Conjecture~11(i). For a general parameter $x\in\Zp$, the integrality
statement in Theorem~\ref{s6:thm:general} can also be derived from the
parametric $q$-congruence \cite[Theorem~3.2]{GN23}: take $d=p+1$ and the
odd parameter $n$ there equal to~$p$, put $a=q^u$ with $u\in p\mathbb Z$,
and let $q\to1$. Our proof does not use this. For $n=p^{r-1}$, Guo and
Zudilin~\cite[Theorem~3.12]{GZ21} proved congruences modulo $p^{2r}$
between the unnormalized sums for $x=1/2$, at full and at half length,
and Ni~\cite[Theorem~1.1]{Ni21} at full length for $x=s/m$ with $0<s<m$,
$p\equiv\pm1\pmod m$ and $r\ge2$. The present paper determines these
differences, divided by $n^2A_n(x')$, modulo $p^3$ for every multiplier;
equivalently, it determines the normalized differences modulo~$p$. For Conjecture~13 we have found no earlier result; its
case $n=1$ is mentioned as open in~\cite[Remark~13]{Sun19}.

\subsection*{Concurrent work}
The proofs in this paper were found on 20~November 2026 and merged into
one paper on 21~November 2026; a few steps were written out in more detail
on 1 and 2~January 2027, as described under ``Methodology and
provenance''. While checking the literature on 1~January 2027 we
found that other authors had meanwhile posted preprints on neighbouring
conjectures of~\cite{Sun19}, for example on Conjecture~21~\cite{PM26},
Conjecture~22~\cite{PMM26a} and Conjecture~30~\cite{PMM26b}. This is the
reason why we made our own work public on that day. Our work was done
independently, and we did not use those preprints.
The public catalogue~\cite{Atlas}, in its version of 30~December 2026,
records for Conjectures~11(i) and~12 only results with $n=1$ and lists no
proof of Conjecture~13. It does not list Conjecture~5.4 of~\cite{Sun21}.
As of our search on 1~January 2027, we know of no other proof of the
statements of this paper for all admissible multipliers.

\section{Notation and exact finite identities}\label{sec:preliminaries}
Throughout, $p\ge5$ is prime unless a stronger range is specified.
We write $\Rp=\{a/b\in\mathbb Q:p\nmid b\}$ and use $\Zp$ and $\Qp$
for the $p$-adic integers and field. Congruences of rational or
$p$-adic quantities mean valuation inequalities.
For $k\ge0$ and $N\ge1$, set
\[
 (x)_k=\prod_{j=0}^{k-1}(x+j),\qquad
 A_k(x)=\frac{(x)_k(1-x)_k}{k!^2},\qquad
 S_N(x)=\sum_{k=0}^{N-1}A_k(x),
\]
\[
 W_N(x)=\sum_{k=0}^{N-1}\frac{A_k(x)}{2k+1},\qquad
 \calB_N(x)=(1-2x)W_N(x),\qquad
 T_N=2S_N(1/3)-W_N(1/3).
\]
For $x\in\Zp$, define
\[
 \rho=\langle-x\rangle_p\in\{0,\ldots,p-1\},\qquad
 x'=\frac{x+\rho}{p},\qquad
 d=\min(\rho,p-1-\rho),\qquad \eps=(-1)^d=(-1)^\rho.
\]
The symbol $\eta_{p,x}$ will denote the different sign of the weighted
sum. In the third-parameter sections $d=\lfloor p/3\rfloor$ and
$\eps=(p/3)$. An arbitrary residue node is explicitly allowed to range
up to $p-1$ when needed. A normalized quotient with zero terminal
denominator is used only after an explicit removable polynomial
continuation has been constructed.

We reserve $E_r$ for Euler numbers, $\mathcal E_r(X)$ for Euler
polynomials, and $B_r(X)$ for Bernoulli polynomials:
\[
 \frac1{\cosh t}=\sum_{r\ge0}E_r\frac{t^r}{r!},\quad
 \frac{2e^{Xt}}{e^t+1}=\sum_{r\ge0}\mathcal E_r(X)\frac{t^r}{r!},\quad
 \frac{te^{Xt}}{e^t-1}=\sum_{r\ge0}B_r(X)\frac{t^r}{r!}.
\]
Thus $B_r=B_r(0)$, $B_1=-1/2$, and
$E_r=2^r\mathcal E_r(1/2)$.
Harmonic orders are parenthesized:
\[
 H_m^{(r)}=\sum_{j=1}^m j^{-r},\qquad H_m=H_m^{(1)},\qquad
 \hh_r=H_{p-1}^{(r)},\qquad
 \sigma_k=3-2(-1)^k.
\]
In particular $H_m^2$ is a square, whereas $H_m^{(2)}$ has order two.
The full-interval scalars are $g=\hh_1/p^2$ and, when $p\ge7$,
$\ell=\hh_4/p$. Their integrality is proved where first used.
Forward differences act on the multiplier:
$\D F(n)=F(n+1)-F(n)$.

\subsection{The common adjacent identity and terminating values}
\begin{lemma}\label{lem:adjacent}
For every positive integer $N$, the following polynomial identity holds:
\begin{equation}\label{eq:adjacent}
 S_N(z)+S_N(z+1)=\calB_N(z)-\calB_N(z+1)
 =\frac{2N^2A_N(z)}{z(N-z)}
 =2\prod_{j=1}^{N-1}\left(1-\frac{z^2}{j^2}\right).
\end{equation}
In the middle expression, removable factors are canceled. In particular,
for integers $0\le m<N$,
\begin{equation}\label{eq:termination}
 S_N(-m)=S_N(1+m)=(-1)^m,\qquad
 \calB_N(-m)=1,\quad \calB_N(1+m)=-1.
\end{equation}
\end{lemma}
\begin{proof}
For generic $z$, one has $A_k(z+1)/A_k(z)=-(k+z)/(k-z)$. Hence
\[
 \frac{(1-2z)A_k(z)-(1-2(z+1))A_k(z+1)}{2k+1}
 =A_k(z)+A_k(z+1).
\]
Set $K_k=2k^2A_k(z)/(z(k-z))$ for $k\ge1$, with $K_0=0$.
The recurrence
$(k+1)^2A_{k+1}(z)=(k+z)(k+1-z)A_k(z)$ gives
$K_{k+1}-K_k=A_k(z)+A_k(z+1)$. Summation proves $S_N(z)+S_N(z+1)=K_N$; the preceding termwise identity
gives the weighted difference. Cancellation of the Pochhammer factors
gives the product form in~\eqref{eq:adjacent}. Polynomial continuation removes the genericity restriction.
The product vanishes at $z=-m$, $1\le m<N$; iterating the identity from
$\calB_N(0)=1$ gives $\calB_N(-m)=1$.
The second weighted value follows from $\calB_N(1-z)=-\calB_N(z)$.
For the unweighted termination, an explicit coefficient extraction is
\[
\begin{aligned}
 S_N(-m)&=\sum_{k=0}^m(-1)^k\binom mk\binom{m+k}m\\
 &=[t^m](1+t)^m\sum_{k=0}^m\binom mk[-(1+t)]^k\\
 &=[t^m](1+t)^m(-t)^m=(-1)^m.
\end{aligned}
\]
The value at $1+m$ follows from $S_N(1-z)=S_N(z)$.
\end{proof}

\subsection{Exact macro and local products}
Let $R\ge0$ and cancel the ratio below as a rational function before
using it at a removable value. The empty macro product is $M_0(a)=1$.
Direct cancellation gives
\begin{align}
 M_R(a)&:=\frac{A_{pR}(pa)}{A_R(a)}
 =\prod_{\substack{1\le j<pR\\p\nmid j}}
  \left(1-\frac{p^2a^2}{j^2}\right),\label{eq:macro}\\
 \frac{A_{pR+s}(pa)}{A_{pR}(pa)}
 &=\frac{p(R+a)}{pR+s}\left(1-\frac{pa}{pR+s}\right)
   \prod_{r=1}^{s-1}\left(1-\frac{p^2a^2}{(pR+r)^2}\right)
       \quad(1\le s<p).\label{eq:local}
\end{align}
For example, both follow by separating the multiples of $p$ in
\[
 A_N(T)=\left(\frac TN-\frac{T^2}{N^2}\right)
             \prod_{j=1}^{N-1}\left(1-\frac{T^2}{j^2}\right).
\]
Each length-$p$ unit block in~\eqref{eq:macro}
is congruent to $1$ modulo $p^3$, since
$\sum_{s=1}^{p-1}(pu+s)^{-2}\equiv0\pmod p$. The coefficient of $a^2$ in each block is $-p^2$ times this unit
reciprocal-square sum; every higher coefficient contains $p^4$.
Hence
\begin{equation}\label{eq:macromod}
 M_R(a)\equiv1\pmod{p^3\Rp[a]}.
\end{equation}

\subsection{Division of coefficient ideals}
We repeatedly use the following elementary fact. If $P\in\Rp[a]$
has unit leading coefficient, $V\in p^q\Rp[a]$, and $P$ divides $V$
over $\mathbb Q[a]$, then $V/P\in p^q\Rp[a]$. Indeed, divide
$V/p^q$ by $P$ in $\Rp[a]$; the remainder vanishes by uniqueness
over $\mathbb Q[a]$. In the applications,
\[
 P_n(a)=(a)_n(1-a)_n=(n-1)!^2n^2A_n(a)
\]
has leading coefficient $(-1)^n$. The necessary exact roots and
factorial clearing are established for each numerator below.
\section{Unweighted normalized differences and Sun's four congruences}
\label{s6:sec:unweighted}

For $p\ge5$, $n\ge1$, and $x\in\Zp$ with $A_n(x')\ne0$, define
\begin{equation}\label{s6:eq:global-w}
 \mathfrak w_{p,n}(x)=
 \frac{S_{pn}(x)-(-1)^{\rho}S_n(x')}{p^2n^2A_n(x')},
 \qquad \rho=\langle-x\rangle_p,\qquad x'=\frac{x+\rho}{p}.
\end{equation}
The distinction between $x$ and $x'$ is essential for a general parameter.

\begin{theorem}\label{s6:thm:general}
Let $p\ge5$ be prime, $n\ge1$, and $x\in\Zp$ with $A_n(x')\ne0$.
Put $d=\min(\rho,p-1-\rho)$ and $\eps=(-1)^d=(-1)^\rho$.
Then
\begin{equation}\label{s6:eq:general}
 \mathfrak w_{p,n}(x)\in\Zp,\qquad
 \mathfrak w_{p,n}(x)\equiv
 2(-1)^d\sum_{k=1}^{d}\frac{(-1)^{k-1}}{k^2}
 \equiv-\mathcal E_{p-3}(x)\pmod p.
\end{equation}
There is no unit assumption on $n$ or on $A_n(x')$.
\end{theorem}

To orient the parameter, define
\[
 (z,\alpha)=
 \begin{cases}
 (x,x'),&\rho\le(p-1)/2,\\
 (1-x,1-x'),&\rho>(p-1)/2.
 \end{cases}
\]
Then $z=-d+p\alpha$, $0\le d\le(p-1)/2$, and $\alpha\in\Zp$.
The symmetry $A_k(x)=A_k(1-x)$ gives
\begin{equation}\label{s6:eq:oriented-w}
 \mathfrak w_{p,n}(x)=\mathfrak w_d(n;\alpha):=
 \frac{S_{pn}(-d+p\alpha)-(-1)^dS_n(\alpha)}
 {p^2n^2A_n(\alpha)}.
\end{equation}
In particular, $A_n(\alpha)\ne0$. We first prove the arithmetic assertion
in~\eqref{s6:eq:general}, and then identify its Euler polynomial value.

\subsection{Exact terminating divisibility at the boundary}

For an indeterminate $a$ put
\[
 F_n^S(a)=S_{pn}(pa)-S_n(a),\qquad P_n(a)=(a)_n(1-a)_n.
\]
The terminating identity from the preliminaries gives, for $0\le r<n$,
\[
 S_{pn}(-pr)=(-1)^{pr}=(-1)^r=S_n(-r).
\]
At $a=1+r$, symmetry changes the long sum into
$S_{pn}(-(p(r+1)-1))=(-1)^r$, and changes the short sum into
$S_n(-r)=(-1)^r$. Here $p(r+1)-1<pn$, and both parity equalities use
that $p$ is odd. Thus $F_n^S$ has the $2n$ distinct rational roots
$0,-1,\ldots,-(n-1),1,2,\ldots,n$, so
\begin{equation}\label{s6:eq:division}
 P_n\mid F_n^S\quad\hbox{in }\mathbb Q[a].
\end{equation}
This is exact divisibility before reduction; collisions of these roots
in the residue field cause no difficulty.

\subsection{The coefficientwise boundary block}

Let
\[
 U_0(R;a)=\sum_{s=0}^{p-1}\frac{A_{pR+s}(pa)}{A_R(a)}
 \qquad(R\ge0),
\]
where all removable factors are canceled. The exact products
\eqref{eq:macro}--\eqref{eq:local} show that $U_0(R;a)\in\Rp[a]$.
For $i\ge1$ put
\[
 \hh_i=\sum_{s=1}^{p-1}s^{-i},\qquad
 \hh_i(R)=\sum_{s=1}^{p-1}(pR+s)^{-i}.
\]
Finite-field power sums give $\hh_2\equiv0\pmod p$, since $p\ge5$.
Replacing $s$ by $p-s$ and expanding unit denominators yields
$2\hh_1\equiv-p\hh_2\pmod{p^2}$, hence $\hh_1\in p^2\Rp$.
The same expansion gives
\[
 \hh_2(R)\equiv \hh_2\equiv0\pmod p,\qquad
 \hh_1(R)\equiv \hh_1-pR\hh_2\equiv0\pmod{p^2}.
\]
In the local ratio~\eqref{eq:local}, the internal product is
$1+p^2Q_{R,s}(a)$ with $Q_{R,s}\in\Rp[a]$. Its discarded correction
is multiplied by $p(R+a)/(pR+s)$ and therefore has coefficients in
$p^3\Rp$. Summing the remaining terms gives
\[
 1+\sum_{s=1}^{p-1}\frac{A_{pR+s}(pa)}{A_{pR}(pa)}
 \equiv1+p(R+a)\hh_1(R)-p^2a(R+a)\hh_2(R)
 \equiv1\pmod{p^3\Rp[a]}.
\]
Combining this with the macro-product congruence~\eqref{eq:macromod}
proves
\begin{equation}\label{s6:eq:boundary-block}
 U_0(R;a)-1\in p^3\Rp[a].
\end{equation}
All congruences here are coefficientwise in $a$ and hold for every $R$.

\subsection{Division without a loss of nonunit precision}

Exact blocking gives
\[
 F_n^S(a)=\sum_{R=0}^{n-1}A_R(a)(U_0(R;a)-1).
\]
Since
\[
 (n-1)!^2A_R(a)=
 \left(\frac{(n-1)!}{R!}\right)^2(a)_R(1-a)_R\in\mathbb Z[a]
 \qquad(R<n),
\]
the polynomial $V_n^S=(n-1)!^2F_n^S$ lies in $p^3\Rp[a]$.
The leading coefficient of $P_n$ is $(-1)^n$, a unit. Long division
of $V_n^S/p^3$ by $P_n$ therefore stays in $\Rp[a]$, and its remainder
is zero by~\eqref{s6:eq:division} and uniqueness over $\mathbb Q$.
Consequently
\[
 \frac{V_n^S}{P_n}\in p^3\Rp[a],\qquad
 \mathfrak w_0(n;a)=\frac{V_n^S}{p^2P_n}\in p\Rp[a],
\]
where $P_n=(n-1)!^2n^2A_n(a)$. Specialization at
$\alpha\in\Zp$ now preserves the claimed precision even when $n$ or
$A_n(\alpha)$ is a nonunit.

\subsection{Moving from the boundary to an arbitrary node}

Take $N=pn$ and $z=-d+p\alpha$ in the common adjacent identity
\eqref{eq:adjacent}, with $1\le d\le(p-1)/2$.
The two short sums in~\eqref{s6:eq:oriented-w} cancel, giving
\begin{equation}\label{s6:eq:adjacent-w}
 \mathfrak w_d(n;\alpha)+\mathfrak w_{d-1}(n;\alpha)
 =\frac{2M_d(n;\alpha)}{(-d+p\alpha)(pn+d-p\alpha)},
\end{equation}
where
\begin{equation}\label{s6:eq:macro-d}
 M_d(n;\alpha):=\frac{A_{pn}(-d+p\alpha)}{A_n(\alpha)}
 =M_n(\alpha)\prod_{k=1}^d
 \frac{k+p(n-\alpha)}{k-p(n+\alpha)}.
\end{equation}
Here $M_n(\alpha)=A_{pn}(p\alpha)/A_n(\alpha)$ is the
macro product~\eqref{eq:macro}. To verify the last expression, use
$A_N(t)=-\frac{N-t}{N+t}A_N(t+1)$ successively with
$t=-k+p\alpha$. Every displayed denominator is a unit:
their residues are $-d$, $d$, and $k$ respectively. Hence
$M_d\equiv1\pmod p$ and
\[
 \mathfrak w_d+\mathfrak w_{d-1}\equiv-\frac2{d^2}\pmod p.
\]
Starting with $\mathfrak w_0\in p\Zp$ proves integrality and the
alternating sum in~\eqref{s6:eq:general} by induction on $d$.

\subsection{Euler and Bernoulli evaluations}
\label{s6:sec:euler}

The generating series for Euler polynomials gives, for even $r\ge2$,
\[
 \mathcal E_r(0)=0,\qquad
 \mathcal E_r(1-X)=\mathcal E_r(X),\qquad
 \mathcal E_r(X+1)+\mathcal E_r(X)=2X^r.
\]
Their coefficients belong to $\mathbb Z[1/2]$, as follows by comparing
coefficients after multiplication by $e^t+1$. Iterating the shift
identity from $0$ to $-d$ and using Fermat's theorem with $r=p-3$ yields
\[
 \mathcal E_{p-3}(x)\equiv\mathcal E_{p-3}(-d)
 =2\sum_{k=1}^d(-1)^{d-k}k^{p-3}
 \equiv-2(-1)^d\sum_{k=1}^d\frac{(-1)^{k-1}}{k^2}\pmod p.
\]
If $z=1-x$, the first congruence also uses reflection. This completes
the proof of Theorem~\ref{s6:thm:general}.

For the required special values, the exact generating-function identity
\[
 \frac{2e^{Xt}}{e^t+1}
 =\frac2t\left\{\frac{te^{Xt}}{e^t-1}
                     -\frac{2te^{Xt}}{e^{2t}-1}\right\}
\]
gives the first formula below by coefficient comparison; summing the
two Bernoulli generating series gives the second:
\[
 \mathcal E_r(X)=\frac2{r+1}
 \{B_{r+1}(X)-2^{r+1}B_{r+1}(X/2)\},\qquad
 B_s(Y)+B_s(Y+1/2)=2^{1-s}B_s(2Y).
\]
When $r\ge2$ is even, $s=r+1$ is odd and
$B_s(1-X)=-B_s(X)$. Taking $Y=1/6$ gives
$B_s(1/6)=(1+2^{1-s})B_s(1/3)$, whence
\begin{equation}\label{s6:eq:third}
 \mathcal E_r(1/3)=-\frac{2(1+2^{r+1})}{r+1}B_{r+1}(1/3).
\end{equation}
The odd distribution formula
\[
 \mathcal E_r(X)=3^r\{
 \mathcal E_r(X/3)-\mathcal E_r((X+1)/3)+\mathcal E_r((X+2)/3)\}
\]
follows by a three-term geometric sum in the generating series.
At $X=1/2$, reflection and $E_r=2^r\mathcal E_r(1/2)$ give
\begin{equation}\label{s6:eq:sixth}
 \mathcal E_r(1/6)=\frac{3^r+1}{2\cdot6^r}E_r.
\end{equation}
For $r=p-3$, Fermat's theorem reduces these relations to
\begin{equation}\label{s6:eq:special-values}
 \mathcal E_{p-3}(1/2)\equiv4E_{p-3},\qquad
 \mathcal E_{p-3}(1/3)\equiv\tfrac32B_{p-2}(1/3),\qquad
 \mathcal E_{p-3}(1/6)\equiv20E_{p-3}\pmod p.
\end{equation}
There is no Bernoulli denominator obstruction: starting from $B_0=1$,
the recursion $B_j=-(j+1)^{-1}\sum_{i<j}\binom{j+1}{i}B_i$ for $j\ge1$ proves
$B_j\in\Rp$ for $0\le j\le p-2$; the evaluation denominators are
units for $p\ge5$.

\subsection{The four original binomial congruences}

\begin{theorem}\label{s6:thm:four}
For every prime $p\ge5$, every $n\ge1$, and
$x\in\{1/2,1/3,1/4,1/6\}$, put
$\eps_x=(-1)^{\langle-x\rangle_p}$. Then
\begin{equation}\label{s6:eq:four}
 \frac{S_{pn}(x)-\eps_x S_n(x)}{n^2A_n(x)}
 \equiv p^2R_x\pmod{p^3},
\end{equation}
where
\[
 R_{1/2}=-4E_{p-3},\qquad R_{1/3}=-\tfrac32B_{p-2}(1/3),\qquad
 R_{1/4}=-\mathcal E_{p-3}(1/4),\qquad R_{1/6}=-20E_{p-3}.
\]
The assertion includes $p\mid n$ and nonunit $A_n(x)$.
\end{theorem}

The exact dictionary is as follows:
\begin{center}
\begin{tabular}{@{}cclc@{}}
\toprule
$x$&$c_x$&$C_x(k)$, where $A_k(x)=C_x(k)/c_x^k$&$\eps_x$\\
\midrule
$1/2$&$16$&$\binom{2k}{k}^2$&$(-1/p)$\\
$1/3$&$27$&$\binom{2k}{k}\binom{3k}{k}$&$(-3/p)=(p/3)$\\
$1/4$&$64$&$\binom{2k}{k}\binom{4k}{2k}$&$(-2/p)$\\
$1/6$&$432$&$\binom{3k}{k}\binom{6k}{3k}$&$(-1/p)$\\
\bottomrule
\end{tabular}
\end{center}
Direct cancellation of factorials gives, for $k\ge0$,
\[
\begin{aligned}
 \frac{C_{1/2}(k+1)}{16C_{1/2}(k)}
 &=\frac{(2k+1)^2}{4(k+1)^2},&
 \frac{C_{1/3}(k+1)}{27C_{1/3}(k)}
 &=\frac{(3k+1)(3k+2)}{9(k+1)^2},\\
 \frac{C_{1/4}(k+1)}{64C_{1/4}(k)}
 &=\frac{(4k+1)(4k+3)}{16(k+1)^2},&
 \frac{C_{1/6}(k+1)}{432C_{1/6}(k)}
 &=\frac{(6k+1)(6k+5)}{36(k+1)^2}.
\end{aligned}
\]
These are exactly $(k+x)(k+1-x)/(k+1)^2$ for the four corresponding
values of $x$. Since $C_x(0)=A_0(x)=1$, the dictionary follows for every
$k$. Thus the prefactor in~\eqref{s6:eq:four} is exactly
$c_x^n/(n^2C_x(n))$.
For $x=1/b$, the least residue is $(p-1)/b$ when $p\equiv1\pmod b$,
and $((b-1)p-1)/b$ when $p\equiv-1\pmod b$.
Checking the odd classes modulo $4,6,8,12$ gives the listed characters.
Every $p\ge5$ is $\pm1$ modulo $b\in\{2,3,4,6\}$, so
$x'\in\{x,1-x\}$. Consequently $A_n(x')=A_n(x)$ and
$S_n(x')=S_n(x)$. Theorem~\ref{s6:thm:general} and
\eqref{s6:eq:special-values} prove Theorem~\ref{s6:thm:four}.
This is Conjecture~5.4, equations (5.6)--(5.9), of~\cite{Sun21},
with precisely its original normalization and prime range.

\begin{remark}\label{s6:rem:five}
At $p=5$, the four parameters give
\[
\begin{array}{c|cccc}
 x&1/2&1/3&1/4&1/6\\ \hline
 \rho&2&3&1&4\\
 d&2&1&1&0\\
 \eps_x&1&-1&-1&1\\
 \mathfrak w_{5,1}(x)\bmod5&4&3&3&0
\end{array}
\]
The proof uses $\hh_2\equiv0\pmod p$ and $\hh_1\equiv0\pmod{p^2}$,
both valid at $p=5$, and does not use the false congruence
$\hh_4\equiv0\pmod5$.
For $x=1/6$, the orientation is $z=5/6=5\alpha$ with $\alpha=1/6$.
The boundary argument proves $\mathfrak w_{5,n}(1/6)\in5\Zp$
for every $n$. In this case $A_1(1/6)=5/36$, and direct exact summation
also gives
\[
 S_5(1/6)-1=\frac{5^4\cdot467857}{967458816},\qquad
 \mathfrak w_{5,1}(1/6)=\frac{5\cdot467857}{26873856}.
\]
The nonunit denominator explains why an unnormalized congruence only
modulo $5^3$ would not determine this normalized residue. The
coefficientwise boundary argument supplies the additional precision.
\end{remark}
\section{The half-length congruence for every odd multiplier}
\label{s6:sec:half}

In this section abbreviate $A_k=A_k(1/2)$ and $S_N=S_N(1/2)$, and set
\[
 S_m^{\mathrm h}=\sum_{k=0}^{(m-1)/2}A_k
 \qquad(m\text{ a positive odd integer}).
\]
For $p\ge5$, write $h=(p-1)/2$ and $\eps=(-1)^h=(-1/p)$.

\begin{theorem}\label{s6:thm:half}
Let $p\ge5$ be prime and $m$ a positive odd integer. Then
\begin{equation}\label{s6:eq:half-target}
 \frac{4^{m-1}}{m^2\binom{m-1}{(m-1)/2}^2}
 \left(
 \sum_{k=0}^{(mp-1)/2}\frac{\binom{2k}{k}^2}{16^k}
 -\left(\frac{-1}{p}\right)
 \sum_{k=0}^{(m-1)/2}\frac{\binom{2k}{k}^2}{16^k}
 \right)
 \equiv p^2E_{p-3}\pmod{p^3}.
\end{equation}
In particular, the left side belongs to $p^2\Zp$.
\end{theorem}

This is Conjecture~11(i) of~\cite{Sun19}, with its variable $n$ renamed
$m$. Its proof uses Theorem~\ref{s6:thm:general} and the published
one-prime evaluation of Sun~\cite[Theorem~1.2, (1.7)]{Sun11}:
\begin{equation}\label{s6:eq:half-input}
 S_p^{\mathrm h}\equiv\eps+p^2E_{p-3}\pmod{p^3}
 \qquad(p>3).
\end{equation}
This is the only external supercongruence used in the proof.
The full-length input, already proved here, is
\begin{equation}\label{s6:eq:full-input}
 \mathfrak w_n:=\mathfrak w_{p,n}(1/2)
 =\frac{S_{pn}-\eps S_n}{p^2n^2A_n}\in\Zp,
 \qquad \mathfrak w_n\equiv-4E_{p-3}\pmod p.
\end{equation}
It holds for every $n\ge1$, including all nonunit cases.

\subsection{The normalized residue of the last half block}

Let $\gamma_k=(1/2)_k/k!$ and $\mathcal M_n=A_{pn}/A_n$.
Removing the $p$-divisible factors in each block of
$\gamma_{pn}/\gamma_n$ gives the exact product
\begin{equation}\label{s6:eq:half-macro}
 \mathcal M_n=\prod_{t=0}^{n-1}
 \left(
 \frac{\displaystyle\prod_{\substack{0\le r<p\\r\ne h}}
                (pt+r+1/2)}
      {\displaystyle\prod_{r=1}^{p-1}(pt+r)}
 \right)^2.
\end{equation}
Indeed, the omitted numerator and denominator factors are
$p(t+1/2)$ and $p(t+1)$; their ratios multiply to $\gamma_n$.
Every remaining factor is a unit. Both the numerator and denominator
residues in each block run once through $\mathbb F_p^\times$, hence
\begin{equation}\label{s6:eq:half-macro-residue}
 \mathcal M_n\in\Zp^\times,\qquad
 \mathcal M_n\equiv1\pmod p\qquad(n\ge1).
\end{equation}
No unit assumption on $\gamma_n$ was made before its exact cancellation.

Define
\[
 T_n^{\mathrm{tail}}=\sum_{r=1}^{h}A_{pn-r},\qquad
 \vartheta_n=\frac{T_n^{\mathrm{tail}}}{p^2n^2A_n}.
\]
\begin{lemma}\label{s6:lem:tail}
For every $n\ge1$, one has $\vartheta_n\in\Zp$ and
$\vartheta_n\equiv\vartheta_1\pmod p$.
\end{lemma}
\begin{proof}
Iterating $A_{k-1}/A_k=k^2/(k-1/2)^2$ gives, for $1\le r\le h$,
\begin{equation}\label{s6:eq:backward}
 \frac{A_{pn-r}}{p^2n^2A_n}
 =\frac{\mathcal M_n}{(pn-1/2)^2}
   \prod_{s=1}^{r-1}\frac{(pn-s)^2}{(pn-s-1/2)^2}.
\end{equation}
The denominator residues are $-1/2$ and $-s-1/2$.
For $1\le s\le h-1$, the odd integer $2s+1$ lies between $3$ and
$p-2$, so all these factors are units. Each right side is therefore
integral and, by~\eqref{s6:eq:half-macro-residue}, is congruent to
\begin{equation}\label{s6:eq:tail-residue}
 4\prod_{s=1}^{r-1}\frac{s^2}{(s+1/2)^2}\pmod p,
\end{equation}
independently of $n$. Summing proves the lemma. All cancellations in
\eqref{s6:eq:backward} precede reduction, so arbitrary valuations of
$n^2A_n$ are permitted.
\end{proof}

\subsection{Proof of the normalized half-length congruence}

Put $m=2n-1$. Then $S_m^{\mathrm h}=S_n$ and
$S_{pm}^{\mathrm h}=S_{pn}-T_n^{\mathrm{tail}}$, because
$(pm-1)/2=pn-h-1$. The coefficient recurrence gives the exact identities
\begin{equation}\label{s6:eq:normalization}
 m^2A_{n-1}=4n^2A_n,
 \qquad
 \frac{4^{m-1}}{m^2\binom{m-1}{(m-1)/2}^2}
 =\frac1{m^2A_{n-1}}.
\end{equation}
If $L_{p,m}$ denotes the left side of~\eqref{s6:eq:half-target}, then
\begin{equation}\label{s6:eq:decomposition}
 \frac{L_{p,m}}{p^2}=\frac14(\mathfrak w_n-\vartheta_n).
\end{equation}
By~\eqref{s6:eq:full-input} and Lemma~\ref{s6:lem:tail}, this is
integral and is congruent to $(\mathfrak w_1-\vartheta_1)/4$ modulo $p$.
Since $A_1=1/4$, the latter quantity is exactly
\[
 \frac{\mathfrak w_1-\vartheta_1}{4}
 =\frac{S_p^{\mathrm h}-\eps}{p^2}.
\]
Equation~\eqref{s6:eq:half-input} now proves Theorem~\ref{s6:thm:half}.
The same argument permits arbitrarily large $v_p(m)$: the full
normalizing factors were removed by the exact identities
\eqref{s6:eq:backward} and~\eqref{s6:eq:normalization}, before reducing
any congruence. The two inputs also give
\[
 \vartheta_1=\frac{4(S_p-S_p^{\mathrm h})}{p^2}
 \equiv-8E_{p-3}\pmod p,
 \qquad \vartheta_n\equiv-8E_{p-3}\pmod p.
\]

\subsection{The half-block quadratic congruence}

For $j\ge0$, define
\[
 U^{\mathrm h}(j)=\frac1{A_j}\sum_{r=0}^{h}A_{pj+r}.
\]
\begin{corollary}\label{s6:cor:half-block}
For every prime $p\ge5$ and every $j\ge0$, including $p\mid2j+1$,
\begin{equation}\label{s6:eq:half-block}
 U^{\mathrm h}(j)
 \equiv\eps+p^2E_{p-3}(8j^2+4j+1)\pmod{p^3}.
\end{equation}
\end{corollary}
\begin{proof}
For $j\ge1$, splitting the two half sums at $pj$ and $j$ gives
\[
 S_{p(2j+1)}^{\mathrm h}=S_{pj}+A_jU^{\mathrm h}(j),\qquad
 S_{2j+1}^{\mathrm h}=S_j+A_j.
\]
Since $S_{pj}-\eps S_j=p^2j^2A_j\mathfrak w_j$, exact division by
$A_j$ yields
\[
 (2j+1)^2L_{p,2j+1}
 =p^2j^2\mathfrak w_j+U^{\mathrm h}(j)-\eps.
\]
Insert Theorem~\ref{s6:thm:half} and~\eqref{s6:eq:full-input}, multiplying
only by the displayed integral factors, to obtain
\[
 U^{\mathrm h}(j)-\eps
 \equiv p^2E_{p-3}\{(2j+1)^2+4j^2\}\pmod{p^3}.
\]
For $j=0$, the statement is~\eqref{s6:eq:half-input}.
\end{proof}
The converse passage from~\eqref{s6:eq:half-block} to the normalized
theorem would require additional precision when $p\mid2j+1$.
Here the normalized theorem is established first, and the half-block
law follows by multiplication.
\section{Inverse-odd weights and Bernoulli residues}\label{sec:inverseodd}
\subsection{Statement and the different signs}
\begin{theorem}\label{thm:general}
Let $p\ge5$, $n\ge1$, and $x\in\Zp$ with $A_n(x')\ne0$. Then
\begin{equation}\label{eq:general}
 \frac{\calB_{pn}(x)-\calB_n(x')}{p^2n^2A_n(x')}
 \in\Zp,\qquad
 \frac{\calB_{pn}(x)-\calB_n(x')}{p^2n^2A_n(x')}
 \equiv-B_{p-2}(x)\pmod p.
\end{equation}
This includes $p\mid n$ and $p\mid A_n(x')$.
\end{theorem}

\begin{corollary}\label{cor:sun}
For every prime $p>3$ and every $n\ge1$, the three congruences
(2.4)--(2.6) of Conjecture 12 in~\cite{Sun19} hold. Equivalently,
\begin{equation}\label{eq:special}
 \frac{W_{pn}(x)-\eta_{p,x}W_n(x)}{p^2n^2A_n(x)}
 \equiv R_{p,x}\pmod p,
\end{equation}
where
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
$x$&$\eta_{p,x}$&$R_{p,x}$\\
\midrule
$1/3$&$(p/3)$&$-3B_{p-2}(1/3)$\\
$1/4$&$(-1/p)$&$-16E_{p-3}$\\
$1/6$&$(p/3)$&$-\frac{15}{2}B_{p-2}(1/3)$\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}

For these parameters $x'\in\{x,1-x\}$, so
$A_n(x')=A_n(x)$ and $W_n(x')=W_n(x)$. The correct sign is
\begin{equation}\label{eq:sign}
 \eta_{p,x}=\frac{1-2x'}{1-2x}.
\end{equation}
Indeed $\calB_N(1-x)=-\calB_N(x)$, whereas the unweighted finite sum is
symmetric. For $x=1/b$, the sign is $1$ if $p\equiv1\pmod b$ and $-1$
if $p\equiv-1\pmod b$. For $b=3,4,6$, respectively, these are the signs
in the table. Thus the signs for $x=1/4$ and $x=1/6$ differ from those
of the unweighted Dwork difference for a structural reason.

The exact binomial dictionary in
Section~\ref{s6:sec:unweighted} applies here as well. Consequently the normalizations in~\eqref{eq:special} are exactly the
three normalizations in Sun's statement; none is replaced by a unit
approximation.

\subsection{A half-product lemma retaining nonunit precision}
\begin{lemma}\label{lem:halfproduct}
Let $p\ge5$ and let $L$ be a positive odd integer divisible by $p$.
Put $t=v_p(L)$ and
\[
 H_L(a)=\prod_{\substack{1\le j\le(L-1)/2\\p\nmid j}}
       \left(1-\frac{p^2a^2}{j^2}\right).
\]
Then, coefficientwise,
\begin{equation}\label{eq:halfproduct}
 H_L(a)-1\in p^{t+2}\Rp[a].
\end{equation}
In particular, if $L=p(2R+1)$, then
$H_L(a)-1\in p^3(2R+1)\Rp[a]$.
\end{lemma}
\begin{proof}
For $m\ge1$ let $S_m(L)=\sum_{1\le j<L,\,p\nmid j}j^{-m}$.
We first establish
\begin{equation}\label{eq:powersums}
 v_p(S_m(L))\ge t-1\quad(m\ge1),\qquad v_p(S_2(L))\ge t.
\end{equation}
For $L=p^t$ and $t\ge2$, separate the $p$ lifts of a unit modulo
$p^{t-1}$. Binomial expansion gives
\[
 \sum_{u=0}^{p-1}(j+up^{t-1})^{-m}
 \equiv p j^{-m}\pmod{p^t}.
\]
The linear correction contains $p^{t-1}\sum u\in p^t\mathbb Z$, and
every higher correction contains $p^{2(t-1)}\in p^t\mathbb Z$.
Thus $S_m(p^t)\equiv pS_m(p^{t-1})\pmod{p^t}$.
At $t=1$ the first bound is immediate, while
$\sum_{j=1}^{p-1}j^{-2}\equiv0\pmod p$ follows from the finite-field
power sum since $p-1\nmid2$. Induction proves~\eqref{eq:powersums}
for powers of $p$. For general $L$, its $L/p^t$ blocks of length $p^t$
each give the same unit power sum modulo $p^t$, proving the same bounds.

Consider the full product
\[
 Q_L(a)=\prod_{\substack{1\le j<L\\p\nmid j}}
       \left(1-\frac{p^2a^2}{j^2}\right).
\]
Its formal logarithm is
\[
 \log Q_L(a)=-\sum_{r\ge1}\frac{p^{2r}}rS_{2r}(L)a^{2r}.
\]
The coefficient for $r=1$ has valuation at least $t+2$ by the second
bound in~\eqref{eq:powersums}. For $r\ge2$, its valuation is at least
$t-1+2r-v_p(r)\ge t+2$. Formal exponentiation preserves this ideal:
the $q$th term has valuation at least $q(t+2)-v_p(q!)\ge t+2$.
Consequently $Q_L-1\in p^{t+2}\Rp[a]$.

For each unit $j$, replacing $j$ by $L-j$ changes its factor by an
element of $p^{t+2}\Rp[a]$, because
$(L-j)^{-2}-j^{-2}\in p^t\Rp$.
Reflection around $L/2$ therefore gives
$Q_L\equiv H_L^2\pmod{p^{t+2}}$.
The series $H_L+1$ has constant term $2$, a unit, and is invertible in
$\Rp[[a]]$. It follows that $H_L-1\in p^{t+2}\Rp[[a]]$.
As $H_L$ is a polynomial, this is precisely~\eqref{eq:halfproduct}.
\end{proof}

\subsection{The boundary block congruence}
\begin{lemma}\label{lem:block}
Let $p\ge5$ and $R\ge0$. With all Pochhammer ratios interpreted after
exact cancellation, the expression
\begin{equation}\label{eq:blockdefinition}
 C_R(a)=(1-2pa)\sum_{s=0}^{p-1}
 \frac{A_{pR+s}(pa)}{A_R(a)(2pR+2s+1)}-\frac{1-2a}{2R+1}
\end{equation}
is a polynomial in $a$ and satisfies
\begin{equation}\label{eq:blockcongruence}
 C_R(a)\in p^3\Rp[a].
\end{equation}
No condition on $v_p(2R+1)$ is imposed.
\end{lemma}
\begin{proof}
Use the canceled products \eqref{eq:macro}--\eqref{eq:local}; they
show that \eqref{eq:blockdefinition} is a polynomial over $\mathbb Q$.
The macro estimate \eqref{eq:macromod} will be used throughout.

Set
\[
 \begin{gathered}
 h=(p-1)/2,\quad b=2R+1,\quad L=pb,\quad J=(L-1)/2,\\
 y=R+a,\qquad D=1-p(2y+1).
 \end{gathered}
\]
The summand $s=h$ is the only one whose weight has a nonunit denominator.
Using~\eqref{eq:macro}--\eqref{eq:local}, its full contribution, including
the factor $1-2pa$, is exactly
\begin{equation}\label{eq:central}
 \frac{K(a)}b H_L(a),\qquad
 K(a)=\frac{(1-2pa)(1-2a-b)}{D}.
\end{equation}
To check this formula, before cancellation the unit product runs over
$1\le j<J$, $p\nmid j$. Inserting its missing factor at $j=J$ replaces
$(1-pa/J)/J$ by $1/(J+pa)$, and
$2(J+pa)=-D$. The remaining numerator is
$2(R+a)=-(1-2a-b)$.

Now
\[
 K(a)-(1-2a)=\frac{b(p-1)}D.
\]
Lemma~\ref{lem:halfproduct} supplies the exact precision needed to divide
by $b$: $(H_L-1)/b\in p^3\Rp[a]$. Because $D$ has unit constant term,
it is invertible in $\Rp[[a]]$. Thus~\eqref{eq:central} yields
\begin{equation}\label{eq:centralmod}
 \frac{K(a)}bH_L(a)-\frac{1-2a}b
 \equiv\frac{p-1}D\pmod{p^3\Rp[[a]]}.
\end{equation}

For the noncentral summands, put $u_s=pR+s$ and
\[
 P_R=\sum_{\substack{1\le s<p\\s\ne h}}
       \frac1{u_s(2u_s+1)},\qquad
 Q_R=\sum_{\substack{1\le s<p\\s\ne h}}
       \frac1{u_s^2(2u_s+1)}.
\]
We need the elementary congruences
\begin{equation}\label{eq:harmonics}
 P_R\equiv4+2p\pmod{p^2},\qquad Q_R\equiv-12\pmod p.
\end{equation}
Here are details. Let $\hh_i=\sum_{s=1}^{p-1}s^{-i}$.
Finite-field power sums give $\hh_2\equiv0\pmod p$; pairing $s$ with
$p-s$ gives $2\hh_1\equiv-p\hh_2\pmod{p^2}$, hence $\hh_1\equiv0\pmod{p^2}$.
Therefore
\[
 \sum_{s=1}^{p-1}u_s^{-1}\equiv0\pmod{p^2},\qquad
 \sum_{s=1}^{p-1}u_s^{-2}\equiv0\pmod p.
\]
The shifted sum
$\sum_{0\le s<p,\,s\ne h}(u_s+1/2)^{-1}$ also vanishes modulo $p^2$.
Indeed, pair $s$ with $p-1-s$; the paired denominators sum to $L$.
Modulo $p$, the sum of the inverse squares over either half of these
pairs is half the complete nonzero-residue sum and hence is zero.
The sum of each reciprocal pair is $-L/(u_s+1/2)^2$ modulo $p^2$,
which proves the asserted vanishing.
Partial fractions now give
\[
 P_R\equiv-\frac1{u_h}+\frac1{pR+1/2}
 =\frac2{1-pb}+\frac2{1+2pR}\equiv4+2p\pmod{p^2},
\]
and
\[
 Q_R=\sum_{\substack{1\le s<p\\s\ne h}}u_s^{-2}-2P_R
 \equiv-4-8=-12\pmod p.
\]
This proves~\eqref{eq:harmonics}.

Every noncentral denominator is a unit. Equations~\eqref{eq:local}
and~\eqref{eq:macromod} therefore show that their combined contribution
to~\eqref{eq:blockdefinition}, before subtracting the short term, is
\begin{align*}
 &\frac{1-2pa}{1+2pR}
    +py\{P_R-paQ_R-2paP_R\}\\
 &\hspace{1cm}\equiv
 1-2py+4p^2Ry+4py+p^2y(2+4a)\pmod{p^3\Rp[a]}.
\end{align*}
The discarded local-product corrections contain $p^2$ and are multiplied
by $p$. On the other hand,~\eqref{eq:centralmod} gives
\[
 \frac{p-1}D\equiv-1-2py-2p^2y(2y+1)\pmod{p^3\Rp[a]}.
\]
Adding these two expressions gives zero, since
$4Ry+y(2+4a)-2y(2y+1)=0$.
We have proved~\eqref{eq:blockcongruence} in $\Rp[[a]]$; since the exact
expression is a polynomial, the conclusion holds in $\Rp[a]$ as stated.
\end{proof}

\subsection{Exact division and arbitrary residue nodes}
\begin{proof}[Proof of Theorem~\ref{thm:general}]
Treat $a$ as an indeterminate and define
\[
 F_n(a)=\calB_{pn}(pa)-\calB_n(a),\qquad
 P_n(a)=(a)_n(1-a)_n.
\]
For $0\le r<n$, Lemma~\ref{lem:adjacent} gives $F_n(-r)=0$.
At $a=1+r$, both weighted sums equal $-1$, because
$p(1+r)-1<pn$. Thus $F_n(1+r)=0$ as well. These $2n$ distinct roots
prove the exact divisibility
\begin{equation}\label{eq:divisibility}
 P_n\mid F_n\quad\hbox{in }\mathbb Q[a].
\end{equation}
The block lemma yields
\begin{align*}
 (n-1)!^2F_n(a)
 &=\sum_{R=0}^{n-1}
 \left(\frac{(n-1)!}{R!}\right)^2(a)_R(1-a)_R C_R(a)\\
 &\in p^3\Rp[a].
\end{align*}
The leading coefficient of $P_n$ is $(-1)^n$, a unit. Long division of $(n-1)!^2F_n(a)/p^3$ by $P_n$ stays in $\Rp[a]$;
its remainder is zero by~\eqref{eq:divisibility} and uniqueness over
$\mathbb Q$. Since $P_n=(n-1)!^2n^2A_n(a)$, we have proved
\begin{equation}\label{eq:boundary}
 b_0(n;a):=\frac{F_n(a)}{p^2n^2A_n(a)}\in p\Rp[a].
\end{equation}
This step is an exact coefficientwise argument, so no precision is lost
when $n$ or the final coefficient is a nonunit.

For $0\le d\le p-1$, put $z=-d+pa$ and
\[
 b_d(n;a)=\frac{\calB_{pn}(z)-\calB_n(a)}{p^2n^2A_n(a)}.
\]
For $1\le d\le p-1$, Lemma~\ref{lem:adjacent} gives
\begin{equation}\label{eq:brecurrence}
 b_d-b_{d-1}=\frac{2M_d(n;a)}{(-d+pa)(pn+d-pa)},
\end{equation}
where the exact ratio is
\begin{equation}\label{eq:md}
 M_d(n;a)=\frac{A_{pn}(-d+pa)}{A_n(a)}
 =M_n(a)\prod_{k=1}^d
       \frac{k+p(n-a)}{k-p(n+a)}.
\end{equation}
Formula~\eqref{eq:md} follows by successively shifting each Pochhammer
parameter; it is an identity of rational functions. Every denominator
in~\eqref{eq:brecurrence}--\eqref{eq:md} is a unit after specialization
$a\in\Zp$, since $1\le d,k\le p-1$.
By~\eqref{eq:macromod}, $M_d\equiv1\pmod p$.
Starting from~\eqref{eq:boundary}, we therefore obtain
\begin{equation}\label{eq:nodevalue}
 b_d(n;a)\in\Zp,\qquad
 b_d(n;a)\equiv-2\sum_{k=1}^d\frac1{k^2}\pmod p.
\end{equation}
No reflection is required: the recursion is valid up to the full residue
node $d=p-1$.

The Bernoulli recursion proves $B_j\in\Rp$ for $0\le j\le p-2$;
its only divisions are by $j+1<p$. In particular $B_{p-2}(X)\in\Rp[X]$.
For $r=p-2$, the generating series gives
$B_r(0)=0$ and $B_r(X+1)-B_r(X)=rX^{r-1}$.
Consequently
\[
 B_{p-2}(-d)\equiv2\sum_{k=1}^d\frac1{k^2}\pmod p.
\]
Specializing $a=x'$ and $d=\rho$, we have $z=x\equiv-d\pmod p$.
Combining this identity with~\eqref{eq:nodevalue} proves
Theorem~\ref{thm:general}.

\end{proof}
\subsection{The three special values}
For the three parameters, $1-2x$ is a $p$-adic unit. Thus
Theorem~\ref{thm:general} and~\eqref{eq:sign} give
\[
 \frac{W_{pn}(x)-\eta_{p,x}W_n(x)}{p^2n^2A_n(x)}
 \equiv-\frac{B_{p-2}(x)}{1-2x}\pmod p.
\]
At $x=1/3$ this is already the required expression.
For completeness, specialize the generating-function identities proved
in Section~\ref{s6:sec:euler}. For odd $m\ge3$, they read
\[
 \mathcal E_{m-1}(X)=\frac2m
    \{B_m(X)-2^m B_m(X/2)\},\qquad
 \mathcal E_{m-1}(1/2)=\frac{E_{m-1}}{2^{m-1}}.
\]
Since $B_m(1/2)=0$, substitution gives the exact identity
\[
 B_m(1/4)=-\frac{m}{2^{2m}}E_{m-1}.
\]
At $m=p-2$, Fermat's theorem reduces it to
$B_{p-2}(1/4)\equiv8E_{p-3}\pmod p$. Since $1-2(1/4)=1/2$,
the desired residue is $-16E_{p-3}$.

Bernoulli duplication and reflection give
\[
 B_m(1/6)+B_m(2/3)=2^{1-m}B_m(1/3),\qquad
 B_m(2/3)=-B_m(1/3).
\]
Hence $B_m(1/6)=(1+2^{1-m})B_m(1/3)$.
For $m=p-2$, the factor is congruent to $5$ modulo $p$.
Dividing by $1-2(1/6)=2/3$ gives the residue
$-15B_{p-2}(1/3)/2$, including $p=5$.
This completes the proof of Corollary~\ref{cor:sun}.

\section{Higher boundary expansions}\label{sec:highergroup}
\subsection{Two higher boundary congruences}\label{sec:higher}
The same proof mechanism yields higher precision at the boundary node,
which is useful for the more strongly normalized combination in Sun's
Conjecture 13. Put
\[
 g=\frac1{p^2}\sum_{j=1}^{p-1}\frac1j\in\Rp.
\]

\begin{theorem}\label{thm:higherboundary}
For every $n\ge1$, coefficientwise as a polynomial in $a$,
\begin{equation}\label{eq:higherboundary}
 b_0(n;a)\equiv-2p(3n+2a)g
 \begin{cases}
 \pmod{p^2\Rp[a]},&p\ge5,\\
 \pmod{p^3\Rp[a]},&p\ge7.
 \end{cases}
\end{equation}
In particular, these congruences remain valid at every specialization
$a\in\Zp$ for which the original quotient is defined.
\end{theorem}

We prove the stronger local statement, with the common scalar $g$,
\begin{equation}\label{eq:higherblock}
 C_R(a)\equiv-2p^3gK_R(a)
 \begin{cases}
 \pmod{p^4\Rp[a]},&p\ge5,\\
 \pmod{p^5\Rp[a]},&p\ge7,
 \end{cases}
\end{equation}
where
\begin{align}
 K_R(a)&=(3R+3+2a)(R+a)(R+1-a)-(3R+2a)R^2\label{eq:KR}\\
 &=6R^2+3R+(5R+3)a-(3R+1)a^2-2a^3.\notag
\end{align}
The proof below calibrates the finite harmonic sums that occur in the
expansion by exact terminating values, so no multiple-harmonic-sum
congruence is an external input.

\subsubsection{Uniform refinements of the two products}
Write $\hh_m=\sum_{j=1}^{p-1}j^{-m}$. Reflection $j\mapsto p-j$ gives
\begin{equation}\label{eq:highharm}
 \hh_2\equiv-2pg\pmod{p^2}\quad(p\ge5).
\end{equation}
For $p\ge7$, finite-field power sums give $\hh_4\in p\Rp$;
reflection gives $\hh_3\in p^2\Rp$, and the same reflection in $\hh_1$
improves~\eqref{eq:highharm} to a congruence modulo $p^3$.

For every positive integer $b$, let
$S_m(pb)=\sum_{1\le j<pb,\,p\nmid j}j^{-m}$. Block expansion gives
\begin{equation}\label{eq:uniformS2}
 \frac{S_2(pb)}b\equiv \hh_2
 \begin{cases}\pmod{p^2},&p\ge5,\\\pmod{p^3},&p\ge7.\end{cases}
\end{equation}
To justify division by a possibly nonunit $b$, the expansion term with
index $r\ge1$ is
\[
 (-1)^r(r+1)p^r \hh_{r+2}\sum_{u=0}^{b-1}u^r.
\]
For $r=1,2,3$, the power sums are respectively
$b(b-1)/2$, $b(b-1)(2b-1)/6$, and $b^2(b-1)^2/4$,
all in $b\Rp$. For every $r$, the elementary lift argument for complete
power sums gives
$v_p(\sum_{u=0}^{b-1}u^r)\ge v_p(b)-1$.
Indeed, for $b$ a power of $p$, split into the $p$ lifts of each residue
and induct; for general $b$, split into blocks of length $p^{v_p(b)}$.
These bounds, together with $\hh_3\in p\Rp$ for $p\ge5$ and the improved
valuations for $p\ge7$, prove~\eqref{eq:uniformS2}. The infinite
expansion converges coefficientwise $p$-adically.

When $b$ is odd, put $L=pb$, $t=v_p(L)$, and
$T_m(L)=\sum_{1\le j<L/2,\,p\nmid j}j^{-m}$.
Reflection gives $T_{2r}(L)\in p^{t-1}\Rp$ for every $r$.
For $p\ge7$, it gives $T_4(L)\in p^t\Rp$, because the complete fourth-power sum has valuation at least $t$.
Indeed, the lift induction in~\eqref{eq:powersums} applies unchanged
at order four, with base case $\hh_4\equiv0\pmod p$ for $p\ge7$.
Pairing the two half intervals then gives
$S_4(L)\equiv2T_4(L)\pmod{p^t}$, proving the assertion. Reflection and the split of
the full unit interval into even and odd integers give, respectively,
\[
 S_2(L)=2T_2+2LT_3+\cdots,\qquad
 S_2(L)=\tfrac12T_2+\tfrac L4T_3+\cdots.
\]
The omitted terms lie in $p^{t+1}\Rp$ for $p\ge5$, and in
$p^{t+2}\Rp$ for $p\ge7$. For the latter assertion the first omitted
term contains $L^2T_4$, of valuation at least $3t\ge t+2$, while all
later terms contain $L^3$. Solving the two equations yields
$T_2\equiv(7/2)S_2(L)$ at the stated precision. Dividing by $b$ and
using~\eqref{eq:uniformS2} gives
\[
 T_2(L)/b\equiv-7pg\pmod{p^2}\quad(p\ge5),
 \qquad T_2(L)/b\equiv-7pg\pmod{p^3}\quad(p\ge7).
\]
Formal logarithms, exactly as in Lemma~\ref{lem:halfproduct}, now give
\begin{align}
 M_R(a)&\equiv1+2p^3Ra^2g\pmod{p^sR\Rp[a]},\label{eq:macrohigh}\\
 H_{pb}(a)&\equiv1+7p^3ba^2g\pmod{p^sb\Rp[a]},\label{eq:halfhigh}
\end{align}
where $s=4$ for $p\ge5$, and $s=5$ for $p\ge7$.
For $R=0$, use $M_0=1$ exactly. The logarithmic $a^4$ term has the
required valuation from the fourth power sums; each later term has
$2r-v_p(r)\ge5$ for $r\ge3$. Exponentiation introduces no smaller
valuation. These estimates retain the factors $R$ and $b$, respectively.

\subsubsection{The finite rational expansions}
Retain $y=R+a$, $b=2R+1$, $D=1-p(2y+1)$, and $P_R,Q_R$ from the
proof of Lemma~\ref{lem:block}. For $p\ge5$,
\begin{align}
 P_R&\equiv4+2p+p^2(16R^2+8R+2-6bg)\pmod{p^3},\label{eq:Phigh}\\
 Q_R&\equiv-12-p(2g+16R+12)\pmod{p^2}.\label{eq:Qhigh}
\end{align}
For $p\ge7$, these refine to
\begin{align}
 P_R&\equiv4+2p+p^2(16R^2+8R+2-6bg)
                 +p^3(24R^2+12R+2)\pmod{p^4},\label{eq:Phigher}\\
 Q_R&\equiv-12-p(2g+16R+12)
                 +p^2(-80R^2-64R-16+12bg)\pmod{p^3}.\label{eq:Qhigher}
\end{align}
Here is a direct derivation, including the shifted sums. Let
\[
 U_m(R)=\sum_{s=1}^{p-1}(pR+s)^{-m},\qquad
 V_m(R)=\sum_{\substack{0\le s<p\\s\ne h}}(pR+s+1/2)^{-m}.
\]
Then $V_m(0)=2^mS_m(2p)-\hh_m$. Expansion in $pR$ using
\eqref{eq:highharm} and its refinement gives
\[
 U_1(R)\equiv p^2bg,\qquad V_1(R)\equiv7p^2bg,
\]
modulo $p^3$ for $p\ge5$ and modulo $p^4$ for $p\ge7$.
For example, $S_1(2p)=2\hh_1-p\hh_2+p^2\hh_3-\cdots\equiv4p^2g$,
so $V_1(0)\equiv7p^2g$; also $V_2(0)\equiv7\hh_2\equiv-14pg$.
The higher terms have the stated valuations. Finally,
\[
 P_R=U_1(R)-V_1(R)+\frac2{1-pb}+\frac2{1+2pR},
 \qquad Q_R=U_2(R)-\frac4{(1-pb)^2}-2P_R,
\]
and $U_2(R)\equiv-2pg$ modulo $p^2$, respectively $p^3$.
Expanding the two unit denominators proves every coefficient in
\eqref{eq:Phigh}--\eqref{eq:Qhigher}.

Define
\[
 T=\sum_{\substack{1\le s<p\\s\ne h}}
       \frac{\sum_{j=1}^{s-1}j^{-2}}{s(2s+1)}\in\Rp.
\]
The local product in~\eqref{eq:local} is
$1-p^2a^2\sum_{j=1}^{s-1}(pR+j)^{-2}$ modulo $p^4$;
its next term is multiplied by $p$ in the noncentral summand.
Using~\eqref{eq:macrohigh}--\eqref{eq:halfhigh}, the whole block modulo
$p^4$ is
\begin{align}
 C_R(a)\equiv{}&\frac{1-2pa}{1+2pR}+\frac{p-1}D
 +py\{P_R-pa(Q_R+2P_R)+2p^2a^2Q_R\}\notag\\
 &+p^3a^2g(2R-14y)-p^3ya^2T.\label{eq:blockexpand4}
\end{align}
Substitution of~\eqref{eq:Phigh}--\eqref{eq:Qhigh}, followed by
polynomial collection, gives
\begin{equation}\label{eq:blockunknown4}
 C_R(a)\equiv-2p^3gK_R(a)-p^3a^2(R+a)(T+32+18g)\pmod{p^4}.
\end{equation}
For clarity, one can collect the powers of $p$ before factoring the
polynomial in $R,a$. In \eqref{eq:blockexpand4}, the coefficients of
$p^0,p^1,p^2$ are all zero. Its coefficient of $p^3$, after inserting
\eqref{eq:Phigh}--\eqref{eq:Qhigh}, has the following complete list
of nonzero monomial coefficients:
\[
\begin{array}{c|rrrrrrr}
\text{monomial}&R^2&R&aR&a&a^2&a^2R&a^3\\\hline
\text{coefficient}&-12g&-6g&-10g&-6g&2g&-T-32-12g&-T-32-14g.
\end{array}
\]
Using the expanded expression for $K_R$ in \eqref{eq:KR}, this is
exactly $-2gK_R-a^2(R+a)(T+32+18g)$, which proves the collection
in \eqref{eq:blockunknown4}.

At $R=0,a=1$, the exact terminating identity gives
$C_0(1)=\calB_p(p)+1=0$, while $K_0(1)=0$.
Consequently
\begin{equation}\label{eq:Tcalibration}
 T+32+18g\equiv0\pmod p.
\end{equation}
This proves~\eqref{eq:higherblock} modulo $p^4$ for every $p\ge5$.
In particular $\tau=(T+32+18g)/p$ is a well-defined element of $\Rp$.

\subsubsection{One further power, calibrated by two more terminating values}
Suppose now that $p\ge7$. Introduce the rational function
\[
 \mathcal T(v)=\sum_{\substack{1\le s<p\\s\ne h}}
  \frac{\sum_{j=1}^{s-1}(v+j)^{-2}}{(v+s)(2v+2s+1)},
\]
whose denominators at $v=0$ are all units. Put
\[
 D_T=\mathcal T'(0),\qquad
 U=\sum_{\substack{1\le s<p\\s\ne h}}
       \frac{\sum_{j=1}^{s-1}j^{-2}}{s^2(2s+1)}.
\]
Thus $\mathcal T(pR)\equiv T+pRD_T\pmod{p^2}$.
Keeping one more power of $p$ in~\eqref{eq:blockexpand4} yields
\begin{align}
 C_R(a)\equiv{}&\frac{1-2pa}{1+2pR}+\frac{p-1}D
 +py\{P_R-pa(Q_R+2P_R)+2p^2a^2Q_R\}\notag\\
 &+p^3a^2g(2R-14y)+p^4a^2yg(4R-14b)\notag\\
 &-p^3ya^2T-p^4Rya^2D_T+p^4ya^3(2T+U)\pmod{p^5}.
 \label{eq:blockexpand5}
\end{align}
To account for the product terms explicitly, multiplication by
$M_R=1+2p^3Ra^2g$ adds $2p^3Ra^2g(1+2py)$ to the noncentral block.
The central term is $(p-1)/D+7p^3a^2gK(a)$, with
$K(a)\equiv-2y-2pby\pmod{p^2}$. Their sum gives the two product
corrections displayed. The last three terms are the local-prefix-product
correction and its first Taylor term. Its next elementary-symmetric
term contains $p^4$ and is multiplied by $p$, so it vanishes modulo $p^5$.

Insert $T=-32-18g+p\tau$ and
\eqref{eq:Phigher}--\eqref{eq:Qhigher}. Direct collection, which the
program \path{check_block_algebra.py} repeats coefficient by coefficient,
gives
\begin{equation}\label{eq:threeconstants}
 C_R(a)\equiv-2p^3gK_R(a)-p^4a^2(a+R)\{a\alpha+R\beta+\gamma\}
 \pmod{p^5},
\end{equation}
where the three $p$-integral constants, independent of $R$ and $a$, are
\[
 \alpha=36g-U+80,\qquad
 \beta=D_T+24g+80,\qquad
 \gamma=\tau+18g+48.
\]
More explicitly, after $T=-32-18g+p\tau$ is substituted, the
coefficients of $p^0,p^1,p^2$ in \eqref{eq:blockexpand5} vanish and
the coefficient of $p^3$ is $-2gK_R$. The entire coefficient of
$p^4$ is
\begin{align*}
 &(U-36g-80)a^4
 +(U-D_T-60g-160)a^3R
 -(D_T+24g+80)a^2R^2\\
 &\hspace{15mm}-(\tau+18g+48)(a^3+a^2R).
\end{align*}
Factoring out $-a^2(a+R)$ gives
$a(36g-U+80)+R(D_T+24g+80)+(\tau+18g+48)$.
This verifies every coefficient in \eqref{eq:threeconstants}.

Three exact terminating evaluations now show that all vanish modulo $p$.
First, $C_0(1)=K_0(1)=0$ gives $\alpha+\gamma\equiv0\pmod p$.
Next, the exact blocking identity
\[
 F_2(a)=C_0(a)+a(1-a)C_1(a)
\]
has $F_2(-1)=0$. The $K_R$ terms telescope to zero there by
\eqref{eq:KR}. The $R=1$ correction has factor $a+R=0$, while the
$R=0$ correction is $p^4(-\alpha+\gamma)$. Thus
$-\alpha+\gamma\equiv0\pmod p$, whence
$\alpha\equiv\gamma\equiv0\pmod p$.
Finally $F_2(2)=0$; the remaining correction is $24p^4\beta$.
Since $24$ is a unit for $p\ge7$, we get $\beta\equiv0\pmod p$.
Equation~\eqref{eq:threeconstants} proves~\eqref{eq:higherblock}
modulo $p^5$.

\subsubsection{Exact summation and division}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:higherboundary}]
The definition of $K_R$ gives the exact telescoping identity
\[
 A_R(a)K_R(a)
 =(3R+3+2a)(R+1)^2A_{R+1}(a)-(3R+2a)R^2A_R(a).
\]
Summing yields $(3n+2a)n^2A_n(a)$. Let $s=4$ or $5$ at the applicable
prime. Multiply the error after summing~\eqref{eq:higherblock} by
$(n-1)!^2$; it lies in $p^s\Rp[a]$.
The exact error is divisible by $P_n$, because both $F_n$ and its
explicit approximant are divisible by $P_n$ after multiplication by
$(n-1)!^2$. Monic long division therefore keeps the quotient in
$p^s\Rp[a]$. Isolating the already explicit factor $p^2$ proves
Theorem~\ref{thm:higherboundary}. This again imposes no unit restriction
on $n$ or $A_n(a)$.
\end{proof}
\subsection{An unweighted boundary formula with the same normalization}
For subsequent boundary calculations we use the short notation
$w_d(n;a)=\mathfrak w_d(n;a)$ from~\eqref{s6:eq:oriented-w}, namely
\[
 w_d(n;a)=\frac{S_{pn}(-d+pa)-(-1)^dS_n(a)}{p^2n^2A_n(a)}.
\]
The following lower-precision argument includes $p=5$, which is
outside the range of the cubic boundary formula. We retain that
branch explicitly.

\begin{proposition}\label{prop:unweightedboundary}
For every $n\ge1$, coefficientwise in $\Rp[a]$,
\begin{equation}\label{eq:unweightedlow}
 w_0(n;a)\equiv p(n+3a)g
 \begin{cases}\pmod{p^2},&p\ge5,\\ \pmod{p^3},&p\ge7.\end{cases}
\end{equation}
The quotients here have their removable polynomial extensions.
\end{proposition}
\begin{proof}
Put $\hh_r=\sum_{s=1}^{p-1}s^{-r}$ and
$\mu_{ij}=\sum_{1\le r<s<p}r^{-i}s^{-j}$.
Finite-field power sums and reflection give
\[
 \hh_1=p^2g,\qquad \hh_2\equiv-2pg\pmod{p^2},\qquad
 \hh_3\equiv0\pmod p \quad(p\ge5).
\]
For $p\ge7$ these sharpen to $\hh_2\equiv-2pg\pmod{p^3}$,
$\hh_3\equiv0\pmod{p^2}$, and $\hh_4\equiv0\pmod p$.
Moreover $\mu_{22}=(\hh_2^2-\hh_4)/2\equiv0\pmod p$ in the latter
range. Reflection interchanges $\mu_{31}$ and $\mu_{13}$ modulo $p$,
while their sum is $\hh_3\hh_1-\hh_4\equiv0$; hence $\mu_{31}\equiv0$.

The common adjacent and terminating identities
\eqref{eq:adjacent}--\eqref{eq:termination} give $S_p(p)=1$. For $1\le k<p$,
\[
 A_k(T)=\left(\frac T k-\frac{T^2}{k^2}\right)
         \prod_{r<k}\left(1-\frac{T^2}{r^2}\right).
\]
Thus
\[
 S_p(T)=1+T\hh_1-T^2\hh_2-T^3\mu_{21}+T^4\mu_{22}+O(T^5),
\]
with a coefficientwise integral remainder. Evaluating at $T=p$ gives
\begin{equation}\label{eq:mu21calibration}
 \mu_{21}\equiv3g\pmod p\quad(p\ge5),\qquad
 \mu_{21}\equiv3g\pmod{p^2}\quad(p\ge7).
\end{equation}

Define the unweighted block polynomial
$U_R(a)=\sum_{s=0}^{p-1}A_{pR+s}(pa)/A_R(a)$, after cancellation.
Use the exact macro and local products established above. Set
$\hh_j(R)=\sum_{s=1}^{p-1}(pR+s)^{-j}$ and define $\mu_{ij}(R)$
by shifting both denominators by $pR$. For $p\ge5$,
\[
 \hh_1(R)\equiv \hh_1-pR\hh_2\pmod{p^3},\quad
 \hh_2(R)\equiv \hh_2\pmod{p^2},\quad
 \mu_{21}(R)\equiv\mu_{21}\pmod p.
\]
For $p\ge7$ their respective precisions improve to $p^4,p^3,p^2$;
the last improvement follows from
$\mu_{21}(R)\equiv\mu_{21}-pR(2\mu_{31}+\mu_{22})\pmod{p^2}$.
Also $\mu_{22}(R)\equiv0\pmod p$ in this range.
For $s=4$ when $p\ge5$, or $s=5$ when $p\ge7$, the macro product is
\[
 M_R(a)\equiv1-p^2a^2R\hh_2\pmod{p^s\Rp[a]}.
\]
For clarity, this weaker version of \eqref{eq:macrohigh} also follows
by multiplying its $R$ length-$p$ unit blocks: each linear correction
is $-p^2a^2\hh_2$, the quadratic correction has $p^4(\hh_2^2-\hh_4)/2$,
and corrections between distinct blocks have $p^6$.

Expand the local product and sum over its noncentral indices (there
is no weighted denominator in $U_R$). Modulo $p^s\Rp[a]$ the result is
\begin{align}
 U_R(a)-1\equiv{}&p(R+a)\hh_1
 -p^2\{(R+a)^2+a^2R\}\hh_2
 -p^3a^2(R+a)\mu_{21}\notag\\
 \equiv{}&p^3g P_2(R,a),\label{eq:unweightedblock}
\end{align}
where
\begin{align*}
 P_2(R,a)&=2R^2+(1+4a-a^2)R+a+2a^2-3a^3\\
 &=(R+a)(R+1-a)(R+1+3a)-R^2(R+3a).
\end{align*}
The only local term of the next displayed degree is
$p^4a^3(R+a)\mu_{22}(R)$; it is already zero modulo $p^4$,
and is zero modulo $p^5$ for $p\ge7$. The remaining local terms
have $p^5$, and macro--local cross terms have $p^6$. This accounts
for the error at both claimed precisions.

Multiplication by $A_R(a)$ and summation telescope the last expression
to $(n+3a)n^2A_n(a)$. Set
$F_n^S=S_{pn}(pa)-S_n(a)$. Its exact terminating values at
$a=-r,1+r$ for $0\le r<n$ show that
$P_n(a)=(a)_n(1-a)_n$ divides $F_n^S$ in $\mathbb Q[a]$.
Multiplying the summed error by $(n-1)!^2$ makes all its coefficients
belong to $p^s\Rp$. The approximant is also divisible by $P_n$.
Division by the polynomial $P_n$, whose leading coefficient is $\pm1$,
therefore retains $p^s$. Dividing the isolated factor $p^2$ proves
\eqref{eq:unweightedlow}, with no restriction on $n$ or $A_n(a)$.
\end{proof}

\subsection{A cubic boundary law modulo the fourth power}\label{sec:cubic}
The preceding argument extends one step further. Throughout this
section $p\ge7$, and we write
\[
 g=\frac{\hh_1}{p^2},\qquad \ell=\frac{\hh_4}{p},\qquad
 G(n,a)=15n^3+13n^2a+5na^2+4a^3-3n-2a.
\]
Both $g$ and $\ell$ belong to $\Rp$.

\begin{theorem}\label{thm:cubicboundary}
For every prime $p\ge7$ and every $n\ge1$, coefficientwise,
\begin{equation}\label{eq:cubicboundary}
 b_0(n;a)\equiv-2p(3n+2a)g+\frac{p^3\ell}{2}G(n,a)
 \pmod{p^4\Rp[a]}.
\end{equation}
The assertion includes all nonunit truncation multipliers and terminal
coefficients. No multiple-harmonic-sum evaluation is an external input.
\end{theorem}

\subsubsection{The products with one more retained coefficient}
Reflection and the finite-field power sums give
\begin{equation}\label{eq:harmoniccubic}
 \begin{gathered}
 \hh_2\equiv-2pg+\tfrac12p^3\ell\pmod{p^4},\qquad
 \hh_3\equiv-\tfrac32p^2\ell\pmod{p^3},\\
 \hh_4=p\ell,\qquad \hh_5\equiv0\pmod p.
 \end{gathered}
\end{equation}
Indeed $\hh_3\equiv-(3p/2)\hh_4\pmod{p^3}$ follows by reflection,
and $\hh_2=-2\hh_1/p-p\hh_3-p^2\hh_4-\cdots$ gives the first formula.
The block expansion used in~\eqref{eq:uniformS2} now gives, for every
positive integer $b$,
\begin{equation}\label{eq:fullcubic}
 \frac{S_2(pb)}b\equiv-2pg+p^3\ell(b^2-1/2)\pmod{p^4},
 \qquad \frac{S_4(pb)}b\equiv p\ell\pmod{p^2}.
\end{equation}
The power sums for expansion indices $1,2,3,4$ have denominators
$2,6,4,30$, all units for $p\ge7$. For indices at least $5$, the bound
$v_p(\sum_{u<b}u^r)\ge v_p(b)-1$ makes the error divisible by $p^4b$.
For the first congruence, the three retained terms in $S_2$ are
$b\hh_2-2p\hh_3b(b-1)/2+3p^2\hh_4b(b-1)(2b-1)/6$.
Substitution of~\eqref{eq:harmoniccubic} gives precisely
\eqref{eq:fullcubic}. This also verifies that division by a nonunit
$b$ has been justified.

For odd $b$, let $L=pb$, $t=v_p(L)$, and retain the half sums $T_m(L)$.
Reflection and the split into even and odd units give, modulo $p^{t+1}$,
\[
 S_4=2T_4+4LT_5,\qquad S_4=\tfrac18T_4+\tfrac L8T_5.
\]
The first omitted term contains $L^2T_6$, whose valuation is at least
$3t-1\ge t+1$. Solving gives
$T_4\equiv(31/2)S_4$ and $LT_5\equiv-(15/2)S_4$ at this precision.
Similarly, modulo $p^{t+3}$,
\begin{align*}
 S_2&=2T_2+2LT_3+3L^2T_4+4L^3T_5,\\
 S_2&=\tfrac12T_2+\tfrac L4T_3+\tfrac{3L^2}{16}T_4
                              +\tfrac{L^3}{8}T_5.
\end{align*}
Their first omitted term contains $L^4T_6$, of valuation at least
$5t-1\ge t+3$. Solving and substituting the fourth-power formulas yields
$T_2\equiv(7/2)S_2+(3/8)L^2S_4\pmod{p^{t+3}}$. Consequently
\[
 \frac{T_2(L)}b\equiv-7pg+p^3\ell(31b^2/8-7/4)\pmod{p^4},\qquad
 \frac{T_4(L)}b\equiv\tfrac{31}{2}p\ell\pmod{p^2}.
\]
Formal logarithms therefore give the uniform coefficientwise formulas
\begin{align}
 M_R(a)&\equiv1+2p^3Ra^2g
  -p^5Ra^2\ell(R^2-1/2+a^2/2)\pmod{p^6R\Rp[a]},\label{eq:macrocubic}\\
 H_{pb}(a)&\equiv1+7p^3ba^2g
  -p^5b\ell\{a^2(31b^2/8-7/4)+31a^4/4\}
                                  \pmod{p^6b\Rp[a]}.\label{eq:halfcubic}
\end{align}
For $R=0$, use the exact identity $M_0=1$.
The degree-six logarithmic term is already in the stated error ideal,
including at $p=7$: its unit power sum has valuation at least
$v_p(R)$ or $v_p(b)$. Higher terms and products of two logarithms also
belong to the error ideals.

\subsubsection{The six remaining block coefficients}
The ordinary rational sums refine to
\begin{align}
 P_R\equiv{}&\frac2{1-pb}+\frac2{1+2pR}-6p^2bg
             +p^4\ell b(15R^2+15R+6)\pmod{p^5},\label{eq:Pcubic}\\
 Q_R\equiv{}&-2pg+p^3\ell(3R^2+3R+1/2)
             -\frac4{(1-pb)^2}-2P_R\pmod{p^4}.\label{eq:Qcubic}
\end{align}
For a direct verification, expansion gives
\[
 U_1(R)\equiv p^2bg-\tfrac12p^4\ell R(R+1)b\pmod{p^5},\quad
 U_2(R)\equiv-2pg+p^3\ell(3R^2+3R+1/2)\pmod{p^4}.
\]
The exact even--odd identity
\[
 V_m(R)=2^m\{U_m(2R)+U_m(2R+1)\}-U_m(R)
\]
then proves~\eqref{eq:Pcubic}--\eqref{eq:Qcubic}.

Retain $\mathcal T(v)$ and introduce
\[
 \mathcal U(v)=\sum_{\substack{1\le s<p\\s\ne h}}
 \frac{\sum_{j=1}^{s-1}(v+j)^{-2}}{(v+s)^2(2v+2s+1)},
 \quad E_T=\mathcal T''(0)/2,\quad D_U=\mathcal U'(0),
\]
\[
 V=\sum_{\substack{1\le s<p\\s\ne h}}
 \frac{\sum_{1\le i<j<s}(ij)^{-2}}{s(2s+1)}.
\]
All these rational quantities are $p$-integral. The calibration in the
previous section also proved that
\[
 t_2=\frac{T+32+18g+p(18g+48)}{p^2},\quad
 u_1=\frac{U-36g-80}{p},\quad
 d_1=\frac{D_T+24g+80}{p}
\]
are $p$-integral; here $T=\mathcal T(0)$ and $U=\mathcal U(0)$.

For a polynomial $f(R)$ define
\[
 \mathcal D_a f(R)=(R+a)(R+1-a)f(R+1)-R^2f(R).
\]
Thus $K_R=\mathcal D_a(3R+2a)$; put $J_R=\mathcal D_aG(R,a)$.
Expansion of the exact block through $p^5$, which has 54 monomials and is
repeated by \path{check_block_algebra.py}, gives
\begin{equation}\label{eq:sixconstants}
 C_R\equiv-2p^3gK_R+\frac{p^5\ell}{2}J_R
              -p^5a^2(a+R)Q(R,a)\pmod{p^6},
\end{equation}
where $Q(R,a)=Aa^2+BaR+Ca+D_2R^2+ER+F$ and
\begin{align*}
 A&=72g-35\ell/2-V+192,&B&=96g-D_U+288,\\
 C&=64g-\ell/2-u_1+160,&D_2&=E_T+48g-75\ell/2+352,\\
 E&=d_1+4g-39\ell+320,&F&=t_2-10g-29\ell/4+80.
\end{align*}
For complete verification of this collection, the uncollected expression
for $C_R$ modulo $p^6$ is
\begin{align}
 &\frac{1-2pa}{1+2pR}+\frac{p-1}D
       +py\{P_R-pa(Q_R+2P_R)+2p^2a^2Q_R\}\notag\\
 &\quad+p^3a^2g(2R-14y)+p^4a^2yg(4R-14b)
       +p^5a^2y(2y+1)g(4R-14b)\notag\\
 &\quad+p^5\ell\{-Ra^2(R^2-1/2+a^2/2)
       +2ya^2(31b^2/8-7/4)+31ya^4/2\}\notag\\
 &\quad-p^3ya^2T-p^4Rya^2D_T-p^5R^2ya^2E_T\notag\\
 &\quad+p^4ya^3(2T+U)+p^5Rya^3(D_U+2D_T)
       -2p^5ya^4U+p^5ya^4V.\label{eq:blockexpand6}
\end{align}
The middle lines come from~\eqref{eq:macrocubic}--\eqref{eq:halfcubic}.
The last lines are the first two elementary-symmetric terms of the local
prefix product and use
$\mathcal T(pR)=T+pRD_T+p^2R^2E_T\pmod{p^3}$ and
$\mathcal U(pR)=U+pRD_U\pmod{p^2}$.
The next prefix-product term contains $p^6$ and the additional local
factor $p$. Substitution of~\eqref{eq:Pcubic}--\eqref{eq:Qcubic} and
the definitions of $t_2,u_1,d_1$ into~\eqref{eq:blockexpand6} gives
exactly~\eqref{eq:sixconstants}.

\subsubsection{Five terminating constraints}
The exact identities $F_n(a)=\sum_{R<n}A_R(a)C_R(a)$ vanish at
$a=-r,1+r$, $0\le r<n$. The $K_R$ and $J_R$ terms in
\eqref{eq:sixconstants} telescope to multiples of $n^2A_n(a)$,
and therefore vanish at these evaluations as well. After removing
the explicit factor $p^5$, the following are the remaining constraints
modulo $p$:
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Exact evaluation&Consequence\\
\midrule
$F_1(1)=0$&$A+C+F=0$\\
$F_2(-1)=0$&$A-C+F=0$\\
$F_2(2)=0$&$2A+2B+D_2+E=0$ after $C=0,F=-A$\\
$F_3(-2)=0$&$2A-2B+D_2+E=0$ after the same substitution\\
$F_3(3)=0$&$540D_2=0$ after the preceding substitutions\\
\bottomrule
\end{tabular}
\end{center}
These numerical coefficients can be checked directly from
$A_1(-1)=-2$, $A_1(2)=-2$, and
$(A_0,A_1,A_2)(-2)=(1,-6,6)=(A_0,A_1,A_2)(3)$.
Since $2$, $4$, and $540$ are units for $p\ge7$, they imply
\[
 C=B=D_2=0,\qquad F=-A,\qquad E=-2A\pmod p.
\]
Thus $Q(R,a)\equiv A(a^2-2R-1)\pmod p$. The last expression
also telescopes, because
\[
 a^2(a+R)(a^2-2R-1)=-\mathcal D_a\{a^2(R+a)\}.
\]
Let $\lambda$ be the residue of $A$ modulo $p$. Exact summation and
monic division, with precisely the same factorial clearing as before,
therefore prove the uniform intermediate formula
\begin{equation}\label{eq:lambdalaw}
 b_0(n;a)\equiv-2p(3n+2a)g
  +p^3\{\ell G(n,a)/2+\lambda a^2(n+a)\}\pmod{p^4\Rp[a]}.
\end{equation}
No restriction on $n$ has been made. The error before division lies
in $p^6\Rp[a]$ after multiplication by $(n-1)!^2$ and is exactly
divisible by $P_n$.

\subsubsection{Antisymmetry removes the last constant}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:cubicboundary}]
The exact antisymmetry $\calB_N(1-x)=-\calB_N(x)$ gives
$b_{p-1}(n;1-a)=-b_0(n;a)$. Combining it with
\eqref{eq:brecurrence} yields
\begin{equation}\label{eq:antisymboundary}
 b_0(n;a)+b_0(n;1-a)
 =-\sum_{d=1}^{p-1}
 \frac{2M_d(n;1-a)}{(-d+p(1-a))(pn+d-p(1-a))}.
\end{equation}
Take $a=1/2$ and the positive integer $n=p^3$.
The uniform formula~\eqref{eq:lambdalaw} is already proved for this
nonunit multiplier, and $A_n(1/2)\ne0$.
Since $pn=p^4$, the product formulas give $M_d(n;1/2)\equiv1\pmod{p^4}$.
The right side of~\eqref{eq:antisymboundary} is consequently
\[
 2\sum_{d=1}^{p-1}\frac1{(d-p/2)^2}
 \equiv2\hh_2+2p\hh_3+\tfrac32p^2\hh_4
 \equiv-4pg-\tfrac12p^3\ell\pmod{p^4},
\]
by~\eqref{eq:harmoniccubic}. On the other hand,
\eqref{eq:lambdalaw} gives its left side as
\[
 -4pg+p^3\{-\ell/2+\lambda/4\}\pmod{p^4}.
\]
Thus $\lambda\equiv0\pmod p$, proving
Theorem~\ref{thm:cubicboundary}. This also proves the stronger local law
\[
 C_R\equiv-2p^3gK_R+\frac{p^5\ell}{2}\mathcal D_aG(R,a)
                 \pmod{p^6\Rp[a]}
\]
for every $R\ge0$, including nonunit central denominators.
The use of $n=p^3$ is a single exact specialization of a previously
proved uniform congruence; no interchange of a limit and a finite sum
occurs.

\end{proof}
\subsection{An unweighted companion boundary law}\label{sec:unweighted}
The same elementary products give the unweighted comparison needed for
Sun's Conjecture 13. Write
\[
 S_N(x)=\sum_{k=0}^{N-1}A_k(x),\qquad
 w_0(n;a)=\frac{S_{pn}(pa)-S_n(a)}{p^2n^2A_n(a)},
\]
\[
 G_S(n,a)=2n^3+10n^2a+11na^2+15a^3-2n-6a.
\]

\begin{theorem}\label{thm:unweightedboundary}
For every prime $p\ge7$ and every $n\ge1$, coefficientwise,
\begin{equation}\label{eq:unweightedboundary}
 w_0(n;a)\equiv p(n+3a)g-\frac{p^3\ell}{8}G_S(n,a)
                         \pmod{p^4\Rp[a]}.
\end{equation}
The normalized quotient is interpreted as its polynomial continuation
at removable parameters; at every parameter with nonzero original
denominator, the statement applies directly. There is no unit condition
on $n$ or $A_n(a)$.
\end{theorem}

\subsubsection{Divisibility and the complete double sums}
The terminating identity \eqref{eq:termination} and symmetry give
the exact divisibility $P_n\mid F_n^S$ already proved in
\eqref{s6:eq:division}. This is the divisibility used below.

Define the canceled block
\[
 \mathcal U_R(a)=\sum_{s=0}^{p-1}\frac{A_{pR+s}(pa)}{A_R(a)}-1.
\]
Let
\[
 \mathcal X(v)=\sum_{1\le i<j<p}\frac1{(v+i)^2(v+j)},\qquad
 \mathcal Y(v)=\sum_{1\le i<j<p}\frac1{(v+i)^2(v+j)^2},
\]
and put $X=\mathcal X(0)$, $Y=\mathcal Y(0)$,
$e=\mathcal X''(0)/2$, and
\[
 z=\sum_{1\le i<j<k<p}\frac1{i^2j^2k}.
\]
If $\mathcal \hh_m(v)=\sum_{j=1}^{p-1}(v+j)^{-m}$, then
$\mathcal Y(v)=(\mathcal \hh_2(v)^2-\mathcal \hh_4(v))/2$. Therefore
\begin{equation}\label{eq:Yfacts}
 Y\equiv-p\ell/2\pmod{p^2},\qquad \mathcal Y'(0)\equiv0\pmod p.
\end{equation}
Moreover $\mathcal X'(0)\equiv0\pmod p$. To verify the latter without
an external multiple-sum formula, write
$H(r,s)=\sum_{i<j}i^{-r}j^{-s}$. Then
$\mathcal X'(0)=-2H(3,1)-H(2,2)$.
Reversal gives $H(3,1)\equiv H(1,3)\pmod p$, while expansion of the
product gives $H(3,1)+H(1,3)=\hh_3\hh_1-\hh_4\equiv0\pmod p$.
Also $H(2,2)=Y\equiv0\pmod p$ by~\eqref{eq:Yfacts}.
Thus $\xi=\mathcal X'(0)/p$ is $p$-integral.

The exact local product formula~\eqref{eq:local} gives, modulo $p^6$,
\begin{align}
 \mathcal U_R(a)\equiv{}&M_R(a)-1+py\{U_1(R)-paU_2(R)\}\notag\\
 &-p^3ya^2\mathcal X(pR)+p^4ya^3\mathcal Y(pR)+p^5ya^4z,
 \label{eq:unweightedblockraw}
\end{align}
where $y=R+a$. No omitted macro cross term contributes: the nonconstant
local sum starts at $p^3$, while $M_R-1$ starts at $p^3$.
The required ordinary sums and macro product have all been proved above:
\begin{align*}
 U_1(R)&\equiv p^2(2R+1)g
              -\tfrac12p^4\ell R(R+1)(2R+1)\pmod{p^5},\\
 U_2(R)&\equiv-2pg+p^3\ell(3R^2+3R+1/2)\pmod{p^4},\\
 M_R(a)&\equiv1+2p^3Ra^2g
              -p^5Ra^2\ell(R^2-1/2+a^2/2)\pmod{p^6}.
\end{align*}
At $R=0,a=1$, exact termination gives
$\mathcal U_0(1)=S_p(p)-1=0$. Substitution in
\eqref{eq:unweightedblockraw} therefore yields
\[
 X\equiv3g+pY+p^2(z-\ell/2)
       \equiv3g+p^2(z-\ell)\pmod{p^3}.
\]
Consequently
\[
 \mathcal X(pR)\equiv3g+p^2(z-\ell)+p^2R\xi+p^2R^2e\pmod{p^3},
 \qquad \mathcal Y(pR)\equiv-p\ell/2\pmod{p^2}.
\]

\subsubsection{Two terminating values and one remaining constant}
Put $K_R^S=\mathcal D_a(R+3a)$ and
$J_R^S=\mathcal D_aG_S(R,a)$. Collection of
\eqref{eq:unweightedblockraw}, also repeated by
\path{check_block_algebra.py}, gives
\begin{align}
 \mathcal U_R(a)\equiv{}&p^3gK_R^S-\frac{p^5\ell}{8}J_R^S\notag\\
 &+p^5a^2(a+R)\{A(a^2-1)+BR^2+CR\}\pmod{p^6},
 \label{eq:unweightedthree}
\end{align}
where
\[
 A=z-15\ell/8,\qquad B=-e-5\ell/4,\qquad C=\ell/4-\xi.
\]
For explicit verification, the uncollected coefficient of $p^5$ is
\begin{align*}
 &-\ell Ra^2(R^2-1/2+a^2/2)\\
 &\quad-\ell(R+a)\{R(R+1)(2R+1)/2+a(3R^2+3R+1/2)\}\\
 &\quad-(R+a)a^2(z-\ell)-R(R+a)a^2\xi-R^2(R+a)a^2e\\
 &\quad-\tfrac12\ell(R+a)a^3+(R+a)a^4z.
\end{align*}
Subtracting $-(\ell/8)J_R^S$ factors exactly as the second line
of~\eqref{eq:unweightedthree}.

The exact block identity $F_n^S=\sum_{R<n}A_R\mathcal U_R$ vanishes
at the terminating parameters. Both explicit terms in
\eqref{eq:unweightedthree} telescope to multiples of $n^2A_n$,
so vanish there as well. At $n=2,a=2$, the residual gives
$-24(2A+B+C)=0\pmod p$, hence $C=-2A-B\pmod p$.
At $n=3,a=3$, the remaining residual is $540B=0\pmod p$.
Thus $B=0,C=-2A\pmod p$, since $p\ge7$.
Using $a^2(a+R)(a^2-2R-1)=-\mathcal D_a\{a^2(R+a)\}$,
exact summation and monic division now give, uniformly for all $n$,
\begin{equation}\label{eq:unweightedA}
 w_0(n;a)\equiv p(n+3a)g-\frac{p^3\ell}{8}G_S(n,a)
                         -p^3Aa^2(n+a)\pmod{p^4\Rp[a]}.
\end{equation}
The factorial clearing and division are identical to those in the
weighted argument. In particular, this formula is already proved at
nonunit multipliers before the next specialization is made.

\subsubsection{Symmetry fixes the last constant}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:unweightedboundary}]
Define
\[
 w_d(n;a)=\frac{S_{pn}(-d+pa)-(-1)^dS_n(a)}{p^2n^2A_n(a)}.
\]
The telescoping identity established in the proof of
Lemma~\ref{lem:adjacent} gives
$w_d+w_{d-1}=R_d$, where $R_d$ is the right side
of~\eqref{eq:brecurrence}. The symmetry of $S_N$ gives
$w_{p-1}(n;1-a)=w_0(n;a)$. As $p-1$ is even, iteration yields
the exact identity
\begin{equation}\label{eq:symunweighted}
 w_0(n;a)-w_0(n;1-a)=\sum_{d=1}^{p-1}(-1)^dR_d(n;1-a).
\end{equation}
Take $n=p^3$ and $a=p^4$. These are original, nonzero-denominator
quotients: $a>n$, and $1-a$ is a negative integer whose absolute value
is greater than $n$, so $A_n(a)=A_n(1-a)\ne0$.
Here $a\equiv0$ and $1-a\equiv1\pmod{p^4}$.
Every occurrence of $n$ in the compared normalized formulas carries
at least one factor of $p$, so those terms may use $n=0$ at this
precision because $pn=p^4$. The product ratios give
$R_d(n;1-a)\equiv-2/(d-p)^2\pmod{p^4}$.
After reindexing $j=p-d$, the right side
of~\eqref{eq:symunweighted} is
\[
 2\sum_{j=1}^{p-1}\frac{(-1)^j}{j^2}=T_2(p)-2\hh_2.
\]
The half-sum refinement already proved gives
$T_2(p)\equiv-7pg+17p^3\ell/8\pmod{p^4}$,
while~\eqref{eq:harmoniccubic} gives
$\hh_2\equiv-2pg+p^3\ell/2\pmod{p^4}$.
Thus the right side is $-3pg+9p^3\ell/8\pmod{p^4}$.
Formula~\eqref{eq:unweightedA} gives the left side as
$-3pg+9p^3\ell/8+p^3A\pmod{p^4}$.
It follows that $A\equiv0\pmod p$, proving
Theorem~\ref{thm:unweightedboundary} and the stronger local formula
\[
 \mathcal U_R(a)\equiv p^3g\mathcal D_a(R+3a)
       -\frac{p^5\ell}{8}\mathcal D_aG_S(R,a)\pmod{p^6\Rp[a]}
\]
for every $R\ge0$.
In particular, the finite identities
$H(2,2,1)\equiv15\ell/8\pmod p$,
$\mathcal X'(0)\equiv p\ell/4\pmod{p^2}$, and
$\mathcal X''(0)/2\equiv-5\ell/4\pmod p$
are consequences of this argument, rather than unproved premises.

\end{proof}
\section{The fourth-order normalization at unit multipliers}\label{sec:unitgroup}
\subsection{Harmonic identities for the fourth-order problem}
For $m\ge0$, write $H_m=\sum_{j=1}^m1/j$ and
$H_m^{(r)}=\sum_{j=1}^m1/j^r$. In this and the following sections,
parenthesized superscripts denote harmonic orders; $H_m^2$ denotes a
square. Full-interval power sums are denoted $\hh_r=H_{p-1}^{(r)}$.

Throughout the proof put
\[
 d=\lfloor p/3\rfloor,\quad e=\lfloor d/2\rfloor=\lfloor p/6\rfloor,
 \quad h=(p-1)/2,\quad B=B_{p-3}.
\]
Finite-field power sums imply $\HH{p-1}r\equiv0\pmod p$ for
$r=1,2,3$. The Bernoulli recursion shows that $B_j\in\Rp$ for
$0\le j\le p-2$. We use the following consequences of the defining
series:
\begin{align}
 \sum_{j=0}^{m-1}j^r&=\frac{B_{r+1}(m)-B_{r+1}}{r+1},\\
 B_r(1-X)&=(-1)^rB_r(X),\\
 \sum_{j=0}^{q-1}B_r\left(X+\frac jq\right)&=q^{1-r}B_r(qX).
\end{align}
They follow, respectively, by multiplying the generating function by
$e^{mt}-1$, replacing $t$ by $-t$, and summing a finite geometric series.

\begin{lemma}\label{harm-lem:ordinary}
For $p>3$,
\begin{align}
 \HH h3&\equiv-2B,& \HH d3&\equiv-4B\pmod p,\\
 \HH{p-1}2&\equiv\frac23pB\pmod{p^2},&
 H_{p-1}&\equiv-\frac13p^2B\pmod{p^3},\\
 \HH h2&\equiv\frac73pB\pmod{p^2}.&&
\end{align}
Moreover,
\begin{equation}\label{harm-eq:Ffull}
 \sum_{k=1}^{p-1}\frac{H_{k-1}}{k^2}
 \equiv\sum_{k=1}^{p-1}\frac{H_k}{k^2}\equiv B\pmod p.
\end{equation}
\end{lemma}
\begin{proof}
Set $r=p-3$, which is even. Faulhaber and Fermat give
\[
 \HH d3\equiv\frac{B_r(d+1)-B_r}{r}\pmod p.
\]
The residue of $d+1$ is $1/3$ or $2/3$. Reflection and triplication give
$B_r(1/3)=B_r(2/3)=(3^{1-r}-1)B_r/2\equiv13B$.
Hence $\HH d3\equiv-4B$. Duplication similarly gives
$B_r(1/2)\equiv7B$, and therefore $\HH h3\equiv-2B$.

Multiplication by $2$ permutes the nonzero residues modulo $p$.
Keeping one additional digit gives
\[
 \HH{p-1}2
 =\sum_{k=1}^h\frac1{(2k)^2}
   +\sum_{k=h+1}^{p-1}\frac1{(2k-p)^2}
 \equiv\frac14\HH{p-1}2+
         \frac p4\sum_{k=h+1}^{p-1}\frac1{k^3}\pmod{p^2}.
\]
The last sum is $-\HH h3\equiv2B$, proving the second-order formula.
Pairing $k$ and $p-k$ gives
$2H_{p-1}\equiv-p\HH{p-1}2-p^2\HH{p-1}3\pmod{p^3}$,
which proves the formula for $H_{p-1}$.
Another pairing gives
$\HH{p-1}2\equiv2\HH h2+2p\HH h3\pmod{p^2}$,
hence the stated half-interval formula.

For the remaining assertion, let
$C=\sum_{1\le i<j\le p-1}1/(ij^2)$. Faulhaber yields
\[
 C\equiv\frac1{p-1}\sum_{r=0}^{p-2}\binom{p-1}rB_r
       \sum_{j=1}^{p-1}j^{2p-4-r}\pmod p.
\]
Only $r=p-3$ has exponent divisible by $p-1$, and its contribution
is $-\binom{p-1}{p-3}B/(p-1)\equiv B$. The other version in
\eqref{harm-eq:Ffull} differs by $\HH{p-1}3\equiv0$.
\end{proof}

Define $\sigma_k=3-2(-1)^k$ and
\[
 Q_r=\sum_{k=1}^d\frac{\sigma_k}{k^r},\qquad
 Q_{21}=\sum_{k=1}^d\frac{\sigma_kH_k}{k^2}.
\]
\begin{lemma}\label{harm-lem:Q}
For every prime $p>3$,
\begin{equation}\label{harm-eq:Qvalues}
 Q_2\equiv\frac{13}3pB\pmod{p^2},\qquad
 Q_3\equiv-5B\pmod p,\qquad
 Q_{21}\equiv-\frac56B\pmod p.
\end{equation}
\end{lemma}
\begin{proof}
Splitting into odd and even indices gives
$Q_2=5\HH d2-\HH e2$ and $Q_3=5\HH d3-\HH e3/2$.
The odd indices $k\le d$ can be written as $k=p-2j$ with
$d<j\le h$: indeed $h-\lceil d/2\rceil=d$ in both residue classes
of $p$ modulo $6$. Thus
\[
 4\HH d2\equiv\HH e2+\HH h2-\HH d2
        +p(\HH h3-\HH d3)\pmod{p^2},
\]
so $Q_2\equiv\HH h2+p(\HH h3-\HH d3)=13pB/3$.
The same substitution at cubic order gives
$\HH e3\equiv7\HH d3+\HH h3$, hence
$Q_3\equiv(3\HH d3-\HH h3)/2=-5B$.

It remains to prove the depth-two identity. Put
\[
 F(n)=\sum_{k=1}^n\frac{H_k}{k^2},\qquad
 F_-(n)=\sum_{k=1}^n\frac{(-1)^kH_k}{k^2},\qquad
 D=\sum_{m=1}^d\frac{H_{2m}-H_m}{m^2}.
\]
Let $Z=\sum_{i,j,k\ge1,\,i+j+k=p}1/(ijk)$.
Grouping first by $s=i+j$ gives
$Z\equiv-2\sum_{s=1}^{p-1}H_{s-1}/s^2\equiv-2B$.
Partitioning instead by the minimum gives the exact identity
\[
 Z=3\sum_{m=1}^d\frac1m\sum_{i=m}^{p-2m}
       \frac1{i(p-m-i)}
       -3\sum_{m=1}^d\frac1{m^2(p-2m)}.
\]
The subtraction corrects triples with two equal minima; three equal
minima are impossible. The inner sum is
$2(H_{p-2m}-H_{m-1})/(p-m)$.
Using $H_{p-2m}\equiv H_{2m-1}$ gives
\begin{equation}\label{harm-eq:Dfirst}
 D\equiv\frac13B-\frac14\HH d3\pmod p.
\end{equation}

Indeed, reducing the minimum partition modulo $p$ first gives
\[
 Z\equiv-6\sum_{m=1}^d
       \frac{H_{2m-1}-H_{m-1}}{m^2}
       +\frac32H_d^{(3)}\pmod p.
\]
Since
$H_{2m-1}-H_{m-1}=H_{2m}-H_m+1/(2m)$, this is
$Z\equiv-6D-\tfrac32H_d^{(3)}\pmod p$.
Combining it with $Z\equiv-2B\pmod p$ gives
\eqref{harm-eq:Dfirst}.

For the second evaluation of $D$, put $t=p-d-1$ and
$I=\{d+1,\ldots,t\}$. The interval $I$ is invariant under
$k\mapsto p-k$, which exchanges parity, and
$H_{p-k}\equiv H_k-1/k$. If $F_{\rm even}(I)$ denotes its even-index
part and $C_{\rm odd}(I)=\sum_{k\in I,\ k\ \mathrm{odd}}k^{-3}$, then
\[
 F_{\rm even}(I)\equiv\frac{F(I)-C_{\rm odd}(I)}2.
\]
To see the parity step explicitly, let $F_{\rm odd}(I)$ be the
odd-index part of $F(I)$, and define $C_{\rm even}(I)$ analogously
to $C_{\rm odd}(I)$. The substitution $k\mapsto p-k$ gives
\[
 F_{\rm odd}(I)\equiv F_{\rm even}(I)-C_{\rm even}(I),
 \qquad C_{\rm even}(I)\equiv-C_{\rm odd}(I)\pmod p.
\]
Since $F(I)=F_{\rm even}(I)+F_{\rm odd}(I)$, the claimed expression
for $F_{\rm even}(I)$ follows.

Reflection of the last $d$ indices of $\{1,\ldots,p-1\}$ shows
\[
 F(I)\equiv B-2F(d)+\HH d3,
 \qquad \HH t3\equiv\HH d3.
\]
Also $\lfloor t/2\rfloor=d$, so
\[
 C_{\rm odd}(I)=\HH t3-\frac18\HH d3-\HH d3+\frac18\HH e3
 \equiv\frac{\HH e3-\HH d3}{8}.
\]
If $p=3d+1$, then $t=2d$. If $p=3d+2$, then $t=2d+1$ is odd.
Thus the even indices up to $t$ are exactly the even indices up to
$2d$ in either case. Combining the preceding equations with
$F_{\rm even}(d)=(F(d)+F_-(d))/2$, and noting that
$D=4F_{\rm even}(2d)-F(d)$, gives
\[
 D\equiv2B-3F(d)+2F_-(d)+\frac94\HH d3-\frac14\HH e3.
\]
Comparing with \eqref{harm-eq:Dfirst} yields
\[
 Q_{21}=3F(d)-2F_-(d)
 \equiv\frac53B+\frac52\HH d3-\frac14\HH e3
 =\frac53B+\frac12Q_3=-\frac56B.
\]
\end{proof}

\subsection{The fourth-order theorem at arbitrary unit multipliers}
For the rest of this manuscript put
\[
 T_N=\sum_{k=0}^{N-1}\frac{4k+1}{2k+1}A_k(1/3)
     =2S_N(1/3)-W_N(1/3),\qquad \varepsilon=(p/3).
\]
The normalization in Sun's Conjecture 13 is exactly
\begin{equation}\label{eq:tpdef}
 t_p(n)=\frac{T_{pn}-\varepsilon T_n}{p^4n^4A_n(1/3)}.
\end{equation}

\begin{theorem}\label{thm:13unit}
For every prime $p\ge5$ and every integer $n\ge1$,
\begin{equation}\label{eq:13weakalln}
 \frac{T_{pn}-\varepsilon T_n}{p^4n^2A_n(1/3)}\in\Zp.
\end{equation}
Consequently $t_p(n)\in\Zp$ whenever $p\nmid n$. This includes all
nonunit terminal coefficients $A_n(1/3)$ in that range. In particular,
\begin{equation}\label{eq:13oneblock}
 T_p\equiv(p/3)\pmod{p^4}\qquad(p\ge5).
\end{equation}
For arbitrary $n$, the unconditional conclusion for the original
normalization is $v_p(t_p(n))\ge-2v_p(n)$.
\end{theorem}
\begin{proof}
Let $d=\lfloor p/3\rfloor$, $a=1/3$, and $z=-d+pa$.
Then $z$ is $1/3$ or $2/3$, and $(-1)^d=\varepsilon$.
Use the boundary quantities $w_0,b_0$ proved above and define
\[
 R_k(n;a)=\frac{2M_k(n;a)}{(-k+pa)(pn+k-pa)},\qquad
 M_k(n;a)=\frac{A_{pn}(-k+pa)}{A_n(a)}.
\]
Both adjacent identities give the exact recurrences
\begin{equation}\label{eq:twoadjacent}
 w_k+w_{k-1}=R_k,\qquad b_k-b_{k-1}=R_k.
\end{equation}
The exact product
\[
 M_k(n;a)=M_n(a)\prod_{j=1}^k
              \frac{j+p(n-a)}{j-p(n+a)}
\]
has unit denominators for $1\le k<p$. Since $M_n(a)\equiv1\pmod{p^3}$,
expansion gives, with $L_k=2H_k-1/k$,
\begin{equation}\label{eq:Rfirstorder}
 R_k\equiv-\frac2{k^2}\left\{1+p\left(\frac{2a}{k}+nL_k\right)\right\}
 \pmod{p^2}.
\end{equation}
All error bounds hold for every integer $n$, including $p\mid n$.

Put $\Hanalytic(n)=2\varepsilon w_d(n;1/3)-3b_d(n;1/3)$.
Using the symmetry of $S_N$ and the antisymmetry of $\calB_N$ gives
the exact relation
\begin{equation}\label{eq:Hrelation}
 T_{pn}-\varepsilon T_n
   =\varepsilon p^2n^2A_n(1/3)\,\Hanalytic(n).
\end{equation}
Summing \eqref{eq:twoadjacent} along the nodes, and recalling
$\sigma_k=3-2(-1)^k$, yields
\[
 \Hanalytic(n)=2w_0(n;1/3)-3b_0(n;1/3)
                  -\sum_{k=1}^d \sigma_k R_k(n;1/3).
\]
The two boundary formulas and \eqref{eq:Rfirstorder} therefore give
\begin{equation}\label{eq:Hmodp2}
 \Hanalytic(n)\equiv 2Q_2+
 p\left\{(20n+6)g+\frac43Q_3+2n(2Q_{21}-Q_3)\right\}
 \pmod{p^2}.
\end{equation}
By Lemmas~\ref{harm-lem:ordinary} and~\ref{harm-lem:Q},
$g\equiv-B_{p-3}/3$, $Q_2\equiv13pB_{p-3}/3$,
$Q_3\equiv-5B_{p-3}$, and $Q_{21}\equiv-5B_{p-3}/6$
at their needed precisions. The constant and linear terms in
\eqref{eq:Hmodp2} cancel separately. Thus
$\Hanalytic(n)\in p^2\Zp$ for every $n$.
Equation~\eqref{eq:Hrelation} proves \eqref{eq:13weakalln}.
For a unit $n$, division by $n^2$ preserves integrality and gives
the original $t_p(n)$. Finally $A_1(1/3)=2/9$ is a unit for $p\ge5$,
so $n=1$ gives \eqref{eq:13oneblock} as well.
\end{proof}

\begin{remark}\label{rem:missingn2}
Theorem~\ref{thm:13unit} does not prove the full integrality assertion
of Conjecture 13: when $p\mid n$, \eqref{eq:13weakalln} has denominator
$n^2A_n(1/3)$, whereas the conjecture has $n^4A_n(1/3)$.
This boundary estimate alone does not supply the additional $2v_p(n)$
units of valuation. They are established by the exact vanishing of the analytic function and its first derivative and Theorem~\ref{thm:full-conjecture} below.
The additional factor in the truncation variable will be obtained
from these exact vanishing identities, not from a further specialization of the
terminal polynomial estimate.
\end{remark}

\subsection{A cubic reduction of the affine law for unit multipliers}
This section establishes the cubic reduction. Its harmonic obstruction
will be proved to vanish in Theorem~\ref{c1-thm:C1}. Assume $p\ge7$,
and retain $d=\lfloor p/3\rfloor$, $\sigma_k=3-2(-1)^k$,
$g=H_{p-1}/p^2$, and $\ell=H_{p-1}^{(4)}/p$.
Define the rational quantities
\begin{align*}
 B_k^{\ast}&=2H_k^2-2H_k/k+1/k^2,\\
 C_k^{\ast}&=2H_k^{(2)}+4H_k/k-3/k^2,\\
 D_k^{\ast}&=H_k^{(3)}+2H_k^{(2)}/k+3H_k/k^2-3/k^3,\\
 E_k^{\ast}&=2H_kH_k^{(2)}-H_k^{(2)}/k+2H_k^2/k-3H_k/k^2+2/k^3,\\
 F_k^{\ast}&=\tfrac13(4H_k^3+2H_k^{(3)})-2H_k^2/k+2H_k/k^2-1/k^3.
\end{align*}
For $X=B,C,D,E,F$, put $Q_X=\sum_{k=1}^d \sigma_kX_k^{\ast}/k^2$.
Stars distinguish these kernels from Bernoulli polynomials and from the
weighted boundary block $C_R(a)$.

\begin{proposition}[Cubic reduction]\label{prop:13reduction}
Define the following actual rational lifts, with unit denominators:
\begin{align}
 C_1={}&20pg+2p(2Q_{21}-Q_3)+\tfrac23p^2Q_C
       +p^3\left(\tfrac49Q_D+\tfrac{139}{36}\ell\right),\label{eq:C1star}\\
 C_2={}&2p^2Q_B+p^3\left(\tfrac43Q_E-\tfrac{22}3\ell\right),
                                                        \label{eq:C2star}\\
 C_3={}&p^3(2Q_F-23\ell).\label{eq:C3star}
\end{align}
Then, for every positive integer $n$,
\begin{equation}\label{eq:Hcubic}
 \Hanalytic(n)\equiv C_1n+C_2n^2+C_3n^3\pmod{p^4}.
\end{equation}
Moreover $C_1,C_2\in p^2\Rp$ and $C_3\in p^3\Rp$.
For every unit multiplier, therefore,
\begin{equation}\label{eq:unitLaurent}
 t_p(n)\equiv\varepsilon\left(
       \frac{C_1/p^2}{n}+\frac{C_2}{p^2}
                         +pn\frac{C_3}{p^3}\right)\pmod{p^2}
 \qquad(p\nmid n).
\end{equation}
The existence of $a_p,b_p\in\Zp$ satisfying
$t_p(n)\equiv a_p+(n-1)pb_p\pmod{p^2}$ for every $p\nmid n$
is equivalent to the single congruence
\begin{equation}\label{eq:unitobstruction}
 C_1\equiv0\pmod{p^4}.
\end{equation}
The equivalence is proved here; \eqref{eq:unitobstruction} is established
in Theorem~\ref{c1-thm:C1} below.
\end{proposition}
\begin{proof}
Use Theorems~\ref{thm:cubicboundary} and~\ref{thm:unweightedboundary}.
At $a=1/3$ their combination gives
\begin{align}
 2w_0(n;1/3)-3b_0(n;1/3)
 \equiv{}&p(20n+6)g\notag\\
 &+p^3\ell\left(\tfrac{41}{36}+\tfrac{139}{36}n
                         -\tfrac{22}3n^2-23n^3\right)
                         \pmod{p^4}.\label{eq:Hboundarycubic}
\end{align}
The exact adjacent product has the finite logarithmic expansion
\begin{align*}
 \log M_k(n;a)\equiv{}&2pnH_k+2p^2naH_k^{(2)}\\
 &+p^3\left\{\left(\tfrac23n^3+2na^2\right)H_k^{(3)}
                                         +2na^2g\right\}\pmod{p^4}.
\end{align*}
This follows by expanding the unit factors
$[j+p(n-a)]/[j-p(n+a)]$ and the macro product; all logarithmic
arguments lie in $1+p\Rp$, so terms of degree at least four have
valuation at least four. The same expansion is valid for nonunit $n$.
The other factor in $R_k$ is
\[
 -\frac2{k^2}
 (1-pa/k)^{-1}(1+p(n-a)/k)^{-1}.
\]
For an explicit collection rule, write
\[
\begin{aligned}
 L_1&=2nH_k,&L_2&=2naH_k^{(2)},\\
 L_3&=(2n^3/3+2na^2)H_k^{(3)}+2na^2g,
 &G_j&=k^{-j}\sum_{i=0}^j a^i(a-n)^{j-i}.
\end{aligned}
\]
The two geometric series have coefficients $1,G_1,G_2,G_3$, and hence
\[
\begin{aligned}
 -k^2R_k/2\equiv{}&1+p(L_1+G_1)\\
 &+p^2(L_2+L_1^2/2+L_1G_1+G_2)\\
 &+p^3\{L_3+L_1L_2+L_1^3/6
       +(L_2+L_1^2/2)G_1+L_1G_2+G_3\}\pmod{p^4}.
\end{aligned}
\]
Here $G_1=(2a-n)/k$, $G_2=(3a^2-3an+n^2)/k^2$, and
$G_3=(4a^3-6a^2n+4an^2-n^3)/k^3$.
Substituting $a=1/3$ and collecting by powers of $n$ gives exactly the
displayed kernels $B_k^{\ast},\ldots,F_k^{\ast}$. In the exact identity
$\Hanalytic=2w_0-3b_0-\sum \sigma_kR_k$, the coefficients of $n,n^2,n^3$
are respectively \eqref{eq:C1star}--\eqref{eq:C3star}.
The macro term also gives $4p^3gQ_2/9$ to the coefficient of $n$;
it vanishes modulo $p^4$ since $Q_2\in p\Rp$.
The remaining constant coefficient is
\begin{equation}\label{eq:C0star}
 C_0=6pg+2Q_2+\tfrac43pQ_3+\tfrac23p^2Q_4
                      +\tfrac8{27}p^3Q_5+\tfrac{41}{36}p^3\ell.
\end{equation}
We next prove that it vanishes modulo $p^4$, without using any
unproved multiple-harmonic-sum identity.

Write $A_r=H_d^{(r)}$ and $J_r=H_h^{(r)}$, $h=(p-1)/2$.
The odd-index substitution $k=p-2j$, $d<j\le h$, gives
\begin{align*}
 Q_2&\equiv J_2+p(J_3-A_3)+\tfrac34p^2(J_4-A_4)
                      +\tfrac12p^3(J_5-A_5)\pmod{p^4},\\
 Q_3&\equiv\tfrac12(3A_3-J_3)-\tfrac34p(J_4-A_4)
                                 -\tfrac34p^2(J_5-A_5)\pmod{p^3},\\
 Q_4&\equiv\tfrac14(3A_4+J_4)+\tfrac12p(J_5-A_5)\pmod{p^2},\\
 Q_5&\equiv\tfrac18(9A_5-J_5)\pmod p.
\end{align*}
For example these all follow by substituting the finite binomial expansion
of $(p-2j)^{-r}$ into $Q_r=5A_r-2^{2-r}H_e^{(r)}$.
All the $A_r$ terms cancel in \eqref{eq:C0star}, leaving
\[
 C_0\equiv6pg+2J_2+\tfrac43pJ_3+\tfrac23p^2J_4
                           +\tfrac8{27}p^3J_5+\tfrac{41}{36}p^3\ell
                           \pmod{p^4}.
\]
The half-interval moment calculation in Section~\ref{sec:cubic} gives
\begin{align*}
 J_2&\equiv-7pg+\tfrac{17}8p^3\ell\pmod{p^4},\\
 J_4&\equiv\tfrac{31}2p\ell\pmod{p^2},\qquad
 J_5\equiv-\tfrac{15}2\ell\pmod p.
\end{align*}
For the missing cubic moment, reflect the full second-order sum:
\[
 H_{p-1}^{(2)}\equiv2J_2+2pJ_3+3p^2J_4+4p^3J_5\pmod{p^4}.
\]
Since $H_{p-1}^{(2)}\equiv-2pg+p^3\ell/2$, substitution gives
$pJ_3\equiv6pg-81p^3\ell/8\pmod{p^4}$.
The $pg$ coefficients in $C_0$ sum to $6-14+8=0$, and its
$p^3\ell$ coefficients sum to
\[
 \frac{17}4-\frac{27}2+\frac{31}3-\frac{20}9+\frac{41}{36}=0.
\]
Hence $C_0\equiv0\pmod{p^4}$ and \eqref{eq:Hcubic} is proved.

The stated valuations of $C_2,C_3$ are explicit. The valuation of $C_1$
follows from the already proved values of $g,Q_3,Q_{21}$ modulo $p$;
its terms of valuation one cancel. Dividing \eqref{eq:Hcubic} in
\eqref{eq:Hrelation} by $p^2n^2$ is legitimate modulo $p^2$ precisely
when $p\nmid n$, giving \eqref{eq:unitLaurent}.
If \eqref{eq:unitobstruction} holds, the last formula is affine with
\[
 a_p=\varepsilon(C_2/p^2+C_3/p^2),\qquad
 b_p=\varepsilon C_3/p^3.
\]
Conversely, if it is affine with slope divisible by $p$ for every unit
$n$, its second difference at $n=1,2,3$ vanishes modulo $p^2$.
In \eqref{eq:unitLaurent} that difference is
$\varepsilon(C_1/p^2)/3$, since $1/3-2(1/2)+1=1/3$.
Thus $C_1\in p^4\Rp$. All three indices are units for $p\ge7$,
which proves the equivalence.
\end{proof}

\section{The finite harmonic cancellation}\label{sec:harmonicgroup}
\subsection{The coefficient to be canceled}\label{c1-sec:harmonic-start}

Throughout, $p\ge7$ is prime, $d=\lfloor p/3\rfloor$,
$h=(p-1)/2$, and $\Rp$ denotes the rationals whose denominator is
prime to~$p$. Put
\[
 H_k^{(r)}=\sum_{j=1}^k j^{-r},\qquad H_k=H_k^{(1)},\qquad
 \sigma_k=3-2(-1)^k,
 \quad g=\frac{H_{p-1}}{p^2},\quad
 \ell=\frac{H_{p-1}^{(4)}}p.
\]
Both $g$ and $\ell$ belong to $\Rp$, as established by the power-sum estimates above. Define
\begin{align*}
 Q_r&=\sum_{k=1}^d\frac{\sigma_k}{k^r},&
 Q_{21}&=\sum_{k=1}^d\frac{\sigma_kH_k}{k^2},\\
 Q_C&=\sum_{k=1}^d\frac{\sigma_k}{k^2}
       \left(2H_k^{(2)}+\frac{4H_k}{k}-\frac3{k^2}\right),\\
 Q_D&=\sum_{k=1}^d\frac{\sigma_k}{k^2}
       \left(H_k^{(3)}+\frac{2H_k^{(2)}}k
                           +\frac{3H_k}{k^2}-\frac3{k^3}\right).
\end{align*}
These are actual rational sums, not independently chosen residue lifts.

\begin{theorem}\label{c1-thm:C1}
For every prime $p\ge7$,
\begin{equation}\label{c1-eq:C1}
 C_1:=20pg+2p(2Q_{21}-Q_3)+\frac23p^2Q_C
       +p^3\left(\frac49Q_D+\frac{139}{36}\ell\right)
       \equiv0\pmod{p^4}.
\end{equation}
\end{theorem}

The proof will establish the shifted intermediate formulation
\begin{equation}\label{c1-eq:shift-target}
 \sum_{k=1}^d\frac{\sigma_k}{(k-c)^2}
 \left(2\sum_{j=1}^k\frac1{j-c}-\frac1{k-c}\right)
 \equiv-10g-\frac{139}{72}p^2\ell\pmod{p^3},
 \qquad c=p/3.
\end{equation}
Every shifted denominator here is a unit in $\Rp$.

\subsection{Elementary full and half harmonic sums}

For the remainder of the proof, set
\[
 \hh_r=H_{p-1}^{(r)},\qquad \JJ_r=H_h^{(r)},\qquad
 H_{ab}=\sum_{1\le i<j<p}\frac1{i^aj^b}.
\]
A bar in an index places the sign on that index; thus
\[
 \bar\hh_r=\sum_{k=1}^{p-1}\frac{(-1)^k}{k^r},\qquad
 H_{a,\bar b}=\sum_{1\le i<j<p}\frac{(-1)^j}{i^aj^b}.
\]
For three positive indices, $H_{abc}$ has the analogous strictly
increasing convention.

\begin{lemma}\label{c1-lem:single}
The following congruences hold:
\begin{align}
 \hh_2&\equiv-2pg+\frac12p^3\ell\pmod{p^4},&
 \hh_3&\equiv-\frac32p^2\ell\pmod{p^3},\label{c1-eq:full-single}\\
 \JJ_5&\equiv-\frac{15}2\ell\pmod p,&
 \JJ_4&\equiv\frac{31}2p\ell\pmod{p^2},\label{c1-eq:half45}\\
 \JJ_3&\equiv6g-\frac{81}8p^2\ell\pmod{p^3},&
 \bar\hh_3&\equiv\frac32g-\frac{33}{32}p^2\ell\pmod{p^3},
 \label{c1-eq:half3}\\
 \bar\hh_5&\equiv-\frac{15}{32}\ell\pmod p.&\label{c1-eq:bar5}
\end{align}
Also $\bar\hh_2\in p\Rp$ and
\begin{equation}\label{c1-eq:ellB}
 \ell\equiv\frac45 B_{p-5}\pmod p.
\end{equation}
\end{lemma}
\begin{proof}
Finite-field power sums give $\hh_r\equiv0\pmod p$ for
$1\le r\le5$. Reflection $k\mapsto p-k$ then gives
$\hh_1\in p^2\Rp$, so $g\in\Rp$; also $\ell\in\Rp$.
Expanding the same reflection at orders three and one yields
\[
 2\hh_3\equiv-3p\hh_4\pmod{p^3},\qquad
 2\hh_1\equiv-p\hh_2-p^2\hh_3-p^3\hh_4\pmod{p^5}.
\]
The omitted $p^2\hh_5$ and $p^4\hh_5$ terms have the required
extra factor $p$; all later terms already have the stated modulus.
These identities prove \eqref{c1-eq:full-single}.

Define Bernoulli polynomials by
$te^{Xt}/(e^t-1)=\sum_{r\ge0}B_r(X)t^r/r!$.
Their defining series gives Faulhaber's formula and
$B_r(1/2)=(2^{1-r}-1)B_r$.
The Bernoulli recursion gives $B_j\in\Rp$ for $j\le p-2$.
Fermat's theorem and Faulhaber therefore give
\[
 \JJ_5\equiv\frac{B_{p-5}(1/2)-B_{p-5}}{p-5}
       \equiv-6B_{p-5}\pmod p.
\]
Multiplication by~2 permutes the nonzero residues. Expanding the
upper half of that permutation gives
\[
 \hh_4\equiv\frac1{16}\hh_4
               +\frac p8(\hh_5-\JJ_5)
               \equiv\frac1{16}\hh_4-\frac p8\JJ_5\pmod{p^2}.
\]
Thus $\ell\equiv-2\JJ_5/15\equiv4B_{p-5}/5$, and the first
formula in \eqref{c1-eq:half45} follows. Reflecting the upper half gives
$\hh_4\equiv2\JJ_4+4p\JJ_5\pmod{p^2}$, proving the second.

For completeness, the additional two digits in $\JJ_3$ follow from
two elementary relations. The doubling permutation for $\hh_1$,
expanded modulo $p^5$ and divided by $p/4$, is
\[
 \frac{2\hh_1}{p}\equiv
 \hh_2-\JJ_2+\frac p2(\hh_3-\JJ_3)
 +\frac{p^2}4(\hh_4-\JJ_4)
 +\frac{p^3}8(\hh_5-\JJ_5)\pmod{p^4}.
\]
Reflection for $\hh_2$ is
\[
 \hh_2\equiv2\JJ_2+2p\JJ_3+3p^2\JJ_4+4p^3\JJ_5
 \pmod{p^4}.
\]
Substitution of the already established formulas reduces these to
\[
 \JJ_2+\frac p2\JJ_3\equiv-4pg-\frac{47}{16}p^3\ell,
 \qquad
 \JJ_2+p\JJ_3\equiv-pg-8p^3\ell\pmod{p^4}.
\]
Subtracting and dividing by $p/2$ proves the formula for $\JJ_3$.
The exact identities
$\bar\hh_r=2^{1-r}\JJ_r-\hh_r$ give
\eqref{c1-eq:half3} and \eqref{c1-eq:bar5}.
Finally, the alternating even-order sum changes sign under
reflection modulo $p$, giving $\bar\hh_2\equiv0\pmod p$.
\end{proof}

\begin{lemma}\label{c1-lem:double}
The ordinary double sums satisfy
\begin{align}
 H_{21}&\equiv3g+\frac78p^2\ell\pmod{p^3},&
 H_{12}&\equiv-3g+\frac58p^2\ell\pmod{p^3},\label{c1-eq:H12}\\
 H_{13}&\equiv-\frac98p\ell\pmod{p^2},&
 H_{31}&\equiv\frac18p\ell\pmod{p^2},&
 H_{22}&\equiv-\frac12p\ell\pmod{p^2}.
 \label{c1-eq:weight4}
\end{align}
For $a,b\ge1$ with $a+b=5$,
\begin{equation}\label{c1-eq:weight5}
 H_{ab}\equiv\frac{(-1)^b}{5}\binom5a B_{p-5}\pmod p.
\end{equation}
\end{lemma}
\begin{proof}
More generally, for $a+b=w\le p-2$, Faulhaber applied to the
inner sum and the finite-field power sum give
\[
 H_{ab}\equiv-\frac{\binom{p-a}{b}}{p-a}B_{p-w}
       \equiv\frac{(-1)^b}{w}\binom waB_{p-w}\pmod p.
\]
Indeed, after expanding $B_{p-a}(j)-B_{p-a}$, only the term
$B_{p-w}$ has a power of $j$ divisible by $p-1$.
All Bernoulli indices retained in this calculation are at most $p-2$.
This proves \eqref{c1-eq:weight5}.

The stuffle identity gives $H_{22}=(\hh_2^2-\hh_4)/2$.
Also $H_{13}+H_{31}=\hh_1\hh_3-\hh_4\equiv-p\ell\pmod{p^2}$.
Reflection gives
\[
 H_{13}-H_{31}\equiv p(3H_{41}+H_{32})
                  \equiv-\frac54p\ell\pmod{p^2},
\]
by \eqref{c1-eq:weight5} and \eqref{c1-eq:ellB}. This proves
\eqref{c1-eq:weight4}.

We spell out the extra digit of $H_{21}$ to avoid an external input.
Odd-weight reflection gives $H_{212}\equiv0\pmod p$, and stuffle gives
\[
 0\equiv\hh_2H_{21}=2H_{221}+H_{212}+H_{41}+H_{23}\pmod p.
\]
Consequently $H_{221}\equiv3B_{p-5}/2\equiv15\ell/8\pmod p$.
Set
\[
 A_k(T)=\frac{(T)_k(1-T)_k}{k!^2}
       =\left(\frac Tk-\frac{T^2}{k^2}\right)
           \prod_{j<k}\left(1-\frac{T^2}{j^2}\right)
 \quad(k\ge1).
\]
The terminating Vandermonde identity gives
$\sum_{k=0}^{p-1}A_k(p)=1$: explicitly, use
\[
 \sum_{k=0}^{N}\frac{(-N)_k(b)_k}{(k!)^2}=\frac{(1-b)_N}{N!}
\]
with $N=p-1$, $b=p$. For an explicit coefficient proof,
\[
 [z^N](1-z)^N(1-z)^{-b}
 =(-1)^N\sum_{k=0}^N\frac{(-N)_k(b)_k}{(k!)^2}
 =\frac{(b-N)_N}{N!}.
\]
Since $(b-N)_N=(-1)^N(1-b)_N$, the stated identity follows.
Expanding it modulo $p^6$ gives
\[
 0\equiv p\hh_1-p^2\hh_2-p^3H_{21}
             +p^4H_{22}+p^5H_{221}\pmod{p^6}.
\]
After division by $p^3$, the known single and double sums yield
$H_{21}\equiv3g+p^2(15\ell/8-\ell)$.
Finally $H_{12}+H_{21}=\hh_1\hh_2-\hh_3$ gives
the second formula in \eqref{c1-eq:H12}.
\end{proof}

\subsection{One extra digit of an alternating double sum}

\begin{lemma}\label{c1-lem:alternating}
For $a,b\ge1$ with $a+b=5$,
\begin{equation}\label{c1-eq:alternating5}
 H_{a,\bar b}\equiv\frac{15}{64}\ell\pmod p.
\end{equation}
Furthermore,
\begin{align}
 \AltB&:=H_{2,\bar2}+2H_{1,\bar3}
       \equiv-\frac{67}{32}p\ell\pmod{p^2},\label{c1-eq:Balt}\\
 \AltA&:=H_{1,\bar2}
       \equiv-\frac34g+\frac{55}{64}p^2\ell\pmod{p^3}.
 \label{c1-eq:Aalt}
\end{align}
\end{lemma}
\begin{proof}
At odd weight~5, reflection gives
$H_{a,\bar b}\equiv H_{\bar b,a}\pmod p$.
Stuffle and $\hh_a\equiv0\pmod p$ then give
$2H_{a,\bar b}\equiv-\bar\hh_5$.
Lemma~\ref{c1-lem:single} proves \eqref{c1-eq:alternating5}.

Define the triangular sums
\[
 U_{rs}=\sum_{i,j\ge1,\ i+j<p}\frac{(-1)^{i+j}}{i^rj^s}.
\]
The elementary partial fractions, with $s=i+j$, are
\begin{align*}
 \frac1{i^2j^2}
 &=\frac{i^{-2}+j^{-2}}{s^2}
                       +\frac{2(i^{-1}+j^{-1})}{s^3},\\
 \frac1{i^3j^2}
 &=\frac{i^{-3}}{s^2}
       +\frac{2i^{-2}+j^{-2}}{s^3}
       +\frac{3(i^{-1}+j^{-1})}{s^4}.
\end{align*}
Thus
\[
 U_{22}=2\AltB,
 \qquad
 U_{32}=H_{3,\bar2}+3H_{2,\bar3}+6H_{1,\bar4}
        \equiv\frac{75}{32}\ell\pmod p.
\]
Split the square $1\le i,j<p$ into $i+j<p$, $i+j>p$, and
$i+j=p$. Reflect the upper triangle by $(i,j)\mapsto(p-i,p-j)$.
Its sum is $U_{22}+4pU_{32}$ modulo $p^2$.
The diagonal contributes
$-\hh_4-2p\hh_5\equiv-\hh_4\pmod{p^2}$; the minus sign is
$(-1)^p$. Since $\bar\hh_2^2\equiv0\pmod{p^2}$, this yields
\[
 0\equiv2U_{22}+4pU_{32}-\hh_4\pmod{p^2}.
\]
It follows that
$\AltB\equiv\hh_4/4-pU_{32}=-67p\ell/32$.

For the last assertion, reflect $H_{\bar2,1}$ to obtain
\[
 H_{\bar2,1}\equiv\AltA+p\AltB+p^2\mathsf C\pmod{p^3},
 \quad
 \mathsf C=H_{3,\bar2}+2H_{2,\bar3}+3H_{1,\bar4}
           \equiv\frac{45}{32}\ell\pmod p.
\]
The product $\hh_1\bar\hh_2$ has valuation at least~3.
Its stuffle decomposition therefore gives
\[
 2\AltA+p\AltB+p^2\mathsf C\equiv-\bar\hh_3\pmod{p^3}.
\]
Substituting \eqref{c1-eq:Balt}, \eqref{c1-eq:half3} and the displayed value
of $\mathsf C$ proves \eqref{c1-eq:Aalt}.
\end{proof}

\subsection{An exact third-truncation identity}

This section is an identity over $\mathbb Q$ and does not require
primality. Let $N\ge5$ be odd and $3\nmid N$. Put
$c=N/3$, $d=\lfloor N/3\rfloor$, $h=(N-1)/2$ and
\[
 A_m=\sum_{j=1}^m\frac1{j-c},\qquad
 B_m=\sum_{j=1}^m\frac1{j-2c},\qquad U=A_{N-1}.
\]
Define
\begin{align*}
 S_c&=\sum_{k=1}^d\frac{3-2(-1)^k}{(k-c)^2}
                   \left(2A_k-\frac1{k-c}\right),\\
 O_c&=\sum_{\substack{1\le i<j<N\\j\ \mathrm{odd}}}
                 \frac1{(i-c)(j-c)^2},\\
 Z_c&=\sum_{\substack{i,j,k\ge1\\i+j+k=N}}
                 \frac1{(i-c)(j-c)(k-c)},\qquad
 J_r(c)=\sum_{k=1}^h\frac1{(k-c)^r}\quad(r=2,3).
\end{align*}

\begin{lemma}\label{c1-lem:exact}
For every such $N$,
\begin{equation}\label{c1-eq:exact}
 S_c=8O_c-\frac12J_3(c)+\frac13Z_c.
\end{equation}
The companion square identity is
\begin{equation}\label{c1-eq:square}
 \sum_{k=1}^d\frac{\sigma_k}{(k-c)^2}=J_2(c).
\end{equation}
\end{lemma}
\begin{proof}
Write
\[
 V_r=\sum_{m=1}^d\frac1{(m-c)^r},\quad
 V_r^{\mathrm o}=\sum_{\substack{m\le d\\m\ \mathrm{odd}}}
                                    \frac1{(m-c)^r},\quad
 Q=\sum_{m=1}^d\frac{(3-2(-1)^m)A_m}{(m-c)^2},
\]
and
$D=\sum_{m=1}^d(B_{2m}-A_m)/(m-c)^2$.
Partition the triples in $Z_c$ by their minimum $m$.
Choosing the position of a minimum counts a double minimum twice,
so one must subtract its three permutations. Three equal entries are
impossible because $3\nmid N$. Hence
\[
 Z_c=3\sum_{m=1}^d\frac1{m-c}
          \sum_{i=m}^{N-2m}\frac1{(i-c)(N-m-i-c)}
     -3\sum_{m=1}^d\frac1{(m-c)^2(N-2m-c)}.
\]
The two denominators in the inner sum add to $c-m$.
Also $A_{N-2m}=U+B_{2m-1}$ by reflection, and
$B_{2m-1}-A_{m-1}=B_{2m}-A_m+1/(2(m-c))$.
Therefore the preceding identity simplifies exactly to
\begin{equation}\label{c1-eq:minZ}
 Z_c=-6UV_2-6D-\frac32V_3.
\end{equation}

On the other hand,
\[
 D=4\sum_{\substack{k\le2d\\k\ \mathrm{even}}}
                      \frac{B_k}{(k-2c)^2}
                -\sum_{m=1}^d\frac{A_m}{(m-c)^2}.
\]
Reflection $k\mapsto N-k$ maps the even indices $2,4,\ldots,2d$
onto exactly the odd indices $d<k<N$. This is checked in the two
cases $N=3d+1$ (then $d$ is even) and $N=3d+2$ (then $d$ is odd).
Moreover $B_{N-1}=-U$, so $B_{N-k}=-U+A_{k-1}$.
The odd upper indices have the form $k=N-2m$, $1\le m\le d$,
and $k-c=-2(m-c)$. These facts give
\begin{equation}\label{c1-eq:Dparity}
 D=4O_c-Q+4V_3^{\mathrm o}-UV_2.
\end{equation}
Indeed, the removed odd lower part is
$\sum_{k\le d,\ k\ \mathrm{odd}} A_{k-1}/(k-c)^2$;
combining it with the last sum in $D$ produces $Q-4V_3^{\mathrm o}$.

Finally the odd lower indices $k\le d$ have the form $k=N-2m$
with $d<m\le h$. Thus
\begin{equation}\label{c1-eq:cubicodd}
 8V_3^{\mathrm o}=V_3-J_3(c).
\end{equation}
Since $S_c=2Q-V_3-4V_3^{\mathrm o}$, substitution of
\eqref{c1-eq:Dparity} into \eqref{c1-eq:minZ}, followed by
\eqref{c1-eq:cubicodd}, proves \eqref{c1-eq:exact}.
The same odd-index bijection at order two gives
\[
 4\sum_{\substack{k\le d\\k\ \mathrm{odd}}}(k-c)^{-2}
   =J_2(c)-V_2.
\]
Since $\sigma_k=1+4\mathbf1_{k\ \mathrm{odd}}$, adding $V_2$ proves
\eqref{c1-eq:square}. The bijections hold for both odd residue classes
modulo six, so every endpoint is accounted for.
\end{proof}

\subsection{Evaluation of the three full-interval terms}

We now return to prime $p\ge7$ and $c=p/3$.
Every denominator in the following expansions is a $p$-adic unit.

\begin{lemma}\label{c1-lem:three}
The quantities in Lemma~\ref{c1-lem:exact} satisfy
\begin{align}
 J_3(c)&\equiv6g+\frac38p^2\ell\pmod{p^3},\label{c1-eq:shiftJ}\\
 Z_c&\equiv6g+\frac5{12}p^2\ell\pmod{p^3},\label{c1-eq:shiftZ}\\
 O_c&\equiv-\frac98g-\frac{271}{1152}p^2\ell\pmod{p^3}.
 \label{c1-eq:shiftO}
\end{align}
\end{lemma}
\begin{proof}
The first expansion is
$J_3(c)\equiv\JJ_3+3c\JJ_4+6c^2\JJ_5\pmod{p^3}$;
Lemma~\ref{c1-lem:single} gives \eqref{c1-eq:shiftJ}.

For the triple sum, let $Z_r$ be the actual rational Taylor
coefficient of $c^r$ at $c=0$, with $p$ held fixed. In particular,
\[
 Z_1=\sum_{i+j+k=p}\left(\frac1{i^2jk}+\frac1{ij^2k}+\frac1{ijk^2}\right),
\]
\[
 Z_2=\sum_{i+j+k=p}\left(\frac1{i^3jk}+\frac1{ij^3k}+\frac1{ijk^3}
                  +\frac1{i^2j^2k}+\frac1{i^2jk^2}+\frac1{ij^2k^2}\right),
\]
where all triple entries are positive. Thus
$Z_c\equiv Z_0+cZ_1+c^2Z_2\pmod{p^3}$ at $c=p/3$.
Define the ordinary triangular sums
\[
 B=H_{21}+2H_{12},\quad
 E=H_{31}+H_{22}+2H_{13},\quad
 F=2H_{22}+4H_{13}.
\]
Partial fractions identify these with
$\sum_{i+j<p}1/(i^2j)$,
$\sum_{i+j<p}1/(i^3j)$, and
$\sum_{i+j<p}1/(i^2j^2)$, respectively.
Multiplying each triple summand by $i+j+k=p$ gives the exact relations
\[
 pZ_1=3Z_0+6B,\qquad pZ_2=3Z_1+6E+3F.
\]
Consequently
\begin{equation}\label{c1-eq:Zreduce}
 Z_c\equiv3Z_0+4B+\frac p3(2E+F)\pmod{p^3}.
\end{equation}
Here
\[
 Z_0=\frac3p(\hh_1^2-\hh_2)
       \equiv6g-\frac32p^2\ell\pmod{p^3},
\]
because $\sum_{i+j<p}1/(ij)=\hh_1^2-\hh_2$.
Lemma~\ref{c1-lem:double} gives
\[
 B\equiv-3g+\frac{17}8p^2\ell\pmod{p^3},\qquad
 2E+F\equiv-\frac{43}4p\ell\pmod{p^2}.
\]
Substitution in \eqref{c1-eq:Zreduce} proves \eqref{c1-eq:shiftZ}.

To evaluate $O_c$, separate the parity of the outer index. Put
\[
 P_c=\sum_{i<j<p}\frac1{(i-c)(j-c)^2},\qquad
 A_c=\sum_{i<j<p}\frac{(-1)^j}{(i-c)(j-c)^2}.
\]
Then $O_c=(P_c-A_c)/2$. Geometric expansion yields
\begin{align*}
 P_c&\equiv H_{12}+c(H_{22}+2H_{13})
               +c^2(H_{32}+2H_{23}+3H_{14})\pmod{p^3},\\
 A_c&\equiv H_{1,\bar2}+c\AltB+c^2
         (H_{3,\bar2}+2H_{2,\bar3}+3H_{1,\bar4})\pmod{p^3}.
\end{align*}
Lemmas~\ref{c1-lem:double} and~\ref{c1-lem:alternating} simplify these to
\[
 P_c\equiv-3g-\frac{11}{72}p^2\ell,
 \qquad
 A_c\equiv-\frac34g+\frac{61}{192}p^2\ell\pmod{p^3}.
\]
Taking their half-difference gives \eqref{c1-eq:shiftO}.
\end{proof}

\subsection{Completion of the coefficient cancellation}

Substitute Lemma~\ref{c1-lem:three} into the exact identity
\eqref{c1-eq:exact}. The coefficient of $g$ is $-9-3+2=-10$,
and the coefficient of $p^2\ell$ is
\[
 -\frac{271}{144}-\frac3{16}+\frac5{36}
 =-\frac{139}{72}.
\]
This proves \eqref{c1-eq:shift-target}.

Lastly, expanding the left side of \eqref{c1-eq:shift-target} at $c=0$
gives, with the rational sums from Section~\ref{c1-sec:harmonic-start},
\[
 S_c\equiv(2Q_{21}-Q_3)+cQ_C+2c^2Q_D\pmod{p^3}.
\]
For example, this follows by multiplying
$(k-c)^{-2}=k^{-2}+2ck^{-3}+3c^2k^{-4}+O(c^3)$
and
$\sum_{j\le k}(j-c)^{-1}=H_k+cH_k^{(2)}+c^2H_k^{(3)}+O(c^3)$.
With $c=p/3$, equation~\eqref{c1-eq:C1} is therefore
\[
 \frac{C_1}{p}\equiv20g+2S_c+\frac{139}{36}p^2\ell
 \equiv0\pmod{p^3}.
\]
Theorem~\ref{c1-thm:C1} follows.

\subsection{The unconditional unit affine theorem}
\begin{theorem}\label{thm:unit-affine-final}
Let $p\ge7$ be prime. With the actual rational quantities
$C_2,C_3$ in \eqref{eq:C2star}--\eqref{eq:C3star}, define
\[
 a_p=\eps\frac{C_2+C_3}{p^2},\qquad
 b_p=\eps\frac{C_3}{p^3}.
\]
Both belong to $\Zp$, and for every positive integer $n$ with
$p\nmid n$,
\[
 t_p(n)\equiv a_p+(n-1)pb_p\pmod{p^2}.
\]
There is no assumption that $A_n(1/3)$ is a unit.
\end{theorem}
\begin{proof}
Combine the proved cubic reduction
\eqref{eq:unitLaurent} with Theorem~\ref{c1-thm:C1}.
The valuations of $C_2,C_3$ were established before that cancellation.
The exact coefficientwise division in the boundary proof accounts for
every possible nonunit terminal value.
\end{proof}

\begin{remark}[The prime $5$]
The original affine conjecture only concerns $p>5$.
Its extension to $p=5$ is false: direct exact computation gives
$t_5(1)\equiv3$ and $t_5(2)\equiv20\pmod{25}$, so their difference
is not divisible by $5$. The integrality theorem at unit multipliers
includes $p=5$.
\end{remark}

\section{Analytic continuation and coefficient bounds}\label{sec:analyticgroup}
\subsection{Definitions and the derivative criterion}
Throughout this section $p\ge5$. Retain $A_k,S_N,\calB_N,T_N,t_p(n)$
from the preceding sections. Put $a_*=1/3$, $\eps=(p/3)$,
$d=\lfloor p/3\rfloor$, and $z=-d+pa_*\in\{1/3,2/3\}$.
The quotient whose continuation we study is
\begin{equation}\label{an-eq:Hdef}
 \Hanalytic(n)=\frac{T_{pn}-\eps T_n}{\eps p^2n^2A_n(1/3)}
       =\eps p^2n^2t_p(n)\qquad(n\ge1).
\end{equation}

\begin{theorem}\label{an-thm:main}
The sequence \eqref{an-eq:Hdef} has a unique analytic continuation to a
disc about $0$ of radius greater than $1$. This continuation satisfies
\begin{equation}\label{an-eq:H0}
 \Hanalytic(0)=0.
\end{equation}
Assume that $t_p(n)\in\Zp$ for every positive integer $n$ not divisible
by $p$. Then the following two assertions are equivalent:
\begin{enumerate}
\item $t_p(n)\in\Zp$ for every positive integer $n$;
\item $\Hanalytic'(0)=0$.
\end{enumerate}
If $p\ge7$ and constants $a_p,b_p\in\Zp$ satisfy
$t_p(n)\equiv a_p+(n-1)pb_p\pmod{p^2}$ at every positive unit
multiplier, the derivative condition also implies the same congruence
at every positive multiplier.
\end{theorem}

The unit-integrality and unit-affine hypotheses in the last two
assertions have already been established in
Theorems~\ref{thm:13unit} and~\ref{thm:unit-affine-final}. They are not inferred from
analyticity. The construction, \eqref{an-eq:H0}, and the implications of
the theorem are proved below. The exact derivative condition is established below in
Theorem~\ref{dz-thm:main}. Verifying $\Hanalytic'(0)$ to a fixed
$p$-adic precision does not prove that equation.

\subsection{Elementary analytic facts used below}
For a sequence $F(R)$ define $f_j=\D^jF(0)$, where
$\D F(R)=F(R+1)-F(R)$. Its Newton expansion at nonnegative integers is
\[
 F(R)=\sum_{j=0}^R f_j\binom Rj.
\]
We say that $F$ has band $\lambda$ if $f_j\in p^{j+\lambda}\Zp$.
The same terminology is used with coefficients in the complete ring
$\mathcal A=\Zp\langle a\rangle$ of restricted power series in $a$.
All assertions in this section apply in that ring as well.

\begin{lemma}\label{an-lem:band}
The following facts hold.
\begin{enumerate}
\item If $g(X)\in\Zp[[X]]$, then $R\mapsto g(pR)$ has band $0$.
Products of functions of bands $\lambda$ and $\mu$ have band
$\lambda+\mu$. Translation by an element of $\Zp$ preserves a band.
\item If $M(0)=1$ and
$M(R+1)=M(R)(1+ph(R))$, where $h$ has band $0$, then $M$ has band $0$.
It extends analytically to every disc $|R|_p< p^{(p-2)/(p-1)}$.
\item If $f$ has band $-1$, $c\in\Zp$, and $f(c)=0$, then the removable
quotient $g(R)=f(R)/(R-c)$ is analytic and
\begin{equation}\label{an-eq:quotband}
 \vp\bigl(\D^jg(R)\bigr)\ge j-\lfloor\log_p(j+1)\rfloor
 \quad(R\in\Zp,j\ge0).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
For a monomial $R^m$, the $j$th forward difference at zero equals
$j!\left\{\begin{smallmatrix}m\\j\end{smallmatrix}\right\}$ and vanishes
when $m<j$. This proves the first scaled-series assertion. The formula
\[
 \D^j(FG)(R)=\sum_{i=0}^j\binom ji\D^iF(R)\D^{j-i}G(R+i)
\]
proves the product assertion; translation follows from
$\D^jF(c)=\sum_{m\ge j} f_m\binom c{m-j}$.
All these series converge because their coefficients tend to zero.
Applying the product formula to $\D M=pMh$, and inducting on $j$,
proves $\D^jM(0)\in p^j\Zp$. Since
$\vp(j!)\le j/(p-1)$, the Newton series is analytic on the stated disc.

For the last assertion, expand at $c$ and divide exactly:
\[
 g(R)=\sum_{m\ge1}\frac{\D^mf(c)}m\binom{R-c-1}{m-1}.
\]
The $j$th difference of a summand vanishes unless $m\ge j+1$;
each remaining summand has valuation at least $m-1-\vp(m)$.
This is at least $j-\lfloor\log_p(j+1)\rfloor$, since
$m-1-\lfloor\log_p m\rfloor$ is nondecreasing for positive integers
$m$. Analyticity and termwise differencing follow from the same
factorial bound. In particular division by $R-c$ has not been treated
as division by a unit.
\end{proof}

\subsection{Boundary quotients and removal of their central pole}
For $n\ge1$ initially define the removable polynomial quotients
\begin{equation}\label{an-eq:boundaries}
 \omega(n,a)=\frac{S_{pn}(pa)-S_n(a)}{p^2n^2A_n(a)},\qquad
 \beta(n,a)=\frac{\calB_{pn}(pa)-\calB_n(a)}{p^2n^2A_n(a)}.
\end{equation}
These are the previously proved quotients $w_0(n;a)$ and $b_0(n;a)$;
the symbols $\omega,\beta$ distinguish their joint analytic extensions.
Here and below a quotient at a zero of $A_n(a)$ means its polynomial
continuation, already justified by exact division.

The common identities \eqref{eq:adjacent}--\eqref{eq:termination}
and the exact divisions in Sections~\ref{s6:sec:unweighted}
and~\ref{sec:inverseodd} show that these are polynomials in $a$:
both numerators are divisible by
\begin{equation}\label{an-eq:Pn}
 P_n(a)=(a)_n(1-a)_n=(n-1)!^2n^2A_n(a).
\end{equation}
Put $h=(p-1)/2$. Exact cancellation at nonnegative integers $R$ gives
\begin{align}
 M(R,a)&=\frac{A_{pR}(pa)}{A_R(a)}
  =\prod_{\substack{1\le j<pR\\p\nmid j}}
       \left(1-\frac{p^2a^2}{j^2}\right),\label{an-eq:Mb}\\
 L_s(X,a)&=\prod_{j=1}^s
       \frac{(X+j-1+pa)(X+j-pa)}{(X+j)^2},\qquad L_0=1,\notag\\
 F_s(R,a)&=M(R,a)L_s(pR,a)=\frac{A_{pR+s}(pa)}{A_R(a)}.
 \label{an-eq:Fsb}
\end{align}
The ratio $M(R+1,a)/M(R,a)$ is
\[
 Q(pR,a),\qquad Q(X,a)=\prod_{j=1}^{p-1}
        \left(1-\frac{p^2a^2}{(X+j)^2}\right).
\]
Lemma~\ref{an-lem:band} therefore constructs $M$ analytically, with band
$0$ coefficientwise in $\mathcal A$, and $M(R,a)\in1+p\mathcal A$
for $R\in\Zp$. Since $Q(-p-X,a)=Q(X,a)$, uniqueness of the recurrence
on the dense set of nonnegative integers gives
\begin{equation}\label{an-eq:Mreflection}
 M(-R,a)M(R,a)=1\qquad(R\in\Zp).
\end{equation}
Indeed $1/M(-R,a)$ satisfies the same recurrence and takes the same
value at $R=0$.

Define $J(R,a)=F_h(R,a)/p$ and $K(R,a)=(1-2pa)J(R,a)$.
The factor $X+pa$ in $L_h(pR,a)$ is $p(R+a)$; all its other
denominators are units. Hence $J$ and $K$ have band $-1$ in
$\mathcal A$. Reflection of the two local products, followed by
\eqref{an-eq:Mreflection}, gives the exact identity
\begin{equation}\label{an-eq:Jreflectionb}
 J(R,a)J(-1-R,a)=
 \frac{(R+a)(R+1-a)}{(pR+h+pa)(pR+h+1-pa)}.
\end{equation}
To check it directly, the numerator indices in
$L_h(X,a)L_h(-p-X,a)$ cover $j=1,\ldots,p$ except $j=h+1$;
the two missing factors are precisely the denominator displayed in
\eqref{an-eq:Jreflectionb}. The two factors removed in forming $Q$ are
$p(R+a)$ and $p(R+1-a)$.
At $R=-1/2$, it follows that
$K(-1/2,a)^2=(1-2a)^2$. The ring $\Qp\langle a\rangle$ is an
integral domain, so one of the two signs holds identically. At $a=0$,
$M=1$ and $L_h(X,0)=X/(X+h)$; therefore $K(-1/2,0)=1$.
The correct sign is
\begin{equation}\label{an-eq:centralroot}
 K(-1/2,a)=1-2a.
\end{equation}

The two boundary block differences are
\begin{align}
 \Phi_S(R,a)&=\sum_{s=0}^{p-1}F_s(R,a)-1,\notag\\
 \Phi_B(R,a)&=(1-2pa)\sum_{\substack{0\le s<p\\s\ne h}}
       \frac{F_s(R,a)}{2pR+2s+1}
       +\frac{K(R,a)-(1-2a)}{2R+1}.\label{an-eq:PhiB}
\end{align}
Every noncentral denominator is a unit. Equation
\eqref{an-eq:centralroot} and Lemma~\ref{an-lem:band} show that these are
analytic functions of $R$ and that, coefficientwise in $a$,
\begin{equation}\label{an-eq:PhiBand}
 \vp\bigl(\D_R^j\Phi_S(0,a)\bigr),\quad
 \vp\bigl(\D_R^j\Phi_B(0,a)\bigr)
 \ \ge\ r_j:=j-\lfloor\log_p(j+1)\rfloor.
\end{equation}
At every nonnegative integer $R$ the original expressions, after
cancellation, are rational polynomials in $a$. Thus their finite
differences are polynomials as well. This proves exact central-pole
removal before any specialization of a nonunit $2R+1$.

\subsection{Joint continuation by exact monic division}
We use an elementary summation identity. Let $A_R=A_R(a)$ and
$D_R=R^2A_R$. If a sequence $q_n$ satisfies
\[
 \sum_{R<n}A_R\Phi(R)=p^2D_nq_n,
\]
then, for every $N\ge1$,
\begin{equation}\label{an-eq:NewtonAbel}
 L_N(a):=\sum_{j=0}^{N-1}(-1)^jA_j(a)\D^j\Phi(0,a)
 =(-1)^{N-1}p^2N^2A_N(a)\D^{N-1}q_1(a).
\end{equation}
Here the identity is algebraic, so removable parameters cause no issue.
For completeness set
$W_r=\sum_{j=r}^{N-1}\binom jrA_j$ and $H_r=W_r/A_r$ for
$0\le r<N$, with $H_N=0$.
The recurrence $(r+1)^2A_{r+1}=(r+a)(r+1-a)A_r$ gives
\[
 D_{r+1}(H_r+H_{r+1})=N^2A_N\binom{N-1}{r}.
\]
Here is the explicit telescoping certificate. Put
$G_j=j^2A_j\binom{j-1}{r}$ for $j\ge r+1$ and $G_r=0$.
The recurrence and Pascal's identity give
\[
 G_{j+1}-G_j=A_j\left\{(r+a)(r+1-a)\binom jr
                           +(r+1)^2\binom j{r+1}\right\}.
\]
Sum over $r\le j<N$ to obtain the kernel identity. Expanding the
forward differences in $L_N$ gives
$L_N=\sum_{r<N}(-1)^rH_rA_r\Phi(r)$.
Insert $A_r\Phi(r)=p^2(D_{r+1}q_{r+1}-D_rq_r)$ and sum by parts.
The result is
\[
 L_N=p^2N^2A_N\sum_{t=1}^N(-1)^{t-1}
                         \binom{N-1}{t-1}q_t,
\]
which is precisely \eqref{an-eq:NewtonAbel}.

Apply \eqref{an-eq:NewtonAbel} to either boundary block, with $q_n$
equal to $\omega(n,a)$ or $\beta(n,a)$. Since
$A_j(a)\in p^{-2\vp(j!)}\mathcal A$, the series
\[
 L_\infty(a)=\sum_{j\ge0}(-1)^jA_j(a)\D^j\Phi(0,a)
\]
converges in $\Qp\langle a\rangle$: its $j$th term has coefficient
valuation at least
\begin{equation}\label{an-eq:sj}
 s_j=j-\lfloor\log_p(j+1)\rfloor-2\vp(j!)
 \ge\frac{p-3}{p-1}j-\log_p(j+1).
\end{equation}
For every positive integer $m$, $A_N(m)=0$ once $N\ge m$.
The polynomial identity \eqref{an-eq:NewtonAbel} therefore implies
$L_N(m)=0$ for those $N$, and consequently $L_\infty(m)=0$.
Positive integers are dense in $\Zp$; continuity followed by the
uniqueness theorem for power series gives $L_\infty=0$.

Let $\rho_N=\inf_{j\ge N}s_j$. The finite polynomial $L_N$ consequently
has every coefficient in $p^{\rho_N}\Zp$. Multiply
\eqref{an-eq:NewtonAbel} by $(N-1)!^2$ and use \eqref{an-eq:Pn}.
Because $P_N$ has leading coefficient $(-1)^N$, exact long division
by $P_N$ preserves integral coefficients and gives
\begin{equation}\label{an-eq:uniformdecay}
 \D^{N-1}q_1(a)\in
 p^{\rho_N+2\vp((N-1)!)-2}\mathcal A.
\end{equation}
There is no division by a value $P_N(a)$ in this argument.

The lower bound in \eqref{an-eq:sj} is increasing as a function of real
$j\ge1$, so $\rho_N\ge(p-3)N/(p-1)-\log_p(N+1)$.
Legendre's formula also gives
$\vp((N-1)!)=(N-1)/(p-1)-O(\log N)$.
It follows from \eqref{an-eq:uniformdecay} that
\[
 v_{\mathcal A}(\D^{N-1}q_1)\ge N-O(\log N).
\]
Thus
\begin{equation}\label{an-eq:boundaryNewton}
 q(n,a)=\sum_{j\ge0}\D^jq(1,a)\binom{n-1}{j}
\end{equation}
converges uniformly in $a\in\Zp$ and analytically in $n$ on every
disc $|n|_p<p^{(p-2)/(p-1)}$. In particular the boundary values at
$n=0$ exist and are continuous in $a$. This proves the joint
regularity needed in the next section, without an unproved exchange
of a limit and a parameter specialization.

\subsection{The reciprocal-square primitive and the exact boundary values}
For positive integers $m$ set
\[
 f(m)=-\sum_{\substack{1\le j<m\\p\nmid j}}\frac1{j^2},\qquad f(0)=0.
\]
Complete unit reciprocal-square sums modulo $p^s$ vanish modulo
$p^s$: multiplication of the units by $2$ gives $3$ times their sum
equal to zero, and $3$ is a unit. Therefore $m\equiv n\pmod{p^s}$
implies $f(m)\equiv f(n)\pmod{p^s}$ for positive integers $m,n$.
The same estimate at $p^s\to0$ justifies the prescribed value at zero.
Thus $f$ extends uniquely and continuously to $\Zp$.
Its recurrence and symmetries are
\begin{align}
 f(x+1)-f(x)&=
 \begin{cases}-x^{-2},&x\in\Zp^\times,\\0,&x\in p\Zp,
 \end{cases}\label{an-eq:frec}\\
 f(1-x)&=-f(x),\qquad
 f(x/2)+f((x+1)/2)=4f(x).\label{an-eq:fsym}
\end{align}
For the reflection identity, the sum $f(1-x)+f(x)$ is unchanged by
$x\mapsto x+1$ and is zero at $x=0$.
For duplication, the difference between the two sides is likewise
$1$-periodic by \eqref{an-eq:frec} and is zero at zero, since reflection
gives $f(1/2)=0$. A continuous $1$-periodic function on $\Zp$ is
constant, by density of the integers. In particular
\begin{equation}\label{an-eq:thirdsixth}
 f(1/6)=5f(1/3),\qquad f(-x)=-f(x)\quad(x\in p\Zp).
\end{equation}

\begin{proposition}\label{an-prop:boundaryzero}
For every $a\in\Zp$,
\begin{equation}\label{an-eq:boundaryzero}
 \beta(0,a)=-2f(pa),\qquad
 \omega(0,a)=2f(pa)-f(pa/2).
\end{equation}
\end{proposition}
\begin{proof}
Iterate \eqref{eq:adjacent} through $p$ consecutive shifts from $pa$
to $p(a+1)$, and subtract the corresponding short adjacent identity.
Use $A_n(a+1)/A_n(a)=-(n+a)/(n-a)$.
Let $a\in\Zp$ not be an integer, so that $A_n(a)\ne0$ for every $n$,
let $n=p^s$, and let $s\to\infty$. The joint continuation proved above
gives
\begin{align}
 \beta(0,a+1)-\beta(0,a)&=2\sum_{j=1}^{p-1}\frac1{(pa+j)^2},
 \label{an-eq:betashift}\\
 \omega(0,a+1)+\omega(0,a)&=-2\sum_{j=1}^{p-1}
       \frac{(-1)^j}{(pa+j)^2}.\label{an-eq:omegashift}
\end{align}
Here are the details at the apparently exceptional $j=0$ term.
Before taking the limit, its combined contribution is
$+2(M(n,a)-1)/(p^2a(n-a))$ for the $\omega$ shift and its negative
for the $\beta$ shift. Both tend to zero, since $M(n,a)\to1$ and $a\ne0$.
This sign distinction is immaterial to the limiting identities but
is retained in the finite expressions. For $j\ge1$ the terminal ratio tends to $1$ and the denominator
$(pa+j)(pn-pa-j)$ tends to $-(pa+j)^2$.
The nonintegral $a$ are dense in $\Zp$, and both sides are continuous
in~$a$. This proves the two shift identities for every $a\in\Zp$.

To compute the initial values, differentiate the defining polynomial
numerators at $a=0$. One has $A_n'(0)=1/n$,
$S_N'(0)=H_{N-1}$, and
$\calB_N'(0)=2(H_{N-1}-H_{2N-1})$. With
$U_1(L)=\sum_{1\le j<L,\,p\nmid j}j^{-1}$ this yields exactly
\begin{equation}\label{an-eq:zeroanchors}
 \omega(n,0)=\frac{U_1(pn)}{pn},\qquad
 \beta(n,0)=\frac{2\{U_1(pn)-U_1(2pn)\}}{pn}.
\end{equation}
If $p^t\mid L$, reflection $j\mapsto L-j$ and the complete
reciprocal-square sum give $\vp(U_1(L))\ge2t$.
Indeed $2U_1(L)\equiv-LU_2(L)\pmod{p^{2t}}$ and
$U_2(L)\in p^t\Zp$. Apply this with $n=p^s$ and $L=pn,2pn$.
Equation \eqref{an-eq:zeroanchors} tends to zero, so
$\omega(0,0)=\beta(0,0)=0$.

The proposed formula for $\beta$ satisfies \eqref{an-eq:betashift} by
\eqref{an-eq:frec}, with the same initial value.
For $\omega$, duplication gives
\[
 f(pa/2)+f(p(a+1)/2)
 =4f(pa)-4\sum_{\substack{1\le j<p\\j\text{ odd}}}(pa+j)^{-2}.
\]
Together with $f(p(a+1))=f(pa)-\sum_{j=1}^{p-1}(pa+j)^{-2}$,
this verifies \eqref{an-eq:omegashift}. The initial value is again zero.
Agreement at nonnegative integers follows by recurrence; continuity
then gives agreement on all $\Zp$.
\end{proof}

\subsection{The exact zero for the third-parameter combination}
For $1\le k\le d$ define
\[
 M_k(n,a)=M(n,a)\prod_{j=1}^k
             \frac{j+p(n-a)}{j-p(n+a)},\qquad
 R_k(n,a)=\frac{2M_k(n,a)}{(-k+pa)(pn+k-pa)}.
\]
All denominators in these finite products are units at $a=1/3$ and
$n\in\Zp$. Iterating the two adjacent identities and using the
symmetry of $S_N$ and the antisymmetry of $\calB_N$ gives
\begin{equation}\label{an-eq:Hnodes}
 \Hanalytic(n)=2\omega(n,1/3)-3\beta(n,1/3)
       -\sum_{k=1}^d(3-2(-1)^k)R_k(n,1/3).
\end{equation}
This is an exact identity at positive integers and therefore defines
an analytic continuation of \eqref{an-eq:Hdef}. Its radius is greater
than $1$: besides the boundary radius already proved, all finite
denominator roots in $n$ have norm $p$.

Put $c=p/3$, $e=\lfloor d/2\rfloor$, and
$Q_2(c)=\sum_{k=1}^d(3-2(-1)^k)/(k-c)^2$.
At $n=0$, $M=1$, all finite product ratios equal $1$, and
$R_k(0,1/3)=-2/(k-c)^2$. Proposition~\ref{an-prop:boundaryzero}
therefore gives
\begin{equation}\label{an-eq:H0calculation}
 \Hanalytic(0)=10f(c)-2f(c/2)+2Q_2(c).
\end{equation}
Splitting the indices by parity gives
\[
 Q_2(c)=5\sum_{k=1}^d\frac1{(k-c)^2}
             -\sum_{r=1}^e\frac1{(r-c/2)^2}.
\]
Use \eqref{an-eq:frec} along these unit intervals and then reflection.
Since $c-d$ is $1/3$ or $2/3$, and $c/2-e$ is $1/6$ or $5/6$,
in each case with sign $\eps$, the result is
\[
 Q_2(c)=\eps\{5f(1/3)-f(1/6)\}-5f(c)+f(c/2)
       =-5f(c)+f(c/2)
\]
by \eqref{an-eq:thirdsixth}. Substitution in \eqref{an-eq:H0calculation}
proves the exact equality \eqref{an-eq:H0}. This argument uses no
finite-precision approximation to the boundary values.

\subsection{Quantitative coefficients for the actual weighted block}
We require a stronger coefficient bound than mere analyticity.
For the fixed $a_*=1/3$ and oriented $z=-d+pa_*$, put
\[
 M_*(R)=\frac{A_{pR}(z)}{A_R(a_*)},\qquad
 F_s^*(R)=M_*(R)\prod_{j=1}^s
       \frac{(pR+j-1+z)(pR+j-z)}{(pR+j)^2}.
\]
Their values at integers have their canceled meanings. The macro ratio
is $Q_*(pR)$, where $Q_*(X)$ is the product of the two unit numerator
products, divided by $\prod_{j=1}^{p-1}(X+j)^2$.
The omitted numerator indices are $j=d+1$ and $j=p-d$; the two omitted
factors are $p(R+a_*)$ and $p(R+1-a_*)$.
Modulo $p$, each unit numerator product runs once over the nonzero
residues, so $Q_*(X)\equiv1\pmod p$ coefficientwise in $\Zp[[X]]$.
Lemma~\ref{an-lem:band} gives band $0$ for $M_*$, and reflection gives
$M_*(-R)M_*(R)=1$ just as before.

Set $J_*(R)=F_h^*(R)/p$. Exactly one local numerator factor is
$p(R+a_*)$, so $J_*$ has band $-1$. The reflected local product gives
\[
 J_*(R)J_*(-1-R)
 =\frac{(R+a_*)(R+1-a_*)}{(pR+h+z)(pR+h+1-z)}.
\]
At $R=-1/2$ the right side is $1$, because $z\in\{a_*,1-a_*\}$.
To choose the square root, reducing the unit factors of $J_*$ modulo
$p$ gives
\[
 J_*(R)\equiv\frac{R+a_*}{h-d}\pmod p.
\]
Indeed their factorial quotient is
$(-1)^d(h-d-1)!(h+d)!/h!^2\equiv1/(h-d)$.
Since $h-d\equiv z-1/2=\eps(a_*-1/2)\pmod p$, we obtain
\begin{equation}\label{an-eq:Jstarroot}
 J_*(-1/2)=\eps.
\end{equation}

The actual weighted block difference is the analytic function
\begin{equation}\label{an-eq:actualPhi}
 \Phi(R)=2\sum_{s=0}^{p-1}F_s^*(R)-2\eps
 -\sum_{\substack{0\le s<p\\s\ne h}}
       \frac{F_s^*(R)}{2pR+2s+1}
 +\frac{\eps-J_*(R)}{2R+1}.
\end{equation}
At nonnegative integers its exact interpretation is
\[
 \Phi(R)=\frac{T_{p(R+1)}-T_{pR}}{A_R(1/3)}
                  -\eps\frac{4R+1}{2R+1}.
\]
Consequently
\[
 \sum_{R<n}A_R(1/3)\Phi(R)
        =\eps p^2n^2A_n(1/3)\Hanalytic(n).
\]
Equations \eqref{an-eq:Jstarroot} and \eqref{an-eq:quotband} prove
\begin{equation}\label{an-eq:actualband}
 \vp(\D^j\Phi(0))\ge j-\lfloor\log_p(j+1)\rfloor.
\end{equation}

Write $\alpha_j=\D^j\Hanalytic(1)$. The Newton--Abel identity now gives
\[
 \sum_{j<N}(-1)^jA_j(1/3)\D^j\Phi(0)
 =(-1)^{N-1}\eps p^2N^2A_N(1/3)\alpha_{N-1}.
\]
Because \eqref{an-eq:Hnodes} is continuous on $\Zp$, its values are
bounded. Hence all $\alpha_j$, being integral combinations of these
values, have a common lower valuation bound. At $N=p^s$, the right
side therefore tends to zero: $A_{p^s}(1/3)$ is a unit.
The convergent infinite sum on the left is consequently zero.
Its tail and \eqref{an-eq:actualband} imply
\begin{equation}\label{an-eq:actualdecay}
 \vp(\alpha_{N-1})\ge
 N-\lfloor\log_p(N+1)\rfloor-2-2\vp(N)-\vp(A_N(1/3)).
\end{equation}
Here we used $A_j(1/3)\in\Zp$ and the fact that
$j-\lfloor\log_p(j+1)\rfloor$ is nondecreasing.

\begin{lemma}\label{an-lem:tailcoeff}
Write $\Hanalytic(X)=\sum_{m\ge0}c_mX^m$. For $m\ge p$,
\[
 c_m\in\begin{cases}p^2\Zp,&p=5,\\p^4\Zp,&p\ge7.\end{cases}
\]
\end{lemma}
\begin{proof}
The coefficients of $\binom{X-1}{N-1}$ have denominator dividing
$(N-1)!$. Thus it is enough, by \eqref{an-eq:actualdecay}, to bound
\[
 B_p(N)=N-\lfloor\log_p(N+1)\rfloor-2-2\vp(N)
       -\vp(A_N(1/3))-\vp((N-1)!)
\]
for $N\ge p+1$. At $N=p+1$, the terminal coefficient is a unit,
and direct substitution gives $B_p(p+1)=p-3$, which has the required
size. It remains to consider $N\ge p+2$. The exact valuation is
\[
 \vp(A_N(1/3))=\sum_{r\ge1}
       \left(\left\lfloor\frac{3N}{p^r}\right\rfloor
             -3\left\lfloor\frac N{p^r}\right\rfloor\right),
\]
so it is at most $2\lfloor\log_p(3N)\rfloor$.
For $p+2\le N<3p$ and $p\ge11$, it is at most $2$.
If $N\ne2p$, this gives $B_p(N)\ge N-7\ge6$;
if $N=2p$, directly $B_p(N)=2p-6$.
The two finite small-prime intervals are
\[
\begin{array}{c|rrrrrrrrrrrr}
p=5,\ N&7&8&9&10&11&12&13&14\\\hline
B_p(N)&2&3&2&3&5&5&6&6\\[2pt]
p=7,\ N&9&10&11&12&13&14&15&16&17&18&19&20\\\hline
B_p(N)&5&5&6&6&7&8&10&11&10&11&11&12
\end{array}
\]
Each entry follows from the displayed floor formula and Legendre's
formula, so these are exact finite base cases.
For $3p\le N<p^2$, use
$\lfloor\log_p(N+1)\rfloor\le2$, $\vp(N)\le1$,
$\vp(A_N)\le4$, and $\vp((N-1)!)\le(N-1)/p$.
They give $B_p(N)\ge N(1-1/p)-10+1/p$, which is greater than $2$
for $p=5$ and greater than $4$ for $p\ge7$.
Finally let $N\ge p^2$ and $t=\lfloor\log_pN\rfloor\ge2$.
The general estimates give
\[
 B_p(N)\ge\frac{p-2}{p-1}N+\frac1{p-1}-5t-5.
\]
At $p=5,t=2,N=25$ this lower bound is $4$, and at $p=7,t=2,N=49$
it is $26$. For larger $p$ or larger $t$ its minimum only increases;
the increment in $t$ is at least $(p-2)p^t-5>0$.
This proves the required bounds for every $N$, and hence every
coefficient $c_m$ in the stated range.
\end{proof}

\begin{corollary}[Coefficientwise lifting from the unit values]
\label{an-cor:coefficientlift}
Under the unit-integrality hypothesis of Theorem~\ref{an-thm:main},
$\Hanalytic(X)\in p^2X\Zp\langle X\rangle$. In particular, for every
positive integer $n$,
$\vp(t_p(n))\ge-\vp(n)$.
If $p\ge7$ and the unit affine law in that theorem holds, then
coefficientwise
\begin{equation}\label{an-eq:coefficientcubic}
 \Hanalytic(X)\equiv
 \eps p^2(a_p-pb_p)X^2+\eps p^3b_pX^3\pmod{p^4\Zp\langle X\rangle}.
\end{equation}
Consequently
\begin{equation}\label{an-eq:improvedvaluation}
 \vp(t_p(n))\ge\min\{0,\,2-\vp(n)\}.
\end{equation}
In particular the original normalization is integral whenever
$\vp(n)\le2$.
\end{corollary}
\begin{proof}
By Lemma~\ref{an-lem:tailcoeff}, all coefficients in degrees at least
$p$ are in $p^2\Zp$. Values at $X=1,\ldots,p-1$ lie in $p^2\Zp$
by unit integrality and \eqref{an-eq:Hdef}; the value at zero is exactly
zero. The matrix evaluating polynomials of degree at most $p-1$ at
$0,1,\ldots,p-1$ is an integral Vandermonde matrix with unit
determinant. Thus its inverse is integral, and every lower coefficient
is also in $p^2\Zp$. The constant coefficient is zero.

For the second assertion subtract the displayed cubic polynomial.
The same $p$ values now lie in $p^4\Zp$, by the unit affine law and
the exact zero. Its coefficients in degrees at least $p$ are in
$p^4\Zp$ by the stronger part of Lemma~\ref{an-lem:tailcoeff}.
The same Vandermonde argument proves \eqref{an-eq:coefficientcubic}.
Thus $c_1\in p^4\Zp$, $c_2\in p^2\Zp$, $c_3\in p^3\Zp$, and
$c_m\in p^4\Zp$ for $m\ge4$. For $e=\vp(n)\ge1$, this gives
$\vp(\Hanalytic(n))\ge\min\{4+e,2+2e\}$; divide by $p^2n^2$.
The case $e=0$ is the unit-integrality hypothesis.
\end{proof}

\begin{remark}[Using a certified finite derivative precision]
\label{an-rem:finiteprecision}
The first part of Corollary~\ref{an-cor:coefficientlift} shows that a
rigorously certified statement $\Hanalytic'(0)\in p^K\Zp$ implies original
integrality for every $n$ with $\vp(n)\le K-2$.
If the unit affine law holds, \eqref{an-eq:coefficientcubic} shows that
the same certificate implies the affine law whenever
$\vp(n)\le K-4$.
These are implications for all integers in the indicated valuation
range, not just for the finitely many $n$ used to compute a derivative
certificate. They do not prove the exact derivative equation.
\end{remark}

\subsection{Completion of the derivative criterion}
If the full integrality assertion holds, then along $n=p^s$,
$\Hanalytic(p^s)\in p^{2+2s}\Zp$. Since $\Hanalytic(0)=0$, the limit of
$\Hanalytic(p^s)/p^s$ is $\Hanalytic'(0)$ and has valuation tending to infinity.
Thus $\Hanalytic'(0)=0$ is necessary.

Conversely suppose $\Hanalytic'(0)=0$. Together with \eqref{an-eq:H0}, this
allows exact analytic division and defines
\[
 \tau(X)=\frac{\eps\Hanalytic(X)}{p^2X^2}.
\]
Its coefficients of degree at least $p-1$ are integral for $p=5$
and in $p^2\Zp$ for $p\ge7$, by Lemma~\ref{an-lem:tailcoeff}.
At positive unit integers its values are precisely the original
$t_p(n)$, and by continuity the same unit-integrality statements hold
on all $\Zp^\times$.

We use the following elementary principle. If a restricted power
series has coefficients in $p^q\Zp$ in all degrees at least $p-1$,
and takes values in $p^q\Zp$ on $\Zp^\times$, then every coefficient
lies in $p^q\Zp$. Otherwise divide by the smallest coefficient
valuation, which is attained among the finitely many lower degrees.
Reduction gives a nonzero polynomial of degree at most $p-2$ that
vanishes at all $p-1$ nonzero residues, a contradiction.
Apply this with $q=0$ to $\tau$ to prove full integrality.
For $p\ge7$, apply it with $q=2$ to
$\tau(X)-a_p-(X-1)pb_p$ to extend the unit affine law. This completes
the proof of Theorem~\ref{an-thm:main}.

\subsection{An explicit derivative formula}
The derivative scalar can be written without any limit of
nonunit original sums. Let
\[
 u_\omega(a)=\partial_n\omega(0,a),\quad
 u_\beta(a)=\partial_n\beta(0,a),\quad
 \mu(a)=\partial_n M(0,a),\quad c=p/3.
\]
Differentiating the finite node product in \eqref{an-eq:Hnodes} gives
\begin{equation}\label{an-eq:derivexplicit}
 \Hanalytic'(0)=2u_\omega(1/3)-3u_\beta(1/3)+2\mu(1/3)Q_2(c)+2p\mathcal S(c),
\end{equation}
where
\[
 \mathcal S(c)=\sum_{k=1}^d\frac{3-2(-1)^k}{(k-c)^2}
     \left(2\sum_{j=1}^k\frac1{j-c}-\frac1{k-c}\right).
\]
Every term and derivative in this equation is defined by a convergent
analytic construction above. Alternatively, with
$\alpha_j=\D^j\Hanalytic(1)$ and $H_j=\sum_{r=1}^jr^{-1}$,
\[
 \Hanalytic'(0)=\sum_{j\ge1}(-1)^{j+1}H_j\alpha_j.
\]
The series converges by \eqref{an-eq:actualdecay}.

The following section proves this derivative is exactly zero using
terminating nodes and a divisibility split. Finite approximations to
the displayed series provide checks only.
\section{The exact derivative cancellation}\label{sec:derivativegroup}
\subsection{Statement and the analytic input}
Fix a prime $p>3$ and $d=\lfloor p/3\rfloor$.
Retain the common weight $\sigma_k=3-2(-1)^k$ and write
\[
 K_N(x)=2\prod_{j=1}^{N-1}(1-x^2/j^2).
\]
The identities \eqref{eq:adjacent}--\eqref{eq:termination} apply to
this kernel throughout the derivative calculation.
We use the following precise analytic input, proved by exact monic
polynomial division and a uniformly convergent Newton expansion in
the preceding analytic sections, in particular the exact Newton--Abel
identity \eqref{an-eq:NewtonAbel} and the uniform bound
\eqref{an-eq:uniformdecay}.

\medskip\noindent
\textbf{Joint regularity established above.}
The removable boundary quotients $\omega(n,a)$ and $\beta(n,a)$
of~\eqref{an-eq:boundaries}
extend analytically in $n$ to a disc about $0$ of radius greater
than $1$, uniformly for $a\in\Zp$. Their $n$ derivatives at $n=0$ are
continuous in $a$. To see this, let $q_n$ be either quotient and write
$q_n=\sum_{j\ge0}\binom{n-1}j\D^jq_1$. By \eqref{an-eq:uniformdecay} the
coefficients of $\D^jq_1(a)$ have valuation at least $j-O(\log j)$, and
\[
 \frac{d}{dn}\binom{n-1}j\Big|_{n=0}=(-1)^{j+1}H_j
\]
has valuation at least $-\log_pj$. The series differentiated term by term
therefore converges uniformly in $a\in\Zp$, and each of its terms is
continuous in $a$. Its sum is the derivative, because the Newton series
converges in the Gauss norm of a disc of radius greater than~$1$ in~$n$,
so that its coefficient of~$n$ is the sum of the coefficients of~$n$ of
its terms. The same holds for
\[
 M(n,a)=\prod_{\substack{1\le j<pn\\p\nmid j}}
                 \left(1-\frac{p^2a^2}{j^2}\right)
\]
when the product, initially defined at positive integers $n$, is
continued by its block recurrence, with $M(0,a)=1$.

Define
\begin{align}
 M_k(n,a)&=M(n,a)\prod_{j=1}^k
             \frac{j+p(n-a)}{j-p(n+a)},\notag\\
 R_k(n,a)&=\frac{2M_k(n,a)}{(-k+pa)(pn+k-pa)},\notag\\
 \Hanalytic(n,a)&=2\omega(n,a)-3\beta(n,a)
                   -\sum_{k=1}^d\sigma_k R_k(n,a).
 \label{dz-eq:Hdef}
\end{align}
The finite denominators are units for $n,a\in\Zp$.
Thus $\partial_n\Hanalytic(0,a)$ is continuous in $a$.

\begin{theorem}\label{dz-thm:main}
For every prime $p>3$,
\begin{equation}\label{dz-eq:main}
 \partial_n\Hanalytic(0,1/3)=0.
\end{equation}
\end{theorem}

For orientation, with $\eps=(p/3)$ and
\[
 T_N=\sum_{k=0}^{N-1}\frac{4k+1}{2k+1}A_k(1/3),
\]
the adjacent identities and $A_k(x)=A_k(1-x)$ give
\[
 \Hanalytic(n,1/3)=\frac{T_{pn}-\eps T_n}
                  {\eps p^2n^2A_n(1/3)}.
\]
Theorem~\ref{an-thm:main} proves $\Hanalytic(0,1/3)=0$ and reduces the
extension from unit multipliers to all multipliers to precisely
\eqref{dz-eq:main}. We now prove that exact equation.

\subsection{Unit reciprocal primitives and continuous finite sums}
For $s\ge1$ let $F_s$ be the continuous extension of
\begin{equation}\label{dz-eq:Fdef}
 F_s(m)=\sum_{\substack{1\le j<m\\p\nmid j}}j^{-s}
 \quad(m\ge1),\qquad F_s(0)=0.
\end{equation}
These functions are analytic on each residue disc modulo $p$.
Here are elementary constructions and summation facts sufficient for
all limit operations below.

\begin{lemma}\label{dz-lem:primitive}
Let $\mathcal T$ be a compact parameter polydisc. For each
$r\in\{0,\ldots,p-1\}$, suppose that $q(r+py,t)$ is represented
by a power series that converges uniformly for $y\in\Zp$ and
$t\in\mathcal T$. Fix the residue class modulo $p$ of a
nonnegative integer endpoint $E$. Then the finite sum
$\sum_{0\le x<E}q(x,t)$ has a joint continuous extension in
$(E,t)$ on that endpoint residue disc and $\mathcal T$.
The same statement holds with a specified parity of the summation
indices, after the ordinary congruence class of the integer endpoint
modulo $2p$ is fixed. Each such parity branch is continued separately;
parity is not regarded as a continuous function on $\Zp$.
The same holds for a sum over the indices prime to~$p$ when the
hypothesis is required only for $1\le r\le p-1$.

The following consequences will be used. In the first two the kernel is
assumed to satisfy the hypothesis above, so that it is given by a
uniformly convergent power series on every residue disc modulo $p$,
jointly in the index and the parameters. In the third this is assumed
only on the residue discs $r+p\Zp$ with $1\le r\le p-1$; the kernels of
the applications have poles on $p\Zp$.
\begin{enumerate}
\item For a kernel $\phi(x,L)$ on $\Zp^2$,
\[
 \lim_{L\to0}\sum_{x=1}^{L-1}\phi(x,L)=-\phi(0,0).
\]
\item If $\phi(x,0)=g(x)$ is even and $L\to0$ through odd integers in a
fixed class modulo $2p$, then each of the odd-index and even-index
subsums in the preceding display tends to $-g(0)/2$.
\item A sum over the unit indices $0\le j<N$ of such a kernel tends to
zero when $N\to0$ through multiples of $p$ and its parameters tend to
fixed values.
\end{enumerate}
The assertions concern continuations of finite sums; the integer
lengths need not remain bounded in the ordinary absolute value.
\end{lemma}
\begin{proof}
On each residue disc the kernel can be uniformly approximated by
polynomials, uniformly also in the parameters. For a polynomial, the
finite summation is a polynomial: express its monomials in the
binomial basis and use
\[
 \sum_{x=0}^{L-1}\binom{x}{j}=\binom{L}{j+1}.
\]
Restricting indices to a residue class replaces $x$ by $r+px$;
restricting their parity replaces $x$ by $2x$ or $2x+1$.
At nonnegative integer endpoints a finite sum cannot increase the
$p$-adic sup norm of an error. Density of those endpoints in the
relevant residue disc gives the same bound for the polynomial
continuations. They therefore converge uniformly, proving the
continuity statement.

For the first consequence include the term $x=0$ and then subtract it.
For the second, reflection $x\mapsto L-x$ exchanges parity, because $L$
is odd. The odd-index sum of $\phi(x,L)$ is therefore the even-index sum
of $\phi(L-x,L)$. It differs from the even-index sum of $\phi(x,L)$ by a
finite sum of the kernel $\phi(L-x,L)-\phi(x,L)$. By the ultrametric
inequality this difference is at most the supremum of the kernel over
$x\in\Zp$, which tends to zero as $L\to0$ because $g$ is even. Both
subsums have limits by the continuity statement. So the two limits agree,
and their sum is $-g(0)$. In the applications $L=p^r$, which lies in the
class of $p$ modulo $2p$. For a sum over the indices prime to~$p$,
and in particular for the third consequence, extend the kernel by zero on
$p\Zp$. The extended kernel satisfies the hypothesis, and its sum over all
$0\le x<N$ is the sum over the unit indices. For the third consequence the
continuous extension of this sum at $N=0$ is the empty sum, which is
zero.
\end{proof}

For clarity, existence of the primitives \eqref{dz-eq:Fdef} can also be
seen directly from their block differences:
\[
 F_s(p(y+1))-F_s(py)=\sum_{j=1}^{p-1}(py+j)^{-s}.
\]
The right side is a power series in $py$ with integral coefficients.
Its $j$th forward difference has valuation at least $j$; discrete
summation replaces $\binom yj$ by $\binom y{j+1}$. The factorial
bound $\vp((j+1)!)\le(j+1)/(p-1)$ proves convergence on a disc of
radius greater than $1$. Finite shifts give the other residue discs.
In particular all uses of Lemma~\ref{dz-lem:primitive} below are within
this elementary analytic class.

Put
\begin{equation}\label{dz-eq:ukappa}
 u=F_1,\qquad f=-F_2,\qquad \kappa=\frac p2 f'(0).
\end{equation}
The difference equations, reflection, and differentiation give
\begin{align}
 F_s(x+1)-F_s(x)&=\begin{cases}x^{-s},&p\nmid x,\\0,&p\mid x,\end{cases}
 \label{dz-eq:Frec}\\
 F_s(1-x)&=(-1)^{s+1}F_s(x),\notag\\
 u'&=f,\qquad f'(x)=2F_3(x)+f'(0).\label{dz-eq:derivprimitive}
\end{align}
Indeed the difference of either side of each identity is the same;
a continuous $1$-periodic function on $\Zp$ is constant. The constants
are evaluated at zero. On $p\Zp$, $u$ is even and $F_2$ is odd,
which also gives $u'(0)=0$.
The duplication and third-point identities are
\begin{equation}\label{dz-eq:duplication}
 F_2(x)+F_2(x+1/2)=4F_2(2x),\qquad
 F_2(1/6)=5F_2(1/3).
\end{equation}
For the first, use \eqref{dz-eq:Frec} and evaluate the resulting periodic
constant at zero, where reflection gives $F_2(1/2)=0$.
The second follows by substituting $x=1/6$ and using reflection.
Differentiating duplication at zero gives $f'(1/2)=7f'(0)$, hence
\begin{equation}\label{dz-eq:F3half}
 F_3(1/2)=3f'(0)=\frac{6\kappa}{p}.
\end{equation}
The local expansions needed below are
\begin{equation}\label{dz-eq:localexp}
 u(x)=\frac\kappa p x^2+O(x^4),\qquad
 F_2(x)=-\frac{2\kappa}{p}x+O(x^3)\qquad(x\to0).
\end{equation}
In particular $g(v)=u(pv)/v^2$ has a removable singularity at zero,
is even analytic on $\Zp$, and has $g(0)=p\kappa$.

\subsection{Terminating nodes and the exact derivative formula}
For an integer $m\ge0$ define
\[
 D_m(X)=\prod_{j=1}^m\frac{1+X/j}{1-X/j},\qquad
 H_m=\sum_{j=1}^m\frac1j,
\]
with empty products and sums equal to $1$ and $0$, respectively.
We use even $m$, and put $M=pm+d$.
For every positive integer $n$, iteration of \eqref{eq:adjacent} gives
the following identity of rational functions in $a$:
\begin{equation}\label{dz-eq:Hnumerator}
 \Hanalytic(n,a)=\frac{W(n,a)}{p^2n^2A_n(a)},
\end{equation}
where
\[
 W(n,a)=2(-1)^d S_{pn}(pa-d)-3\calB_{pn}(pa-d)
                         -2S_n(a)+3\calB_n(a).
\]
To check the formula, note that
$K_{pn}(pa-k)=p^2n^2A_n(a)R_k(n,a)$ and that the accumulated
coefficient of this term in $2S_{pn}(pa)-3\calB_{pn}(pa)$ is
$3-2(-1)^k$.

Now let $n>m$. At $a=-m$, \eqref{eq:termination} makes $W(n,-m)=0$, and
direct factor differentiation gives
\begin{equation}\label{dz-eq:Aderivative}
 \partial_a A_n(-m)=\frac{D_m(n)}n.
\end{equation}
Therefore the removable quotient is evaluated by differentiating
once with respect to $a$:
\begin{equation}\label{dz-eq:LHopital}
 \Hanalytic(n,-m)=\frac{\partial_aW(n,-m)}{p^2nD_m(n)}.
\end{equation}
The elementary anchor derivatives are
\[
 S_N'(0)=H_{N-1},\qquad
 \calB_N'(0)=2(H_{N-1}-H_{2N-1}).
\]
Differentiating the adjacent recurrences through $m$ or $M$ steps
and using $(-1)^M=(-1)^{pm+d}=(-1)^d$, which holds because $m$ is even,
yields
\begin{align}
 \partial_aW(n,-m)
  ={}&p\{-4u(pn)+6u(2pn)\}\notag\\
    &-p\sum_{j=1}^{M}\sigma_j K_{pn}'(-j)
          +\sum_{j=1}^{m}\sigma_j K_n'(-j).
 \label{dz-eq:nodeexact}
\end{align}
Here the cancellation of the nonunit harmonic terms uses exactly
$H_{pn-1}=u(pn)+p^{-1}H_{n-1}$ and its $2n$ analogue.

For $1\le j<N$, differentiating the finite product $K_N$ at its
simple root gives
\begin{align}
 K_N'(-j)&=-\frac{2N}{j(j-N)}D_{j-1}(N)\notag\\
 &=-\frac{2N}{j^2}
       -\frac{2N^2}{j^2}\left(2H_j-\frac1j\right)+O(N^3).
 \label{dz-eq:Kderivative}
\end{align}
For each fixed $m$, the right side of \eqref{dz-eq:LHopital}, using
\eqref{dz-eq:nodeexact} and the exact first line of
\eqref{dz-eq:Kderivative}, is analytic in a sufficiently small disc
about $n=0$, after cancelling its displayed factor $n$.
It agrees with the original removable quotient at $n=p^s>m$ for all
sufficiently large $s$. Analytic uniqueness therefore identifies it
with the joint continuation near zero. No uniform radius in $m$ is
required for this step.

Define the unshifted harmonic sums
\begin{equation}\label{dz-eq:unshiftedS}
 Q(t)=\sum_{j=1}^t\frac{\sigma_j}{j^2},\qquad
 \mathrm S(t)=\sum_{j=1}^t\frac{\sigma_j}{j^2}
                                  \left(2H_j-\frac1j\right).
\end{equation}
Since $D_m(n)=1+2nH_m+O(n^2)$ and
$u(pn)=p\kappa n^2+O(n^4)$, equations
\eqref{dz-eq:LHopital}--\eqref{dz-eq:Kderivative} prove
\begin{align}
 \Hanalytic(0,-m)&=2\{Q(M)-p^{-2}Q(m)\},\notag\\
 \partial_n\Hanalytic(0,-m)
   &=20\kappa+2p\mathrm S(M)-2p^{-2}\mathrm S(m)
                        -4H_m\{Q(M)-p^{-2}Q(m)\}.
 \label{dz-eq:nodederivative}
\end{align}
In particular every contribution of the macro product in
\eqref{dz-eq:Hdef} is already included in this exact formula.

Set
\begin{equation}\label{dz-eq:Rdef}
 \mathcal R_m=\mathrm S(M)-p^{-3}\mathrm S(m)
                 -\frac2p H_m\{Q(M)-p^{-2}Q(m)\}.
\end{equation}
We shall prove
\begin{equation}\label{dz-eq:Rtarget}
 \lim_{\substack{L=p^r\to0\\L\equiv1\ (3)}}
       \mathcal R_{(L-1)/3}=-\frac{10\kappa}{p}.
\end{equation}
Since $m=(L-1)/3$ is even and $-m\to1/3$, joint regularity and
\eqref{dz-eq:nodederivative} then imply Theorem~\ref{dz-thm:main}.

\subsection{An exact shifted minimum identity}
This section is purely finite and has no prime hypothesis. Let $T\ge5$
be odd with $3\nmid T$, and put $b=T/3$, $e=\lfloor T/3\rfloor$,
and $h=(T-1)/2$. Define
\begin{align*}
 \mathcal S(T)&=\sum_{k=1}^e\frac{\sigma_k}{(k-b)^2}
       \left(2\sum_{j=1}^k\frac1{j-b}-\frac1{k-b}\right),\\
 J_s(T)&=\sum_{k=1}^h\frac1{(k-b)^s},\\
 \mathcal O(T)&=\sum_{\substack{1\le i<j<T\\j\text{ odd}}}
                     \frac1{(i-b)(j-b)^2},\\
 \mathcal Z(T)&=\sum_{\substack{i,j,k\ge1\\i+j+k=T}}
                     \frac1{(i-b)(j-b)(k-b)}.
\end{align*}

With $N=T$ and $c=b$, these are respectively
$S_c,J_r(c),O_c,Z_c$ from Lemma~\ref{c1-lem:exact}. That lemma,
including its square companion, therefore gives the exact identities
\begin{equation}\label{dz-eq:minimum}
 \mathcal S(T)=8\mathcal O(T)-\frac12J_3(T)+\frac13\mathcal Z(T),
\end{equation}
\begin{equation}\label{dz-eq:QJ}
 \sum_{k=1}^{e}\frac{\sigma_k}{(k-b)^2}=J_2(T).
\end{equation}
The proof applies to every odd $T\ge5$ with $3\nmid T$, so it
applies to both lengths used below, without a prime hypothesis on $T$.
\subsection{Removing one layer of indices divisible by \texorpdfstring{$p$}{p}}\label{dz-sec:scaled}
From now on let $L=p^r\equiv1\pmod3$, $N=pL$, and put
\begin{equation}\label{dz-eq:scaledparams}
 a=L/3,\quad c=N/3=pa,\quad m=(L-1)/3,\quad M=pm+d.
\end{equation}
Thus $M=\lfloor N/3\rfloor$. If $p\equiv2\pmod3$ take even $r$;
otherwise all $r$ are allowed. All $o(1)$ terms in the rest of the
proof tend to zero along this sequence as $r\to\infty$.
For $X=\mathcal S,\mathcal O,\mathcal Z,J_3$ put
\[
 D_X=X(N)-p^{-3}X(L),\qquad
 A_L=\sum_{k=1}^{L-1}(k-a)^{-1}.
\]
For $0<k<L$, the nonzero integer $3k-L$ has valuation at most
$r-1$. Thus $L A_L$ and $L^2J_2(L)$ are bounded $p$-adically.
We retain these finite expressions explicitly and never assume that
either has a limit on its own.

\subsubsection{The half-interval single sum}
The indices divisible by $p$ give exactly $p^{-3}J_3(L)$.
The remaining unit terms, translated by $c\in p\Zp$, give
\[
 D_{J_3}=F_3((N+1)/2-c)-F_3(-c)
        =F_3(1/2+N/6)-F_3(-N/3).
\]
Using \eqref{dz-eq:F3half},
\begin{equation}\label{dz-eq:DJ}
 D_{J_3}=\frac{6\kappa}{p}+o(1).
\end{equation}

\subsubsection{The triple sum}
After the all-divisible triples are removed, a triple has either
three unit entries or exactly one entry divisible by $p$.
The all-unit part tends to zero. Here is an explicit justification
which avoids any interchange with a singular denominator.
Write its entries as $\alpha+px,\beta+py,\gamma+pz$, where the
residues are in $\{1,\ldots,p-1\}$. Their sum forces
$\alpha+\beta+\gamma=qp$ with $q=1$ or $2$, and $x+y+z=L-q$.
Expand the three unit denominators geometrically in $p$.
Every polynomial term is a linear combination of
$\binom xi\binom yj\binom zk$, with coefficients polynomial in $L$.
Its simplex sum equals
\[
 \binom{L-q+2}{i+j+k+2},
\]
which is zero at $L=0$, since the upper entry is $1$ or $0$ and
the lower entry is at least $2$. The geometric polynomial
approximations converge uniformly. A finite sum does not enlarge
the $p$-adic error, and density extends this bound to their
polynomial continuations. The limit of the all-unit part is
therefore zero.

Fix the divisible entry to be $pt$, $1\le t<L$, and put $v=t-a$.
The other two entries are both units whenever either one is a unit.
Partial fractions give the exact contribution from this position:
\begin{equation}\label{dz-eq:Zone}
 Z_{\mathrm{one}}=-\frac2{p^2}
       \sum_{t=1}^{L-1}\frac{u(c-pv)-u(c)}{v^2}.
\end{equation}
Indeed the sum of their shifted denominators is $-pv$, and their
unit reciprocal prefix is $u(2c-pt)-u(-c)=u(c-pv)-u(c)$.
Write
\[
 \frac{u(c-pv)-u(c)}{v^2}=-\frac{p f(c)}v+q(v,c),
\]
where the removable divided difference $q$ is analytic. At $c=0$,
$q(v,0)=g(v)=u(pv)/v^2$ and $g(0)=p\kappa$.
Lemma~\ref{dz-lem:primitive} makes the sum of $q$ tend to $-p\kappa$.
Since $f(c)=2\kappa L/3+O(L^3)$ and $L A_L$ is bounded,
\[
 Z_{\mathrm{one}}=\frac{2\kappa}{p}
                 +\frac{4\kappa}{3p}L A_L+o(1).
\]
There are three positions for the divisible entry, so
\begin{equation}\label{dz-eq:DZ}
 D_{\mathcal Z}=\frac{6\kappa}{p}
                      +\frac{4\kappa}{p}L A_L+o(1).
\end{equation}

\subsubsection{The odd-outer-index double sum}
Remove the terms in which both indices are divisible by $p$.
They give exactly $p^{-3}\mathcal O(L)$. The remaining terms are
$O_{uu}$, $O_{up}$, and $O_{pu}$, where the first letter describes
the inner index and the second the outer index.

For $O_{uu}$, let $P$ be the full double unit sum without the odd
restriction and let $A$ be the same sum with $(-1)^j$ on the outer
index. Then $O_{uu}=(P-A)/2$. The inner prefix of $P$ is
$u(j-c)-u(-c)$, so Lemma~\ref{dz-lem:primitive} gives $P\to0$.
Reflection $(i,j)\mapsto(N-j,N-i)$ changes shift $c$ to $2c$ and
identifies $A$ with the sum having an alternating inner index and
exponents $(2,1)$. The sign from $N$ odd cancels the odd weight sign.
All denominators here are units, so continuity allows $2c$ to be
replaced by $c$ when taking the limit. For precision, write
\[
 \mathcal A_{\rm alt}(N,s)=
 \sum_{\substack{1\le i<j<N\\p\nmid ij}}
       \frac{(-1)^j}{(i-s)(j-s)^2},\qquad
 \mathcal B_{\rm alt}(N,s)=
 \sum_{\substack{1\le i<j<N\\p\nmid ij}}
       \frac{(-1)^i}{(i-s)^2(j-s)}.
\]
For odd $N$ divisible by $p$, reflection is the exact identity
$\mathcal B_{\rm alt}(N,s)=\mathcal A_{\rm alt}(N,N-s)$. In particular
$\mathcal B_{\rm alt}(N,c)=\mathcal A_{\rm alt}(N,2c)$ when $N=3c$.
The inner prefix in $\mathcal A_{\rm alt}$ is $u(j-s)-u(-s)$; after
splitting the parity of $j$, its outer summand is uniformly analytic
on the unit residue discs jointly in $s\in p\Zp$.
Consequently $\mathcal A_{\rm alt}(N,2c)-\mathcal A_{\rm alt}(N,c)\to0$ as $c\to0$:
the ultrametric inequality bounds the finite sum of the differences
by the uniform norm of the difference of these kernels, independently
of its integer length. Thus the two reflected double sums have the
same limit, as required in the stuffle relation.

Stuffle gives
\[
 2\lim A=-\lim\sum_{\substack{j<N\\p\nmid j}}
                             \frac{(-1)^j}{(j-c)^3}.
\]
The product term tends to zero because its unbarred weight-one
factor is $u(2c)-u(c)\to0$. The alternating weight-three sum tends
to $F_3(1/2)/4=3\kappa/(2p)$ by splitting its even terms.
Consequently
\begin{equation}\label{dz-eq:Ouu}
 O_{uu}=\frac{3\kappa}{8p}+o(1).
\end{equation}

For an outer divisible index $pt$, necessarily $t$ is odd. The exact
formula is
\[
 O_{up}=\frac1{p^2}\sum_{\substack{1\le t<L\\t\text{ odd}}}
            \frac{u(p(t-a))-u(c)}{(t-a)^2}
       =\frac1{p^2}\sum_{t\text{ odd}}g(t-a)
        -\frac{u(c)}{p^2}\sum_{t\text{ odd}}(t-a)^{-2}.
\]
The first sum tends to $-p\kappa/2$ by the even-kernel assertion
of Lemma~\ref{dz-lem:primitive}. Reflection $t=L-2j$ makes the second
sum exactly $J_2(L)/4$. Since
$u(c)=p\kappa L^2/9+O(L^4)$, boundedness of $L^2J_2(L)$ gives
\begin{equation}\label{dz-eq:Oup}
 O_{up}=-\frac\kappa{2p}-\frac\kappa{36p}L^2J_2(L)+o(1).
\end{equation}

For the other mixed case put
\[
 V(X,c)=\sum_{\substack{1\le j<X\\p\nmid j,\ j\text{ odd}}}
                                      (j-c)^{-2}.
\]
Swapping the order of summation gives
\[
 O_{pu}=\frac1p\sum_{t=1}^{L-1}\frac{V(N,c)-V(pt,c)}{t-a}.
\]
We evaluate $V$ by splitting off the even indices. Let $X\ge1$, and let
$E=\lceil X/2\rceil$ be the number of even integers in $[0,X)$.
Since $c\in p\Zp$ and $F_2$ is odd on $p\Zp$, summation of
\eqref{dz-eq:Frec} gives
\begin{equation}\label{dz-eq:paritysplit}
\begin{aligned}
 \sum_{\substack{0\le j<X\\p\nmid j}}(j-c)^{-2}&=F_2(X-c)+F_2(c),\\
 \sum_{\substack{0\le j<X\\p\nmid j,\ j\text{ even}}}(j-c)^{-2}
   &=\tfrac14\bigl\{F_2(E-c/2)+F_2(c/2)\bigr\},
\end{aligned}
\end{equation}
and $V(X,c)$ is the difference of the two lines. Put $v=t-a$, so that
$pt-c=pv$. The arguments and the duplication formula
\eqref{dz-eq:duplication} give
\[
\begin{array}{@{}lll@{}}
 X=N:&X-c=2c,\ E-c/2=c+\tfrac12,
   &F_2(c+\tfrac12)=4F_2(2c)-F_2(c),\\[2pt]
 X=pt,\ t\text{ even}:&X-c=pv,\ E-c/2=pv/2,&\\[2pt]
 X=pt,\ t\text{ odd}:&X-c=pv,\ E-c/2=pv/2+\tfrac12,
   &F_2(pv/2+\tfrac12)=4F_2(pv)-F_2(pv/2).
\end{array}
\]
Subtraction gives the exact formulas
\begin{align*}
 V(N,c)&=\tfrac54F_2(c)-\tfrac14F_2(c/2),\\
 V(pt,c)&=K_{\mathrm{par}(t)}(v)+F_2(c)-\tfrac14F_2(c/2),\\
 K_{\mathrm{even}}(v)&=F_2(pv)-\tfrac14F_2(pv/2),\\
 K_{\mathrm{odd}}(v)&=\tfrac14F_2(pv/2).
\end{align*}
Thus
\[
 O_{pu}=\frac1p\left\{
   \frac{F_2(c)}4 A_L
    -\sum_{t\text{ even}}\frac{K_{\mathrm{even}}(t-a)}{t-a}
    -\sum_{t\text{ odd}}\frac{K_{\mathrm{odd}}(t-a)}{t-a}
                    \right\}.
\]
The two quotient kernels are even analytic, with values
$-7\kappa/4$ and $-\kappa/4$ at zero. Their parity sums tend to
$7\kappa/8$ and $\kappa/8$, respectively. Since
$F_2(c)=-2\kappa L/3+O(L^3)$, it follows that
\begin{equation}\label{dz-eq:Opu}
 O_{pu}=-\frac\kappa p-\frac\kappa{6p}L A_L+o(1).
\end{equation}
Combining \eqref{dz-eq:Ouu}--\eqref{dz-eq:Opu},
\begin{equation}\label{dz-eq:DO}
 D_{\mathcal O}=-\frac{9\kappa}{8p}
              -\frac\kappa{6p}L A_L
              -\frac\kappa{36p}L^2J_2(L)+o(1).
\end{equation}
Finally apply the exact identity \eqref{dz-eq:minimum} at $N$ and $L$.
Equations \eqref{dz-eq:DJ}, \eqref{dz-eq:DZ}, and \eqref{dz-eq:DO} cancel
the $L A_L$ terms and give
\begin{equation}\label{dz-eq:DS}
 D_{\mathcal S}=-\frac{10\kappa}{p}
                    -\frac{2\kappa}{9p}L^2J_2(L)+o(1).
\end{equation}

\subsection{The shifted--unshifted comparison and cancellation}
We now compare \eqref{dz-eq:DS} to the exact terminating-node expression
\eqref{dz-eq:Rdef}. Define the two removable odd kernels
\begin{equation}\label{dz-eq:qpar}
 q_{\mathrm{even}}(v)=5F_2(pv)-F_2(pv/2),\qquad
 q_{\mathrm{odd}}(v)=F_2(pv)+F_2(pv/2).
\end{equation}
Splitting all indices by divisibility by $p$ and swapping the
mixed summation order gives exactly
\begin{align}
 \mathcal R_m={}&\mathrm S_{u}(M)
      +\frac2{p^2}\sum_{\ell=1}^m\sigma_\ell\frac{u(p\ell)}{\ell^2}
      -\frac2p\sum_{\ell=1}^m
                       \frac{q_{\mathrm{par}(\ell)}(\ell)}\ell,
 \label{dz-eq:Runshift}\\
 \mathrm S_u(M)={}&\sum_{\substack{k\le M\\p\nmid k}}
                    \frac{\sigma_k}{k^2}\left(2u(k)+\frac1k\right).
 \notag
\end{align}
For example, in an outer unit term the difference between its
nonunit inner prefix and $p^{-1}H_m$ is
$-p^{-1}\sum_{\ell=\lfloor k/p\rfloor+1}^m\ell^{-1}$.
Swapping these terms produces the last sum in \eqref{dz-eq:Runshift}.
Its unit weighted prefix at $p\ell$ is precisely
$q_{\mathrm{par}(\ell)}(\ell)$. Indeed $\sigma_j$ equals $5$ for odd $j$
and $1$ for even $j$, so a sum with the weight $\sigma_j$ is five times
the full sum minus four times the even sum. For $X=p\ell$ and $c=0$ the
two lines of \eqref{dz-eq:paritysplit} give $5F_2(p\ell)-F_2(p\ell/2)$ if
$\ell$ is even. If $\ell$ is odd, they give
$5F_2(p\ell)-F_2(p\ell/2+\frac12)=F_2(p\ell)+F_2(p\ell/2)$.
All kernels in \eqref{dz-eq:Runshift} are analytic at their apparent
zero denominators.

For the shifted parameters \eqref{dz-eq:scaledparams}, put
\begin{align*}
 U_{1,c}(X)&=\sum_{\substack{1\le j<X\\p\nmid j}}(j-c)^{-1},\\
 U_{Q,c}(X)&=\sum_{\substack{1\le j<X\\p\nmid j}}
                                           \sigma_j(j-c)^{-2},\\
 C(c)&=5F_2(c)-F_2(c/2),\qquad
 Q_m(a)=\sum_{\ell=1}^m\sigma_\ell(\ell-a)^{-2}.
\end{align*}
The exact prefix formulas are
\begin{align}
 U_{1,c}(p\ell)&=u(p(\ell-a))-u(c),\notag\\
 U_{Q,c}(p\ell)&=q_{\mathrm{par}(\ell)}(\ell-a)+C(c),\notag\\
 U_{Q,c}(M+1)&=C(c).\label{dz-eq:shiftprefix}
\end{align}
The first formula follows from \eqref{dz-eq:Frec}, because $u$ is even on
$p\Zp$. For the other two we again take five times the full sum minus four
times the even sum in \eqref{dz-eq:paritysplit}, which gives
\[
 U_{Q,c}(X)=5F_2(X-c)-F_2(E-c/2)+C(c).
\]
For $X=p\ell$ and $v=\ell-a$ we have $X-c=pv$, and $E-c/2$ is $pv/2$ for
even $\ell$ and $pv/2+\frac12$ for odd $\ell$. As before this gives
$q_{\mathrm{par}(\ell)}(v)+C(c)$. Now let $X=M+1$. Since $m$ is even, $M$
and $d$ have the same parity, and $d$ is even if $p\equiv1\pmod3$ and odd
if $p\equiv2\pmod3$. In the first case $X-c=2/3$ and $E-c/2=5/6$. In the
second case $X-c=1/3$ and $E-c/2=1/6$. Both values $5F_2(2/3)-F_2(5/6)$
and $5F_2(1/3)-F_2(1/6)$ vanish, by the reflection formula and
\eqref{dz-eq:duplication}.

The same exact divisibility split as in \eqref{dz-eq:Runshift} now gives
\begin{align}
 D_{\mathcal S}={}&\mathrm S_{u,c}(M)
   +\frac2{p^2}\sum_{\ell=1}^m\sigma_\ell
                   \frac{u(p(\ell-a))-u(c)}{(\ell-a)^2}\notag\\
 &+\frac2p\left(\sum_{\ell=1}^m\frac1{\ell-a}\right)
                       U_{Q,c}(M+1)
       -\frac2p\sum_{\ell=1}^m\frac{U_{Q,c}(p\ell)}{\ell-a},
 \label{dz-eq:DSpartition}\\
 \mathrm S_{u,c}(M)={}&
  \sum_{\substack{k\le M\\p\nmid k}}\frac{\sigma_k}{(k-c)^2}
       \left(2\{u(k-c)-u(-c)\}+\frac1{k-c}\right).\notag
\end{align}
The two occurrences of
$C(c)\sum_{\ell\le m}(\ell-a)^{-1}$ cancel \emph{exactly} after
\eqref{dz-eq:shiftprefix} is substituted. The remaining regular kernels
have the same limits as in \eqref{dz-eq:Runshift}, by
Lemma~\ref{dz-lem:primitive}: $a,c\to0$, $m\to-1/3$, and the endpoint
parities stay fixed. Therefore
\begin{align}
 D_{\mathcal S}
  &=\mathcal R_m-\frac{2u(c)}{p^2}Q_m(a)+o(1)\notag\\
  &=\mathcal R_m-\frac{2\kappa}{9p}L^2Q_m(a)+o(1).
 \label{dz-eq:bridge}
\end{align}
The regular-kernel comparison can also be checked directly. Put
$g(v)=u(pv)/v^2$, with its removable value at zero, and put
$\psi_\delta(v)=q_\delta(v)/v$ for
$\delta\in\{\mathrm{even},\mathrm{odd}\}$, again with removable
values. After the two constant-prefix terms cancel, subtracting
\eqref{dz-eq:Runshift} leaves, besides
$-2u(c)Q_m(a)/p^2$, precisely the three regular differences
\begin{align*}
 &\mathrm S_{u,c}(M)-\mathrm S_u(M),\\
 &\frac2{p^2}\sum_{\ell=1}^m\sigma_\ell
                         \{g(\ell-a)-g(\ell)\},\\
 &-\frac2p\sum_{\ell=1}^m
        \{\psi_{\mathrm{par}(\ell)}(\ell-a)
                      -\psi_{\mathrm{par}(\ell)}(\ell)\}.
\end{align*}
The first uses only unit denominators and a kernel jointly continuous
in its unit index and $c$. The kernels $g,\psi_{\mathrm{even}},
\psi_{\mathrm{odd}}$ are analytic on all of $\Zp$.
Each difference therefore tends uniformly to zero as $a,c\to0$.
The ultrametric inequality bounds every finite sum above by the
corresponding uniform kernel norm, so each tends to zero even though
$m$ and $M$ grow in the ordinary absolute value. This proves the
$o(1)$ assertion in \eqref{dz-eq:bridge} without separately taking
a limit of a singular sum.

The replacement in the second line is justified by
$u(c)=p\kappa L^2/9+O(L^4)$ and the denominator bound from the
beginning of Section~\ref{dz-sec:scaled}. By the exact identity \eqref{dz-eq:QJ},
$Q_m(a)=J_2(L)$. Comparing \eqref{dz-eq:bridge} with \eqref{dz-eq:DS}
cancels their remaining singular finite expressions and proves
\eqref{dz-eq:Rtarget}. In particular this step does not require
convergence of $L^2J_2(L)$ itself.
Finally \eqref{dz-eq:nodederivative} and the continuity of
$\partial_n\Hanalytic(0,a)$ give
\[
 \partial_n\Hanalytic(0,1/3)
   =20\kappa+2p\left(-\frac{10\kappa}{p}\right)=0.
\]
This completes the proof of Theorem~\ref{dz-thm:main}.

\begin{remark}[Logical scope]
The result is exact for every prime $p>3$, including $p=5$.
It proves the scalar equation in Theorem~\ref{an-thm:main}.
Combining it with the proved coefficient bounds and unit-multiplier
estimates extends integrality, and for $p>5$ the affine congruence,
to all positive multipliers. No finite-precision check is an input.
\end{remark}

\section{The theorem for all multipliers}\label{sec:global}
\subsection{The complete conjecture}
\begin{theorem}\label{thm:full-conjecture}
Let $p>3$ be prime and let $n$ be any positive integer. Then
\[
 t_p(n)=\frac{27^n}{p^4n^4\binom{2n}{n}\binom{3n}{n}}
       \bigl(T_{pn}-(p/3)T_n\bigr)\in\Zp.
\]
If $p>5$, define the actual rational constants
\[
 a_p=\eps\frac{C_2+C_3}{p^2},\qquad
 b_p=\eps\frac{C_3}{p^3},
\]
where $C_2,C_3$ are the explicit harmonic sums in
\eqref{eq:C2star}--\eqref{eq:C3star}. Both constants lie in $\Zp$ and
\[
 t_p(n)\equiv a_p+(n-1)pb_p\pmod{p^2}
\]
for every positive integer $n$. In particular there is no restriction
on $v_p(n)$ or on $v_p(A_n(1/3))$.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:13unit} proves unit integrality for $p>3$;
Theorem~\ref{thm:unit-affine-final} proves the unit affine law for $p>5$,
using the harmonic cancellation of Theorem~\ref{c1-thm:C1}.
Theorem~\ref{an-thm:main} constructs the analytic continuation with
value zero at the origin and proves the exact derivative criterion.
Theorem~\ref{dz-thm:main} supplies that derivative zero for every $p>3$.
The sufficiency direction of the criterion therefore proves both
assertions for all $n$. Its coefficient bounds were established before
specialization and the finite-field argument used there loses no
precision when $n$ or the terminal binomial coefficient is nonunit.
\end{proof}

\section{Exact-arithmetic verification}\label{sec:numerical}
The ancillary files contain 23 programs that repeat the finite algebra
and test the statements. They use only the standard library of Python~3.
The program \path{run_all.py} executes all of them, needs no external data
and no network, and writes the parameter sets and results to a folder
\path{logs}. The file \path{check_results.json} records our last run:
commands, exit codes, execution times and the SHA-256 digests of the
programs. All 23 programs completed successfully.
These computations are separate from the proofs: finite prime and
parameter checks do not establish an assertion over an unbounded range.

The following table summarizes the principal runs. The grids overlap
and their counts must not be added as if they represented distinct
parameter pairs. The ranges are summarized in \path{contents.csv}; each program specifies
its exact grid.
\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{0.25\textwidth}p{0.69\textwidth}@{}}
\toprule
Check&Actual finite range and result\\
\midrule
Euler/half-length checks
&337 cases of the four Euler specializations: $p=5,7,11,13,17,19,23$,
$1\le n\le12$, and $(p,x,n)=(5,1/6,25)$.
For the half-length formula, 131 cases: $p=5,7,11,13,17,19$,
odd multipliers $1\le m\le41$ together with $m=p^2$.
All 468 exact binomial evaluations agree with an independent modular
recurrence.\\
Inverse-odd-weight sums
&1752 cases of the three formulas, for every prime $5\le p\le43$,
$1\le n\le2p+2$, with $n=p^2,p^2+1$ additionally for $p\le13$.
The grid includes 84 nonunit multipliers and 1227 nonunit terminal
coefficients. All checks pass.\\
Fourth-order sums
&2110 integrality cases at 94 primes $5\le p\le503$, including
2080 affine comparisons for $p>5$ and 40 exact rational crosschecks.
A separate 24-case stress grid takes $p=5,7,11,13$ and respectively
$e=6,5,4,3$, with $n=1,2,p^e-1,p^e,p^e+1,2p^e$.
All applicable checks pass.\\
Explicit affine constants
&2397 original-sum cases at the 24 primes $5\le p\le101$;
2379 cases with $p>5$ agree directly with the stated harmonic
$a_p,b_p$. This grid includes 73 nonunit multipliers, 1537 nonunit
terminal coefficients, and 11 cases with both nonunit.\\
Finite algebra and harmonics
&Three block-collection identities and seven further exact
identities or calibration computations pass. The cubic block laws
pass at 599 blocks in each family. The harmonic calculation passes 6056 finite assertions at 301 primes
$7\le p\le2003$, including direct modular triple sums for $p\le73$;
an exact rational identity is checked at the 26 odd $N$ with
$5\le N\le79$ and $3\nmid N$.\\
Analytic consistency checks
&The rational Newton calculation is checked modulo $p^{60}$ for
$p=5,7,11,13,17$; the modular implementation also includes $p=37$.
The coefficient-bound formula is checked at all primes
$5\le p\le101$ and $p+1\le N\le10000$, totaling 238844
integer comparisons.\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Precision and independence}
All arithmetic uses integers or \texttt{fractions.Fraction}.
For a normalized fourth-order quotient the required division consumes
\[
 e_n=4+4v_p(n)+v_p\bigl(A_n(1/3)\bigr)
\]
digits. The new direct comparison in
\path{check_explicit_affine.py} chooses its working exponent
as $\max_n e_n+3$ within each prime's grid. Thus at least three digits
remain after normalization, including the examples with $v_p(n)=6$;
the largest loss in that run is 28. The separate stress grid reaches
loss 29 and retains at least 40 digits.

The explicit-constant check forms $(3k)!/(k!)^3$ using factorial
valuations and unit parts, and constructs the original weighted sums
without importing the shared hypergeometric module. It computes
$a_p,b_p$ from \eqref{eq:C2star}--\eqref{eq:C3star}, rather than fitting
them from two values of $t_p(n)$. Twenty-four exact binomial-fraction
evaluations provide a further crosscheck. In contrast,
\path{verify_original.py} tests the affine relation using the
values at $n=1,2$; its role and the explicit-constant check are distinct.

The sparse-polynomial programs
\path{check_block_algebra.py} and
\path{audit_polynomial_algebra.py} verify the specified
polynomial identities and terminating-node matrices exactly. They do
not replace the valuation estimates or exact-divisibility arguments.
Similarly, the two Newton implementations use the same proved tail
bound. A residue zero modulo $p^{60}$ is \emph{not} an exact-zero
proof of the infinite derivative; that assertion follows from the
analytic cancellation above.

\subsection{Discriminating controls}
\path{check_false_controls.py} supplies seven exact
counterexamples to deliberately altered statements. They detect
replacing $x'$ by $x$, extending the boundary assertion to $p=3$,
adding the excluded backward-tail endpoint in three cases, omitting
the half-length factor $1/4$, and increasing the original modulus
from $p^3$ to $p^4$. Other checks detect a wrong character, a wrong
weight, a wrong affine slope, or an omitted pole term. The previously
displayed exact $p=5$ values of $t_5(1)$ and $t_5(2)$ are also
reproduced, so the excluded affine extension is explicitly rejected.

Degenerate controls are recorded rather than counted as failures of
the tests. Reversing the half-length character is detected in 130 of
131 cases: at $(p,m)=(11,25)$ the short sum has valuation three, so
the normalized sign change already vanishes modulo $11$.
Likewise, the omitted-diagonal harmonic control degenerates at
$p=37$, and changing $b_p$ to $b_p+1$ cannot distinguish points
$n\equiv1\pmod p$. The explicit-constant run rejects that change
at all 2305 remaining points. Checks obtained merely by adding one
to the expected residue are treated only as consistency checks of
the comparison code, not as independent mathematical discrimination.

\section{External inputs and result--method summary}\label{sec:external}
The only unproved mathematical input used in the target proofs is
Sun's prime-level half-sum evaluation~\eqref{s6:eq:half-input}:
for every prime $p>3$,
\[
 \sum_{k=0}^{(p-1)/2}\frac{\binom{2k}{k}^2}{16^k}
   \equiv\left(\frac{-1}{p}\right)+p^2E_{p-3}\pmod{p^3}.
\]
Its source is~\cite[Theorem~1.2, (1.7)]{Sun11}; the cited author version
is arXiv:1001.4453v20. It is used only in
Theorem~\ref{s6:thm:half} and Corollary~\ref{s6:cor:half-block}.
The general Euler residue, the Bernoulli residue, and the complete
fourth-order theorem are proved without any external supercongruence.

The elementary tools used throughout have been written out: adjacent
telescoping, terminating coefficient extraction, finite-field power
sums, Bernoulli and Euler generating-function manipulations, exact
division by a polynomial with unit leading coefficient, and the
Newton finite-difference construction. The analytic arguments use
the usual completeness of $\Qp$, the uniqueness of a convergent power
series, and Legendre's factorial valuation formula.

\begin{center}\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}p{0.29\textwidth}p{0.43\textwidth}p{0.21\textwidth}@{}}
\toprule
Result and range&Method&External mathematical input\\
\midrule
General Euler residue; $p>3$, all $n$
&Exact unweighted blocks, polynomial division, adjacent nodes
&None\\
Sun 2021, Conjecture 5.4, all four formulas
&Euler polynomial specializations of the general theorem
&None\\
Sun 2019, Conjecture 11(i); $p>3$, all odd $n$
&Exact backward tail cancellation and the full-length theorem
&Sun 2011, Theorem 1.2, (1.7)\\
Sun 2019, Conjecture 12, all three formulas
&Central half-product precision, polynomial division, Bernoulli residues
&None\\
Sun 2019, Conjecture 13, integrality; $p>3$, all $n$
&Unit integrality, joint continuation, exact vanishing at orders zero and one, coefficient lifting
&None\\
Sun 2019, Conjecture 13, affine law; $p>5$, all $n$
&Cubic boundary law, finite harmonic cancellation, exact derivative zero
&None\\
\bottomrule
\end{tabular}
\end{center}

The target numbering for Conjectures~11--13 follows the 2019 journal
collection and its author-uploaded 89-page text~\cite{Sun19}, pages
11--13. The four formulas of Conjecture~5.4 follow the published
typesetting~\cite{Sun21}, page~604. Its formula (5.6) contains the
square on the long-sum central binomial coefficient. The prime range
$p>5$ in the affine theorem is essential; the explicit $p=5$
counterexample was given above.

\section*{Methodology and provenance}
The author set the project, which is to prove conjectures from Sun's
collections, and directed it. The planning, the mathematics and the text
were produced by AI models. Claude Opus~5.5 (Anthropic) selected and
prepared the tasks and compared the results. GPT-6 Astra Pro (OpenAI) found
the proofs in three sessions on 20~November 2026: one for Conjecture~5.4 and
Conjecture~11(i), one for Conjecture~12 and the integrality in
Conjecture~13 for $p\nmid n$, and one for the complete Conjecture~13. Each of the three
results was then checked line by line in two separate sessions, one with
GPT-6 Astra Pro and one with Claude Fable~5.2 (Anthropic). A further session
of GPT-6 Astra Pro merged the results into the present paper on
21~November 2026. The whole paper was checked once more on 22~November 2026
by GPT-5.6 Sol Pro (OpenAI) and by Claude Fable~5.2. The checking sessions
did not see the notes of the sessions that wrote the proofs, and they wrote
their own test programs. They found no error in the mathematics of the
merged paper. In response to their remaining comments, which concern misprints and
steps to be written out in more detail, we corrected the misprints and
expanded several arguments in the first public version, edited with
Claude Opus~5.6 (Anthropic) on 1~January 2027. The mathematical passages
written in that step are the choice of the limit in the proof of
Proposition~\ref{an-prop:boundaryzero} and, in
Section~\ref{sec:derivativegroup}, the continuity of the derivative in~$a$,
the proof of the parity statement in Lemma~\ref{dz-lem:primitive}, the
range of $n$ in~\eqref{dz-eq:Hnumerator}, and the derivations
around~\eqref{dz-eq:paritysplit} and~\eqref{dz-eq:shiftprefix}.
On 2~January 2027 two further sessions, one with GPT-6 (OpenAI) and one
with Claude Fable~5.2 (Anthropic), checked these changes and found no
error in the mathematics. In response, the present second version,
edited with Claude Opus~5.5 (Anthropic), states the hypotheses of the three
consequences in Lemma~\ref{dz-lem:primitive} separately, adds a sentence
on termwise differentiation in Section~\ref{sec:derivativegroup}, revises
the paragraphs on earlier and concurrent work, and extends
\path{check_block_algebra.py} to the full collection
of~\eqref{eq:unweightedblockraw}.

All checks so far were made by AI models. The author has not verified the
proofs line by line, and they have not been reviewed by another
mathematician. Comments and corrections are welcome.

The ancillary file \path{work_log.csv} lists the sessions with their dates
and the SHA-256 digests of their original output files. The dates are those
of our own records.

\end{document}